\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{mathpazo}
\usepackage[a4paper,margin=2.55cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs,array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.markings,decorations.pathmorphing}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{fancyhdr}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=linkc,citecolor=linkc,urlcolor=linkc,bookmarksnumbered=true]{hyperref}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\renewcommand{\P}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Ent}{Ent}
\DeclareMathOperator{\En}{En}
\DeclareMathOperator{\LE}{LE}
\DeclareMathOperator{\wind}{wind}

\DeclareMathOperator{\conn}{conn}
\DeclareMathOperator{\Av}{Av}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\eo}{e_\circ}
\newcommand{\Ks}{K^{*}}
\newcommand{\Ds}{D^{*}}
\newcommand{\QQ}{\mathbf Q}
\newcommand{\Good}{\mathcal G}
\newcommand{\Corner}{\mathcal F}
\newcommand{\Shift}{\mathcal T}
\newcommand{\Rect}{\mathcal R}
\newcommand{\Cyc}{\mathsf C}
\newcommand{\Arc}{\mathsf A}
\newcommand{\ha}{\hat a}
\newcommand{\hb}{\hat b}
\newcommand{\Hp}{\mathbb H}
\newcommand{\cUU}{\mathcal U}
\newcommand{\eps}{\varepsilon}
\newcommand{\rmd}{\mathrm d}
\definecolor{colA}{HTML}{1B6B5A}
\definecolor{colB}{HTML}{B4461E}
\definecolor{colC}{HTML}{22313F}
\definecolor{colD}{HTML}{2F5D9B}
\definecolor{fillA}{HTML}{E3F1EE}
\definecolor{fillB}{HTML}{F8E9E2}
\definecolor{fillD}{HTML}{E6EEF8}
\definecolor{linkc}{HTML}{1F3F77}
\setlist{itemsep=2pt,topsep=4pt}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\step}[2]{\par\medskip\noindent\textbf{Step #1. #2.}\quad}
\newcommand{\para}[1]{\par\medskip\noindent\textbf{#1.}\quad}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\hypersetup{pdftitle={Absence of infinite trajectories in the two-dimensional Lorentz mirror model},pdfauthor={Zhenhao Cai, Haoyu Liu},pdfsubject={Probability, lattice models, random trajectories}}
\newcommand{\Lvac}{no mirror, $1-p$}
\newcommand{\Lrise}{slope $+1$, $p/2$}
\newcommand{\Lfall}{slope $-1$, $p/2$}
\newcommand{\LbeforeX}{before}
\newcommand{\LafterX}{after}

\newcommand{\LnodeTools}{Sections 2--5: tools\\ exchange of arcs, concentration,\\ long crossings, exchange in a square}
\newcommand{\LnodeUniq}{Section 6\\ not exactly one\\ infinite trajectory}
\newcommand{\LnodeLower}{Section 7\\ $K_i\to\infty$ and $\sum 1/K_i<\infty$}
\newcommand{\LnodeDisp}{Section 8\\ $\Ks_i\le C\Ds(4^i)$}
\newcommand{\LnodeOcc}{Section 9\\ one trajectory rarely fills\\ a fixed fraction of a square}
\newcommand{\LnodeDer}{Section 10\\ $\abs{tD'(t)}$ is small}
\newcommand{\LnodeUpper}{Section 11\\ $\log \Ks_i=o(\log i)$}
\newcommand{\LnodeEnd}{Contradiction, so $\theta=0$}

\newcommand{\LarcFrom}{arc from $s$}
\newcommand{\LerasedFrom}{erased arc\\ from $b$}
\newcommand{\Lsepar}{separators}
\newcommand{\LequalS}{equal signs, $\iota=1$}
\newcommand{\LoppS}{opposite signs, $\iota=2$}
\newcommand{\LtwoOcc}{two occurrences}
\newcommand{\LbeforeTwo}{before}
\newcommand{\LafterTwo}{after two exchanges}

\newcommand{\LtwoConn}{creating a short connection}
\newcommand{\LfastPath}{using it on a fast crossing}

\newcommand{\Lorig}{original pairing}
\newcommand{\LvirtA}{first virtual reconnection}
\newcommand{\LvirtB}{second virtual reconnection}
\newcommand{\LpanBefore}{before}
\newcommand{\LpanZoom}{the site $\alpha$ enlarged}
\newcommand{\LpanAfter}{after}
\newcommand{\LpanOne}{first reconnection}
\newcommand{\LpanTwo}{second reconnection}
\newcommand{\LsumSq}{sum of squared lengths:}
\newcommand{\Lmean}{mean $30.5$}
\newcommand{\LcolBoard}{chessboard}
\newcommand{\LcolOne}{inside of the orange cycle inverted}
\newcommand{\LcolAll}{inside of every finite cycle inverted}
\newcommand{\LcolSign}{the sign along $\mathcal P$}
\newcommand{\LupperHalf}{upper half-plane}
\newcommand{\LlowerHalf}{lower half-plane}
\newcommand{\LglueTwo}{straight joint: two steps}
\newcommand{\LglueThree}{joint with two mirrors: three steps}
\newcommand{\LreadSigns}{signs read along the trajectory}
\newcommand{\LglueBad}{$-$ next to $-$: mismatch}
\newcommand{\LglueGood}{$+$ next to $-$: match}
\newcommand{\LcntIn}{inputs}
\newcommand{\LcntOut}{outputs}
\newcommand{\LcntLine}{one line: one choice $\nu$}
\newcommand{\LcntFrom}{$\omega$ has $4$ choices}
\newcommand{\LcntTo}{$\omega'$ has $2$ inverses}
\newcommand{\LcntLeft}{from the left: $3\times4=12$ lines}
\newcommand{\LcntRight}{from the right: $6\times2=12$ lines}
\tikzset{
 pathA/.style={colA,line width=1.1pt,line cap=round,line join=round},
 pathB/.style={colB,line width=1.1pt,line cap=round,line join=round},
 pathC/.style={colC,line width=1.1pt,line cap=round,line join=round},
 hl/.style={line width=5pt,opacity=.25,line cap=round,line join=round},
 frame/.style={colC!75,line width=.6pt},
 lab/.style={font=\footnotesize},
 slab/.style={font=\scriptsize},
 dot/.style={circle,fill=colC,inner sep=1.3pt},
 mid arrow/.style={postaction={decorate,decoration={markings,mark=at position #1 with {\arrow{Stealth[length=1.9mm]}}}}},
}
\newcommand{\figPairings}{%
\begin{tikzpicture}[scale=.95]
 \foreach \xx/\tx in {0/\Lvac,4.8/\Lrise,9.6/\Lfall}{
  \begin{scope}[shift={(\xx,0)}]
   \draw[black!30,line width=.5pt] (-1.1,0)--(1.1,0) (0,-1.1)--(0,1.1);
   \node[slab] at (0,1.32) {N}; \node[slab] at (0,-1.32) {S};
   \node[slab] at (1.32,0) {E}; \node[slab] at (-1.32,0) {W};
   \node[lab] at (0,-1.9) {\tx};
  \end{scope}}
 \draw[pathA] (0,-1.05)--(0,1.05);
 \draw[pathB] (-1.05,0)--(-.13,0) (.13,0)--(1.05,0);
 \begin{scope}[shift={(4.8,0)}]
  \draw[black,line width=1.8pt] (-.42,-.42)--(.42,.42);
  \draw[pathA,rounded corners=8pt] (-1.05,.03)--(-.05,.03)--(-.05,1.05);
  \draw[pathB,rounded corners=8pt] (.05,-1.05)--(.05,-.03)--(1.05,-.03);
 \end{scope}
 \begin{scope}[shift={(9.6,0)}]
  \draw[black,line width=1.8pt] (-.42,.42)--(.42,-.42);
  \draw[pathA,rounded corners=8pt] (-1.05,-.03)--(-.05,-.03)--(-.05,-1.05);
  \draw[pathB,rounded corners=8pt] (.05,1.05)--(.05,.03)--(1.05,.03);
 \end{scope}
\end{tikzpicture}}
\newcommand{\figLogic}{%
\begin{tikzpicture}[
 box/.style={draw=colC!70,rounded corners=2pt,align=center,font=\footnotesize,inner sep=5pt,fill=white},
 arr/.style={-{Stealth[length=2.2mm]},line width=.8pt,colC!80}]
 \node[box] (tools) at (0.2,0) {\LnodeTools};
 \node[box] (uniq) at (-5.0,-2.15) {\LnodeUniq};
 \node[box] (occ) at (0.2,-2.15) {\LnodeOcc};
 \node[box] (der) at (5.3,-2.15) {\LnodeDer};
 \node[box,fill=fillA] (lower) at (-5.0,-4.35) {\LnodeLower};
 \node[box] (disp) at (0.2,-4.35) {\LnodeDisp};
 \node[box,fill=fillA] (upper) at (5.3,-4.35) {\LnodeUpper};
 \node[box,fill=fillB] (end) at (0.2,-6.15) {\LnodeEnd};
 \draw[arr] (tools)--(uniq); \draw[arr] (tools)--(occ); \draw[arr] (tools)--(der);
 \draw[arr] (uniq)--(lower); \draw[arr] (lower)--(disp); \draw[arr] (disp)--(upper);
 \draw[arr] (occ)--(upper); \draw[arr] (der)--(upper);
 \draw[arr] (lower)--(end); \draw[arr] (upper)--(end);
\end{tikzpicture}}
\newcommand{\figExchange}{%
\begin{tikzpicture}[scale=1.05]
 \node[lab,font=\footnotesize\bfseries] at (2.25,2.75) {\LbeforeX};
 \draw[pathB,mid arrow=.12,mid arrow=.55] (0,1.6)--(.9,1.6)--(.9,1)--(3.6,1)--(3.6,.4)--(4.5,.4);
 \draw[pathA,mid arrow=.2,mid arrow=.55] (0,.2)--(2.2,.2)--(2.2,2.1)--(3.4,2.1)--(3.4,1.75)--(4.5,1.75);
 \node[dot] at (2.2,1) {}; \node[lab] at (2.42,.78) {$v$};
 \node[lab,left] at (0,1.6) {$P$}; \node[lab,left] at (0,.2) {$Q$};
 \begin{scope}[shift={(7,0)}]
 \node[lab,font=\footnotesize\bfseries] at (2.25,2.75) {\LafterX};
 \draw[pathB,mid arrow=.12,mid arrow=.6] (0,1.6)--(.9,1.6)--(.9,1)--(2.04,1)--(2.2,1.16)--(2.2,2.1)--(3.4,2.1)--(3.4,1.75)--(4.5,1.75);
 \draw[pathA,mid arrow=.2,mid arrow=.65] (0,.2)--(2.2,.2)--(2.2,.84)--(2.36,1)--(3.6,1)--(3.6,.4)--(4.5,.4);
 \draw[black,line width=1.3pt] (2.02,.82)--(2.38,1.18);
 \node[lab,left] at (0,1.6) {$P'$}; \node[lab,left] at (0,.2) {$Q'$}; \node[lab] at (2.55,1.2) {$v$};
 \end{scope}
\end{tikzpicture}}
\newcommand{\figJoining}{%
\begin{tikzpicture}[scale=.98]
 \node[lab] at (1.4,4.75) {(a)};
 \draw[frame] (0,0) rectangle (2.8,4.2);
 \draw[hl,colD] (0,1.7)--(1.1,1.7)--(1.1,2.5)--(0,2.5);
 \draw[pathB] (0,1.7)--(1.1,1.7)--(1.1,3.2)--(1.9,3.2)--(1.9,4.2);
 \draw[pathA] (0,2.5)--(1.9,2.5)--(1.9,1.1)--(.9,1.1)--(.9,0);
 \node[dot] at (1.1,2.5) {};
 \draw[line width=2.4pt,colC] (0,1.5)--(0,1.9) (0,2.3)--(0,2.7);
 \node[lab,left] at (-.05,1.7) {$I_1$}; \node[lab,left] at (-.05,2.5) {$I_2$};
 \node[lab,above] at (1.9,4.2) {$I_3$}; \node[lab,below] at (.9,0) {$I_4$};
 \begin{scope}[shift={(5.1,2.1)}]
 \node[lab] at (1.5,2.65) {(b)};
 \fill[fillA] (0,-.32) rectangle (3,.32);
 \draw[frame,colB!80] (.0,-1.45) rectangle (2.94,2.15);
 \draw[frame,colD] (.06,-2.15) rectangle (3,1.45);
 \draw[pathC,mid arrow=.35,mid arrow=.8] (0,.05)--(.6,.05)--(.6,-.8)--(1.2,-.8)--(1.2,-1.75)--(1.9,-1.75)--(1.9,-.6)--(1.55,-.6)--(1.55,.8)--(2.35,.8)--(2.35,1.85)--(3,1.85);
 \node[dot,fill=colB] at (1.2,-1.45) {}; \node[dot,fill=colD] at (2.35,1.45) {};
 \node[lab,left] at (0,.05) {$y$};
 \node[slab,colB,anchor=west] at (3.02,2.0) {$\mathcal B^{\uparrow}_j$};
 \node[slab,colD,anchor=west] at (3.02,-2.0) {$\mathcal B^{\downarrow}_j$};
 \node[slab,anchor=west] at (3.02,0) {$n$};
 \end{scope}
 \begin{scope}[shift={(11.0,0)}]
 \node[lab] at (1.2,4.75) {(c)};
 \draw[frame] (0,0)--(0,4.2);
 \draw[hl,colD] (0,.6)--(1.7,.6)--(1.7,1.55)--(2.4,1.55)--(2.4,3.75)--(0,3.75);
 \draw[pathB] (0,.6)--(1.7,.6)--(1.7,2.65)--(0,2.65);
 \draw[pathA] (0,1.55)--(1.7,1.55) (1.7,1.55)--(2.4,1.55)--(2.4,3.75)--(0,3.75);
 \node[dot] at (1.7,1.55) {};
 \draw[line width=2.4pt,colC] (0,.42)--(0,.78) (0,1.37)--(0,1.73) (0,2.47)--(0,2.83) (0,3.57)--(0,3.93);
 \node[lab,left] at (-.05,.6) {$I^-_0$}; \node[lab,left] at (-.05,1.55) {$I^-_{j+1}$};
 \node[lab,left] at (-.05,2.65) {$I^+_j$}; \node[lab,left] at (-.05,3.75) {$I^+_{j+1}$};
 \end{scope}
\end{tikzpicture}}
\newcommand{\figSixStrips}{%
\begin{tikzpicture}[scale=.62]
 \begin{scope}
 \fill[fillA] (-5.6,-5.6) rectangle (-1.32,-1.32);
 \foreach \a in {-4,1.2,-1.2}{\fill[black!7] (\a-.12,-5.6) rectangle (\a+.12,3.2);}
 \foreach \a in {-1.2,1.2,-4}{\fill[black!7] (-5.6,\a-.12) rectangle (3.2,\a+.12);}
 \draw[frame] (-5.6,3.2)--(-5.6,-5.6)--(3.2,-5.6);
 \draw[pathC,mid arrow=.135,mid arrow=.3,mid arrow=.455,mid arrow=.555,mid arrow=.72,mid arrow=.965]
   (-4,-5.6)--(-4,-1.2)--(1.2,-1.2)--(1.2,1.2)--(-1.2,1.2)--(-1.2,-4)--(-5.6,-4);
 \draw[pathA] (-1.2,-1.2)--(1.2,-1.2)--(1.2,1.2)--(-1.2,1.2)--cycle;
 \draw[colB,line width=.9pt] (-4.3,-4.3) rectangle (-3.7,-3.7);
 \fill[colB] (-1.2,-1.2) circle (.1);
 \fill[colD!45] (-.22,-.22) rectangle (.22,.22);
 \node[lab] at (0.1,.6) {$Q_{10}$}; \node[lab,colA] at (1.6,0) {$\gamma$};
 \node[lab] at (-1.5,-.82) {$z$};
 \node[lab,below] at (-4,-5.6) {$s$}; \node[lab,left] at (-5.6,-4) {$s'$};
 \node[lab,colB] at (-3.25,-4.5) {$R_0$}; \node[lab,colA] at (-5.05,-1.9) {$\Corner$};
 \node[slab] at (-4.55,-.2) {$S_1$}; \node[slab] at (-2.7,-.8) {$S_2$}; \node[slab] at (1.65,2.3) {$S_3$};
 \node[slab] at (0,1.62) {$S_4$}; \node[slab] at (-.72,-3) {$S_5$}; \node[slab] at (-2.4,-4.4) {$S_6$};
 \node[lab] at (-1.2,4.0) {(a)};
 \end{scope}
 \begin{scope}[shift={(8.8,-5.6)}]
 \fill[fillA] (0,0) rectangle (7,8.2);
 \draw[frame] (0,8.8)--(0,0)--(7.4,0);
 \draw[dashed,colA] (0,8.2)--(7,8.2)--(7,0);
 \fill[fillB] (1.8,2.2) rectangle (4.2,4.6); \draw[colB,line width=.9pt] (1.8,2.2) rectangle (4.2,4.6);
 \draw[pathC,mid arrow=.9] (2.7,0)--(2.7,1.5)--(3.4,1.5)--(3.4,2.9)--(2.4,2.9)--(2.4,4.1)--(3.1,4.1)--(3.1,5.9)--(2.6,5.9)--(2.6,8.8);
 \draw[pathA,mid arrow=.12] (7.4,3.9)--(5.2,3.9)--(5.2,3.2)--(3.7,3.2)--(3.7,3.7)--(1.3,3.7)--(1.3,3)--(0,3);
 \fill[colB] (2.4,3.7) circle (.12);
 \node[lab,below] at (2.7,0) {$s$}; \node[lab,left] at (0,3) {$s'$};
 \node[lab,colB] at (4.65,2.5) {$R_0$}; \node[lab,colA] at (.55,7.6) {$\Corner$};
 \node[lab,right] at (2.7,6.9) {\LarcFrom}; \node[slab,colA,anchor=south,align=center] at (5.62,4.05) {\LerasedFrom};
 \node[lab] at (3.6,9.6) {(b)};
 \end{scope}
\end{tikzpicture}}
\newcommand{\figSeparators}{%
\begin{tikzpicture}[scale=.95]
 \fill[black!5] (0,0) rectangle (4.4,3.4);
 \draw[frame] (0,0) rectangle (4.4,3.4);
 \draw[pathC] (.6,0)--(.6,.9)--(.9,.9)--(.9,1.9)--(.5,1.9)--(.5,3.4);
 \draw[pathC] (2.1,0)--(2.1,.6)--(2.5,.6)--(2.5,1.5)--(2.3,1.5)--(2.3,2.5)--(2.7,2.5)--(2.7,3.4);
 \draw[pathC] (2.7,0)--(2.7,.4)--(3.0,.4)--(3.0,2.2)--(3.2,2.2)--(3.2,3.4);
 \draw[dashed,colD] (-1.0,.75)--(5.3,2.55);
  \fill[colD] (-1.0,.75) circle (.07) (.575,1.2) circle (.07) (2.15,1.65) circle (.07) (3.725,2.1) circle (.07) (5.3,2.55) circle (.07);
 \node[lab,below] at (-1.0,.72) {$z_0$}; \node[lab,above] at (.3,1.2) {$z_1$};
 \node[lab,above] at (1.55,1.62) {$z_2=e^{*}$}; \node[lab,below right] at (3.55,2.08) {$z_3=f^{*}$}; \node[lab,right] at (5.35,2.6) {$z_J$};
 \node[lab,above] at (2.2,3.42) {\Lsepar};
\end{tikzpicture}}
\newcommand{\figHalfPlanes}{%
\begin{tikzpicture}[scale=.8]
 \foreach \xs in {0,5.1}{
 \begin{scope}[shift={(\xs,0)}]
  \fill[fillA] (-1.9,1.75) rectangle (2.3,3.1); \fill[fillA] (-1.9,-1.4) rectangle (2.3,.25);
  \draw[black!30] (-1.9,0)--(2.3,0) (-1.9,1)--(2.3,1) (-1.9,2)--(2.3,2);
  \node[slab,colA] at (-1.4,2.75) {$\Hp_+$}; \node[slab,colA] at (-1.4,-1.05) {$\Hp_-$};
 \end{scope}}
 \draw[pathC,mid arrow=.62] (-1,-1.2)--(-1,-.6)--(0,-.6)--(0,1.93);
 \draw[pathC] (0,1.9)--(0,2.45)--(1,2.45); \draw[pathC,-{Stealth[length=2mm]}] (1,2.45)--(1,3.0);
 \draw[fill=white,line width=.8pt] (0,1) circle (.1);
 \node[slab,left] at (0,.5) {$e_0$}; \node[slab,right] at (0,1.5) {$e_1$};
 \node[lab] at (.2,3.55) {\LequalS};
 \begin{scope}[shift={(5.1,0)}]
 \draw[pathC] (-1,-1.2)--(-1,-.6)--(0,-.6)--(0,1)--(1,1)--(1,2.45)--(1.7,2.45); \draw[pathC,-{Stealth[length=2mm]}] (1.7,2.45)--(1.7,3.0);
 \draw[colB,line width=1.5pt] (-.23,.77)--(.23,1.23) (.77,.77)--(1.23,1.23);
 \node[slab,left] at (0,.5) {$e_0$}; \node[slab,below] at (.55,1) {$e_1$}; \node[slab,right] at (1,1.5) {$e_2$};
 \node[lab] at (.2,3.55) {\LoppS};
 \end{scope}
 \begin{scope}[shift={(9.4,0)}]
 \fill[fillA] (-1.0,-1.4) rectangle (4.1,-.35); \fill[fillB] (-1.0,-.35) rectangle (4.1,2.15); \fill[fillA] (-1.0,2.15) rectangle (4.1,3.1);
 \draw[pathC] (-.6,-1.2)--(-.6,-.75)--(0.2,-.75)--(0.2,.15)--(1.3,.15)--(1.3,.8)--(-.2,.8)--(-.2,1.6)--(1.7,1.6)--(1.7,2.6)--(.9,2.6);
 \draw[pathC,-{Stealth[length=2mm]}] (.9,2.6)--(.9,3.0);
 \node[slab,left] at (.2,-.35) {$e_0$}; \node[slab,right] at (1.7,2.15) {$e_t$};
 \node[slab,colA] at (3.05,2.65) {$x_2\ge u+1$}; \node[slab,colB] at (3.05,.95) {$1\le x_2\le u$}; \node[slab,colA] at (3.05,-.9) {$x_2\le 0$};
 \node[lab] at (1.3,3.55) {\LtwoOcc};
 \end{scope}
\end{tikzpicture}}
\newcommand{\figAnnulus}{%
\begin{tikzpicture}[scale=.6]
 \foreach \k in {0,1}{
 \begin{scope}[shift={(\k*11.6,0)}]
  \draw[frame] (-5.2,3.6)--(-5.2,-5.0)--(4.0,-5.0);
  \draw[dashed,black!45] (-1.05,-1.05) rectangle (1.05,1.05);
  \node[slab,black!60] at (.72,-.8) {$Q_{50}$};
 \end{scope}}
 \node[lab] at (-2.6,4.9) {(a)~~\LbeforeTwo};
 \draw[pathC,mid arrow=.11,mid arrow=.3,mid arrow=.55,mid arrow=.97] (-3.6,-5.0)--(-3.6,-2)--(2.2,-2)--(2.2,2.1)--(-2,2.1)--(-2,-3.6)--(-5.2,-3.6);
 \draw[pathB] (0,.3)--(0,.75)--(.5,.75)--(.5,1.5)--(3.2,1.5)--(3.2,3.4);
 \draw[pathA] (0,-.3)--(0,-.7)--(-.6,-.7)--(-.6,.5)--(-1.4,.5)--(-1.4,3.4);
 \draw[line width=1.6pt,colD] (0,-.3)--(0,.3);
 \fill[colB] (2.2,1.5) circle (.12); \fill[colA] (-1.4,2.1) circle (.12);
 \node[slab,right] at (0,.05) {$\eo$}; \node[slab] at (2.6,1.15) {$\alpha$}; \node[slab] at (-1.0,2.45) {$\beta$};
 \node[slab,below] at (-3.6,-5.0) {$s$}; \node[slab,left] at (-5.2,-3.6) {$s'$};
 \node[slab,above] at (3.2,3.4) {$\pi(a)$}; \node[slab,above] at (-1.4,3.4) {$\pi(b)$};
 \begin{scope}[shift={(11.6,0)}]
 \node[lab] at (-2.6,4.9) {(b)~~\LafterTwo};
 \draw[hl,colD] (0,.3)--(0,.75)--(.5,.75)--(.5,1.5)--(2.2,1.5)--(2.2,2.1)--(-1.4,2.1)--(-1.4,.5)--(-.6,.5)--(-.6,-.7)--(0,-.7)--cycle;
 \draw[colD,line width=1.2pt,line join=round] (0,.3)--(0,.75)--(.5,.75)--(.5,1.5)--(2.1,1.5)--(2.1,2.1)--(-1.3,2.1)--(-1.3,.5)--(-.6,.5)--(-.6,-.7)--(0,-.7)--cycle;
 \draw[pathC] (-3.6,-5.0)--(-3.6,-2)--(2.3,-2)--(2.3,1.5)--(3.2,1.5)--(3.2,3.4);
 \draw[pathC] (-5.2,-3.6)--(-2,-3.6)--(-2,2.1)--(-1.5,2.1)--(-1.5,3.4);
 \draw[line width=1.6pt,colB] (0,-.3)--(0,.3);
 \node[slab,right] at (0,.05) {$\eo$};
 \node[slab,below] at (-3.6,-5.0) {$s$}; \node[slab,left] at (-5.2,-3.6) {$s'$};
 \node[slab,above] at (3.2,3.4) {$\pi(a)$}; \node[slab,above] at (-1.5,3.4) {$\pi(b)$};
 \end{scope}
\end{tikzpicture}}
\newcommand{\figRectangle}{%
\begin{tikzpicture}[scale=.92]
 \node[lab] at (1.8,5.15) {(a)~~\LtwoConn};
 \fill[fillA] (0,2.75) rectangle (3.1,4.05); \fill[fillA] (0,.15) rectangle (3.1,1.45);
 \fill[fillB] (.38,0) rectangle (.72,4.3);
 \draw[frame] (0,0) rectangle (3.6,4.3);
 \draw[pathB] (.5,0)--(.5,1.1)--(.62,1.1)--(.62,2.2)--(.48,2.2)--(.48,4.3);
 \draw[pathA] (0,.7)--(.95,.7)--(.95,.85)--(1.6,.85); \draw[pathA] (0,3.3)--(.85,3.3)--(.85,3.45)--(1.6,3.45);
 \node[dot] at (.5,.7) {}; \node[dot] at (.48,3.3) {};
 \fill[colA] (1.6,.85) circle (.07) (1.6,3.45) circle (.07);
 \node[slab,right] at (1.65,.85) {$e_-$}; \node[slab,right] at (1.65,3.45) {$e_+$};
 \node[slab,left] at (0,.7) {$v_-$}; \node[slab,left] at (0,3.3) {$v_+$};
 \node[slab,below] at (.5,0) {$s_0$}; \node[slab,above] at (.48,4.3) {$s_1$};
 \begin{scope}[shift={(7.0,0)}]
 \node[lab] at (1.8,5.15) {(b)~~\LfastPath};
 \fill[black!6] (-.9,1.75) rectangle (4.5,2.55);
 \draw[frame] (0,0) rectangle (3.6,4.3);
 \draw[pathB,-{Stealth[length=2mm]}] (-.9,2.0)--(.7,2.0)--(.7,2.35)--(2.3,2.35)--(2.3,2.05)--(4.5,2.05);
 \fill[fillA] (1.35,3.2) rectangle (1.85,3.7) (1.35,.6) rectangle (1.85,1.1);
 \draw[colA] (1.35,3.2) rectangle (1.85,3.7) (1.35,.6) rectangle (1.85,1.1);
 \draw[pathA] (1.6,.85)--(1.1,.85)--(1.1,1.5)--(1.65,1.5)--(1.65,2.8)--(2.1,2.8)--(2.1,3.45)--(1.6,3.45);
 \fill[colA] (1.6,.85) circle (.07) (1.6,3.45) circle (.07);
 \node[dot] at (1.65,2.35) {};
 \node[slab,left] at (1.35,3.5) {$\mathcal A_+$}; \node[slab,right] at (1.9,.85) {$\mathcal A_-$};
 \node[slab] at (3.3,3.95) {$\Rect_j$};
 \end{scope}
\end{tikzpicture}}
\newcommand{\figVirtual}{%
\begin{tikzpicture}[scale=.95]
 \node[lab] at (1.2,1.75) {\Lorig};
 \draw[pathA] (0,1)--(2.4,1); \draw[pathB] (0,0)--(2.4,0);
 \draw[line width=.8pt] (1.2,.86)--(1.2,1.14) (1.2,-.14)--(1.2,.14);
 \node[slab,above] at (1.2,1.1) {$x$}; \node[slab,below] at (1.2,-.1) {$y$};
 \node[slab,left] at (0,1) {$a_x$}; \node[slab,right] at (2.4,1) {$b_x$}; \node[slab,left] at (0,0) {$a_y$}; \node[slab,right] at (2.4,0) {$b_y$};
 \fill[colA] (0,1) circle (.06) (2.4,1) circle (.06); \fill[colB] (0,0) circle (.06) (2.4,0) circle (.06);
 \begin{scope}[shift={(5.1,0)}]
 \node[lab] at (1.2,1.75) {\LvirtA};
 \draw[pathA] (0,1)--(.75,1) (2.4,1)--(1.65,1); \draw[pathB] (0,0)--(.75,0) (2.4,0)--(1.65,0);
 \draw[pathC] (.75,1) .. controls (1.15,1) and (1.15,0) .. (.75,0); \draw[pathC] (1.65,1) .. controls (1.25,1) and (1.25,0) .. (1.65,0);
 \node[slab,left] at (0,1) {$a_x$}; \node[slab,right] at (2.4,1) {$b_x$}; \node[slab,left] at (0,0) {$a_y$}; \node[slab,right] at (2.4,0) {$b_y$};
 \fill[colA] (0,1) circle (.06) (2.4,1) circle (.06); \fill[colB] (0,0) circle (.06) (2.4,0) circle (.06);
 \end{scope}
 \begin{scope}[shift={(10.2,0)}]
 \node[lab] at (1.2,1.75) {\LvirtB};
 \draw[pathA] (0,1)--(.75,1) (2.4,1)--(1.65,1); \draw[pathB] (0,0)--(.75,0) (2.4,0)--(1.65,0);
 \draw[pathC] (.75,1)--(1.65,0); \draw[pathC] (.75,0)--(1.14,.433) (1.26,.567)--(1.65,1);
 \node[slab,left] at (0,1) {$a_x$}; \node[slab,right] at (2.4,1) {$b_x$}; \node[slab,left] at (0,0) {$a_y$}; \node[slab,right] at (2.4,0) {$b_y$};
 \fill[colA] (0,1) circle (.06) (2.4,1) circle (.06); \fill[colB] (0,0) circle (.06) (2.4,0) circle (.06);
 \end{scope}
\end{tikzpicture}}
\newcommand{\figClosing}{%
\begin{tikzpicture}[x=.0226cm,y=-.0226cm,line cap=round,line join=round,
 every node/.append style={inner sep=0pt},lb/.style={slab,anchor=base west}]
 \node[lab] at (140,14) {(a)~~\LpanBefore}; \node[lab] at (340,14) {(b)~~\LpanZoom}; \node[lab] at (540,14) {(c)~~\LpanAfter};
 \fill[black!7,even odd rule] (28,53) rectangle (252,277) (106,131) rectangle (174,199);
 \fill[black!7,even odd rule] (428,53) rectangle (652,277) (506,131) rectangle (574,199);
 \draw[colB!55,line width=.4pt] (46,277)--(46,170)--(40,170)--(40,66)--(240,66)--(240,200)--(234,200)--(234,262)--(28,262)
  (86,277)--(86,160)--(92,160)--(92,110)--(196,110)--(196,170)--(190,170)--(190,208)--(28,208);
 \draw[colB,line width=1.2pt] (66,277)--(66,200)--(58,200)--(58,130)--(68,130)--(68,92)--(112,92)--(112,84)--(170,84)--(170,92)--(216,92)--(216,140)--(224,140)--(224,196)--(214,196)--(214,244)--(160,244)--(160,236)--(108,236)--(108,244)--(28,244);
 \draw[colD,line width=1.2pt,-{Stealth[length=2.3mm]}] (140,155)--(140,140)--(128,140)--(128,120)--(150,120)--(150,36);
 \draw[colD,line width=1.2pt,-{Stealth[length=2.3mm]}] (140,175)--(140,186)--(132,186)--(132,314);
 \draw[black,line width=2.6pt,line cap=butt] (140,155)--(140,175);
 \fill (150,84) circle (1.9pt) (132,236) circle (1.9pt);
 \node[lb] at (149,170) {$\eo$}; \node[lb] at (132,101) {$\alpha$}; \node[lb] at (140,226) {$\beta$}; \node[lb,colB] at (69,171) {$\boldsymbol{S}$};
 \node[slab,anchor=base] at (66,293) {$s$}; \node[lb] at (13,248) {$s'$}; \node[lb] at (160,42) {$\infty$}; \node[lb] at (142,318) {$\infty$};
 \draw[black!35,line width=.4pt] (292,60) rectangle (388,156) (292,196) rectangle (388,292);
 \draw[colB,line width=1.2pt,line cap=butt] (292,108)--(388,108); \draw[colD,line width=1.2pt,line cap=butt] (340,156)--(340,60);
 \draw[colC!80,line width=.8pt,-{Stealth[length=2mm]}] (340,163)--(340,190);
 \draw[colB,line width=.7pt,line cap=butt] (292,244)--(318,244) .. controls (325.33,244) and (330.83,242.17) .. (334.5,238.5); \draw[colD,line width=.7pt,line cap=butt] (334.5,238.5) .. controls (338.17,234.83) and (340,229.33) .. (340,222)--(340,196);
 \draw[colD,line width=2.2pt,line cap=butt] (340,292)--(340,266) .. controls (340,258.67) and (341.83,253.17) .. (345.5,249.5); \draw[colB,line width=2.2pt,line cap=butt] (345.5,249.5) .. controls (349.17,245.83) and (354.67,244) .. (362,244)--(388,244);
 \draw[black,line width=1pt] (326,258)--(354,230);
 \fill[colD!13] (550,84)--(570,84)--(570,92)--(616,92)--(616,140)--(624,140)--(624,196)--(614,196)--(614,244)--(560,244)--(560,236)--(532,236)--(532,186)--(540,186)--(540,140)--(528,140)--(528,120)--(550,120)--cycle;
 \draw[colB,line width=.7pt] (466,277)--(466,200)--(458,200)--(458,130)--(468,130)--(468,92)--(512,92)--(512,84)--(538,84) .. controls (542,84) and (545,83) .. (547,81); \draw[colD,line width=.7pt,-{Stealth[length=1.9mm]}] (547,81) .. controls (549,79) and (550,76) .. (550,72)--(550,36);
 \draw[colB,line width=.7pt] (428,244)--(508,244)--(508,236)--(520,236) .. controls (524,236) and (527,237) .. (529,239); \draw[colD,line width=.7pt,-{Stealth[length=1.9mm]}] (529,239) .. controls (531,241) and (532,244) .. (532,248)--(532,314);
 \draw[colD,line width=2.2pt,line cap=butt] (553,87) .. controls (551,89) and (550,92) .. (550,96)--(550,120)--(528,120)--(528,140)--(540,140)--(540,186)--(532,186)--(532,224) .. controls (532,228) and (533,231) .. (535,233);
 \draw[colB,line width=2.2pt,line cap=butt] (553,87) .. controls (555,85) and (558,84) .. (562,84)--(570,84)--(570,92)--(616,92)--(616,140)--(624,140)--(624,196)--(614,196)--(614,244)--(560,244)--(560,236)--(544,236) .. controls (540,236) and (537,235) .. (535,233);
 \draw[black,line width=.9pt] (544,90)--(556,78) (526,230)--(538,242);
 \draw[black,line width=3pt,line cap=butt] (540,155)--(540,175);
 \node[lb] at (549,170) {$\eo$}; \node[lb] at (531,105) {$\alpha$}; \node[lb] at (541,225) {$\beta$};
 \node[slab,anchor=base] at (466,293) {$s$}; \node[lb] at (413,248) {$s'$}; \node[lb] at (560,42) {$\infty$}; \node[lb] at (542,318) {$\infty$};
\end{tikzpicture}}
\newcommand{\figReconnect}{%
\begin{tikzpicture}[x=.0226cm,y=-.0226cm,line cap=round,line join=round,
 every node/.append style={inner sep=0pt},lb/.style={slab,anchor=base west}]
 \begin{scope}[shift={(120,116)}]
  \node[lab] at (0,-88) {(a)~~\LpanBefore};
  \draw[colA!38,line width=4pt] (-80,-40)--(80,30) (-70,50)--(76,-44);
  \draw[black!45,fill=black!7,line width=.5pt] (-24,-24) rectangle (24,24);
  \draw[colD,line width=1pt,line cap=butt] (-80,-40) .. controls (-74,-64) and (-54,-58) .. (-54,-40) .. controls (-54,-22) and (-42,-16) .. (-24,-12) (24,9) .. controls (42,14) and (34,38) .. (52,42) .. controls (70,46) and (74,46) .. (80,30);
  \draw[colB,line width=1pt,line cap=butt] (-70,50) .. controls (-88,32) and (-62,20) .. (-52,32) .. controls (-42,44) and (-36,22) .. (-24,15) (24,-13) .. controls (38,-20) and (32,-46) .. (48,-50) .. controls (64,-54) and (64,-28) .. (76,-44);
  \fill (-80,-40) circle (2pt) (80,30) circle (2pt) (-70,50) circle (2pt) (76,-44) circle (2pt);
  \draw[black,line width=1.3pt,line cap=butt] (-24,-12)--(24,9) (-24,15)--(24,-13);
  \fill (-12,-6.7) circle (1.5pt) (12,-6) circle (1.5pt); \node[slab,anchor=base] at (-12,-12.5) {$x$}; \node[slab,anchor=base] at (12,-12.5) {$y$};
  \node[slab,anchor=south] at (-88,-45) {$a_x$}; \node[slab,anchor=north] at (88,36) {$b_x$}; \node[slab,anchor=north] at (-76,58) {$a_y$}; \node[slab,anchor=south] at (86,-50) {$b_y$};
  \node[lab,anchor=base] at (0,102) {\LsumSq\ $61$};
 \end{scope}
 \begin{scope}[shift={(340,116)}]
  \node[lab] at (0,-88) {(b)~~\LpanOne};
  \draw[colA!38,line width=4pt] (-80,-40)--(-70,50) (80,30)--(76,-44);
  \draw[black!45,fill=black!7,line width=.5pt] (-24,-24) rectangle (24,24);
  \draw[colD,line width=1pt,line cap=butt] (-80,-40) .. controls (-74,-64) and (-54,-58) .. (-54,-40) .. controls (-54,-22) and (-42,-16) .. (-24,-12) (24,9) .. controls (42,14) and (34,38) .. (52,42) .. controls (70,46) and (74,46) .. (80,30);
  \draw[colB,line width=1pt,line cap=butt] (-70,50) .. controls (-88,32) and (-62,20) .. (-52,32) .. controls (-42,44) and (-36,22) .. (-24,15) (24,-13) .. controls (38,-20) and (32,-46) .. (48,-50) .. controls (64,-54) and (64,-28) .. (76,-44);
  \fill (-80,-40) circle (2pt) (80,30) circle (2pt) (-70,50) circle (2pt) (76,-44) circle (2pt);
  \draw[black,line width=1.3pt,line cap=butt] (-24,-12) .. controls (-6,-9) and (-6,10) .. (-24,15) (24,-13) .. controls (6,-10) and (6,7) .. (24,9);
  \node[slab,anchor=south] at (-88,-45) {$a_x$}; \node[slab,anchor=north] at (88,36) {$b_x$}; \node[slab,anchor=north] at (-76,58) {$a_y$}; \node[slab,anchor=south] at (86,-50) {$b_y$};
  \node[lab,anchor=base] at (0,102) {$14$};
 \end{scope}
 \begin{scope}[shift={(560,116)}]
  \node[lab] at (0,-88) {(c)~~\LpanTwo};
  \draw[colA!38,line width=4pt] (-80,-40)--(76,-44) (-70,50)--(80,30);
  \draw[black!45,fill=black!7,line width=.5pt] (-24,-24) rectangle (24,24);
  \draw[colD,line width=1pt,line cap=butt] (-80,-40) .. controls (-74,-64) and (-54,-58) .. (-54,-40) .. controls (-54,-22) and (-42,-16) .. (-24,-12) (24,9) .. controls (42,14) and (34,38) .. (52,42) .. controls (70,46) and (74,46) .. (80,30);
  \draw[colB,line width=1pt,line cap=butt] (-70,50) .. controls (-88,32) and (-62,20) .. (-52,32) .. controls (-42,44) and (-36,22) .. (-24,15) (24,-13) .. controls (38,-20) and (32,-46) .. (48,-50) .. controls (64,-54) and (64,-28) .. (76,-44);
  \fill (-80,-40) circle (2pt) (80,30) circle (2pt) (-70,50) circle (2pt) (76,-44) circle (2pt);
  \draw[black,line width=1.3pt,line cap=butt] (-24,-12) .. controls (-8,-8) and (8,-9) .. (24,-13) (-24,15) .. controls (-8,9) and (8,6) .. (24,9);
  \node[slab,anchor=south] at (-88,-45) {$a_x$}; \node[slab,anchor=north] at (88,36) {$b_x$}; \node[slab,anchor=north] at (-76,58) {$a_y$}; \node[slab,anchor=south] at (86,-50) {$b_y$};
  \node[lab,anchor=base] at (0,102) {$47$};
 \end{scope}
 \draw[colC!80,line width=.5pt] (340,226)--(340,234)--(560,234)--(560,226); \node[lab,anchor=north] at (450,240) {\Lmean};
\end{tikzpicture}}
\newcommand{\figColour}{%
\begin{tikzpicture}[x=0.64cm,y=-0.64cm,cyc/.style={rounded corners=.19cm},
 thin cycle/.style={cyc,black!60,line width=.45pt},infinite/.style={cyc,colD,line width=1.7pt},
 hop/.style={-{Stealth[length=1.5mm]},line width=.7pt},every node/.append style={inner sep=0pt}]
 \def\cyA{(1,1)--(1,2)--(2,2)--(2,6.62)--(1,6.62)--(1,6)--(.38,6)--(.38,5)--(1,5)--(1,4)--(3,4)--(3,6.62)--(4,6.62)--(4,6)--(5,6)--(5,6.62)--(6,6.62)--(6,6)--(7,6)--(7,6.62)--(8,6.62)--(8,6)--(7,6)--(7,5)--(10.62,5)--(10.62,6)--(10,6)--(10,6.62)--(9,6.62)--(9,4)--(3,4)--(3,1)--cycle}
 \def\cyB{(1,1)--(1,.38)--(.38,.38)--(.38,1)--cycle}
 \def\cyC{(2,.38)--(3,.38)--(3,1)--(4,1)--(4,.38)--(5,.38)--(5,3)--(8,3)--(8,6)--(10,6)--(10,4)--(9,4)--(9,2)--(8,2)--(8,1)--(9,1)--(9,.38)--(8,.38)--(8,1)--(4,1)--(4,2)--(2,2)--cycle}
 \def\cyD{(6,.38)--(7,.38)--(7,2)--(4,2)--(4,5)--(5,5)--(5,6)--(6,6)--cycle}
 \def\cyE{(9,1)--(9,2)--(10,2)--(10,1)--cycle}
 \def\cyF{(10,1)--(10,.38)--(10.62,.38)--(10.62,1)--cycle}
 \def\cyG{(1,3)--(.38,3)--(.38,4)--(1,4)--cycle}
 \def\cyH{(10,3)--(10,4)--(10.62,4)--(10.62,3)--cycle}
 \def\cyI{(1,5)--(1,6)--(4,6)--(4,5)--cycle}
 \begin{scope}[shift={(0,0)}]
  \node[lab,anchor=base] at (5.5,-.02) {(a)~~\LcolBoard};
  \begin{scope}\clip (0.22,0.22) rectangle (10.78,6.78);
  \fill[cyc,black!19,even odd rule] \cyA \cyB \cyC \cyD \cyE \cyF \cyG \cyH \cyI (-1,2)--(1,2)--(1,3)--(5,3)--(5,5)--(7,5)--(7,2)--(8,2)--(8,3)--(10,3)--(10,2)--(12,2)--(12,-1)--(-1,-1)--cycle;
  \draw[thin cycle] \cyA \cyB \cyC \cyD \cyE \cyF \cyG \cyH;
  \draw[cyc,colB,line width=1.3pt] \cyI;
  \end{scope}
  \draw[black!45,line width=.4pt] (0.22,0.22) rectangle (10.78,6.78);
  \draw[infinite] (-.2,2)--(1,2)--(1,3)--(5,3)--(5,5)--(7,5)--(7,2)--(8,2)--(8,3)--(10,3)--(10,2)--(11.2,2);
  \node[lab] at (3.5,5.5) {$A$}; \node[lab] at (4.5,5.5) {$B$}; \node[lab] at (3.5,2.5) {$C$}; \node[lab] at (3.5,3.5) {$D$};
 \end{scope}
 \begin{scope}[shift={(12,0)}]
  \node[lab,anchor=base] at (5.5,-.02) {(b)~~\LcolOne};
  \begin{scope}\clip (0.22,0.22) rectangle (10.78,6.78);
  \fill[cyc,black!19,even odd rule] \cyA \cyB \cyC \cyD \cyE \cyF \cyG \cyH (-1,2)--(1,2)--(1,3)--(5,3)--(5,5)--(7,5)--(7,2)--(8,2)--(8,3)--(10,3)--(10,2)--(12,2)--(12,-1)--(-1,-1)--cycle;
  \draw[thin cycle] \cyA \cyB \cyC \cyD \cyE \cyF \cyG \cyH;
  \draw[cyc,colB,line width=1.3pt] \cyI;
  \end{scope}
  \draw[black!45,line width=.4pt] (0.22,0.22) rectangle (10.78,6.78);
  \draw[infinite] (-.2,2)--(1,2)--(1,3)--(5,3)--(5,5)--(7,5)--(7,2)--(8,2)--(8,3)--(10,3)--(10,2)--(11.2,2);
  \node[lab] at (3.5,5.5) {$A$}; \node[lab] at (4.5,5.5) {$B$}; \node[lab] at (3.5,2.5) {$C$}; \node[lab] at (3.5,3.5) {$D$};
 \end{scope}
 \begin{scope}[shift={(0,7.75)}]
  \node[lab,anchor=base] at (5.5,-.02) {(c)~~\LcolAll};
  \begin{scope}\clip (0.22,0.22) rectangle (10.78,6.78);
  \fill[cyc,black!19,even odd rule] (-1,2)--(1,2)--(1,3)--(5,3)--(5,5)--(7,5)--(7,2)--(8,2)--(8,3)--(10,3)--(10,2)--(12,2)--(12,-1)--(-1,-1)--cycle;
  \draw[thin cycle,black!45] \cyA \cyB \cyC \cyD \cyE \cyF \cyG \cyH;
  \draw[cyc,colB,line width=.9pt] \cyI;
  \end{scope}
  \draw[black!45,line width=.4pt] (0.22,0.22) rectangle (10.78,6.78);
  \draw[infinite] (-.2,2)--(1,2)--(1,3)--(5,3)--(5,5)--(7,5)--(7,2)--(8,2)--(8,3)--(10,3)--(10,2)--(11.2,2);
  \path[hop] (3.74,5.5) edge (4.26,5.5) (4.74,5.5) edge (5.37,5.5) (5.63,5.5) edge (6.37,5.5) (6.63,5.5) edge (7.37,5.5) (7.5,5.37) edge (7.5,4.63) (7.5,4.37) edge (7.5,3.63) (7.5,3.37) edge (7.5,2.74);
  \fill (5.5,5.5) circle (1pt) (6.5,5.5) circle (1pt) (7.5,5.5) circle (1pt) (7.5,4.5) circle (1pt) (7.5,3.5) circle (1pt);
  \node[lab] at (3.5,5.5) {$A$}; \node[lab] at (4.5,5.5) {$B$}; \node[lab] at (3.5,2.5) {$C$}; \node[lab] at (3.5,3.5) {$D$}; \node[lab] at (7.5,2.5) {$F$};
 \end{scope}
 \begin{scope}[shift={(12,7.75)}]
  \node[lab,anchor=base] at (5.5,-.02) {(d)~~\LcolSign};
  \begin{scope}\clip (0.22,0.22) rectangle (10.78,6.78);
  \fill[black!19,even odd rule] (-1,2)--(1,2)--(1,3)--(5,3)--(5,5)--(7,5)--(7,2)--(8,2)--(8,3)--(10,3)--(10,2)--(12,2)--(12,-1)--(-1,-1)--cycle;
  \draw[thin cycle,black!22] \cyA \cyB \cyC \cyD \cyE \cyF \cyG \cyH \cyI;
  \end{scope}
  \draw[black!45,line width=.4pt] (0.22,0.22) rectangle (10.78,6.78);
  \draw[infinite,sharp corners,-{Stealth[length=2.4mm]}] (-.2,2)--(1,2)--(1,3)--(5,3)--(5,5)--(7,5)--(7,2)--(8,2)--(8,3)--(10,3)--(10,2)--(11.2,2);
  \foreach \q in {{(1,3)},{(3,3)},{(5,3)},{(5,5)},{(7,5)},{(7,3)},{(8,2)},{(9,3)},{(10,2)}} \fill[colD] \q circle (2.1pt);
  \foreach \q in {{(1,2)},{(2,3)},{(4,3)},{(5,4)},{(6,5)},{(7,4)},{(7,2)},{(8,3)},{(10,3)}} \filldraw[draw=colD,fill=white,line width=.8pt] \q circle (1.9pt);
  \foreach \q in {{(1.5,3.3)},{(3.5,3.3)},{(5.3,3.5)},{(5.5,5.3)},{(6.7,4.5)},{(6.7,2.5)},{(8.3,2.5)},{(9.5,3.3)}} \node[lab] at \q {$+$};
  \foreach \q in {{(1.3,2.5)},{(2.5,3.3)},{(4.5,3.3)},{(5.3,4.5)},{(6.5,5.3)},{(6.7,3.5)},{(7.5,2.3)},{(8.5,3.3)},{(9.7,2.5)}} \node[lab] at \q {$-$};
 \end{scope}
\end{tikzpicture}}
\newcommand{\figGlue}{%
\begin{tikzpicture}[x=.5cm,y=.5cm,every node/.append style={inner sep=0pt},
 piece/.style={line width=1.7pt,line join=round,line cap=round},
 sg/.style={font=\footnotesize,draw=##1!55,fill=##1!10,line width=.3pt,rounded corners=1pt,minimum width=.41cm,minimum height=.41cm}]
 \foreach \xs/\sh in {0/0,15/1}{
  \begin{scope}[shift={(\xs,0)}]
   \fill[black!7] (-5.4,1.55) rectangle (6.4,4.7) (-5.4,-2.7) rectangle (6.4,.45);
   \node[slab,anchor=west] at (-5.1,4.25) {\LupperHalf}; \node[slab,anchor=east] at (6.1,-2.25) {\LlowerHalf};
   \draw[piece,colD] (-2,-2)--(-1,-2)--(-1,-1)--(0,-1)--(0,0);
   \draw[colD,line width=1.7pt,dash pattern=on 2pt off 2.4pt] (-2.1,-2)--(-3.1,-2);
   \draw[piece,colA] (\sh,2)--++(1,0)--++(0,1)--++(1,0)--++(0,1);
   \draw[colA,line width=1.7pt,dash pattern=on 2pt off 2.4pt] (\sh+2,4.1)--(\sh+2,4.7);
  \end{scope}}
 \node[lab,anchor=base] at (.5,5.25) {(a)~~\LglueTwo}; \node[lab,anchor=base] at (15.5,5.25) {(b)~~\LglueThree};
 \draw[piece,black] (0,0)--(0,2); \draw[fill=white,line width=.6pt] (0,1) circle (2pt);
 \draw[piece,black] (15,0)--(15,1)--(16,1)--(16,2);
 \draw[colB,line width=1.4pt] (14.62,.62)--(15.38,1.38) (15.62,.62)--(16.38,1.38);
 \node[slab] at (8,-3.55) {\LreadSigns};
 \foreach \s/\c [count=\k from 0] in {+/colD,-/colD,+/colD,-/colD,+/black,-/black,-/colA,+/colA,-/colA,+/colA} \node[sg=\c] at (-3.55+.9*\k,-4.55) {$\s$};
 \foreach \s/\c [count=\k from 0] in {+/colD,-/colD,+/colD,-/colD,+/black,-/black,+/black,-/colA,+/colA,-/colA,+/colA} \node[sg=\c] at (11+.9*\k,-4.55) {$\s$};
 \draw[colB,line width=1pt] (.95,-5.15)--(.95,-5.4)--(1.85,-5.4)--(1.85,-5.15); \node[lab,anchor=north] at (1.4,-5.6) {\LglueBad};
 \draw[black!55,line width=.6pt] (16.4,-5.15)--(16.4,-5.4)--(17.3,-5.4)--(17.3,-5.15); \node[lab,anchor=north] at (16.85,-5.6) {\LglueGood};
\end{tikzpicture}}
\newcommand{\figCount}{%
\begin{tikzpicture}[x=.0175cm,y=-.0175cm,every node/.append style={inner sep=0pt}]
 \draw[black!55,line width=.45pt] (200,80)--(480,60) (200,80)--(480,96) (200,80)--(480,132) (200,220)--(480,132) (200,220)--(480,204) (200,220)--(480,240);
 \draw[colD,line width=1.2pt] (200,150)--(480,60) (200,150)--(480,96) (200,150)--(480,204) (200,150)--(480,240);
 \draw[colB,line width=1.2pt] (200,80)--(480,168) (200,220)--(480,168);
 \fill (200,80) circle (2.1pt) (200,220) circle (2.1pt) (480,60) circle (2.1pt) (480,96) circle (2.1pt) (480,132) circle (2.1pt) (480,204) circle (2.1pt) (480,240) circle (2.1pt);
 \fill[colD] (200,150) circle (3pt); \fill[colB] (480,168) circle (3pt);
 \node[lab,anchor=base] at (200,30) {\LcntIn}; \node[lab,anchor=base] at (340,30) {\LcntLine}; \node[lab,anchor=base] at (480,30) {\LcntOut};
 \node[lab,anchor=east,colD] at (184,150) {\LcntFrom}; \node[lab,anchor=west,colB] at (496,168) {\LcntTo};
 \node[lab,anchor=base] at (200,278) {\LcntLeft}; \node[lab,anchor=base] at (480,278) {\LcntRight};
\end{tikzpicture}}
\begin{document}
\title{\bfseries Absence of infinite trajectories in the\\ two-dimensional Lorentz mirror model}
\author{Zhenhao Cai\thanks{Weizmann Institute of Science.} \and Haoyu Liu\thanks{Peking University.}}
\date{}
\maketitle
\thispagestyle{plain}
\vspace{-1cm}

\begin{abstract}
\noindent
At each site of the square lattice we place, independently and with probability $p$, a two-sided diagonal mirror; the two orientations are equally likely. A light ray travels along the edges of the lattice and is reflected by the mirrors. We prove that for every fixed $0<p<1$, almost surely every light ray returns to its starting edge after finitely many steps and is therefore periodic.
\end{abstract}

{\small\noindent\textbf{Keywords.} Lorentz mirror model, percolation.\par
\par}
\medskip

{\small\tableofcontents}

\section{Introduction}\label{sec:intro}

\subsection{The model and the result}\label{sec:model}

A light ray moves along the edges of the square lattice $\Z^2$. Independently at each site we place a two-sided mirror of slope $+1$ with probability $p/2$, a two-sided mirror of slope $-1$ with probability $p/2$, and no mirror with probability $1-p$. When the ray arrives at a mirror it turns through a right angle according to the law of reflection. When it arrives at an empty site it goes straight on. The mirrors are placed once and for all and do not move. This is the fixed-mirror model of Ruijgrok and Cohen \cite{RuijgrokCohen}.

\begin{theorem}\label{thm:main}
Let $0<p<1$. With probability one, every light ray returns to its initial directed edge after a finite positive number of steps.
\end{theorem}

A ray that has come back to its initial directed edge repeats its motion from then on, so the theorem says that all light rays are periodic. The density $p$ is fixed throughout the paper.

\subsection{Background}\label{sec:background}

The two boundary cases are simple. For $p=0$ every trajectory is a straight line. For $p=1$ every trajectory is closed: the mirrors can be identified with the open and closed bonds of percolation at density $1/2$ on a diagonal square lattice, and since there is no percolation at this density \cite{Harris}, the origin is almost surely surrounded by a circuit of suitably oriented mirrors; see Grimmett \cite[Section~13.3]{Grimmett}. For $0<p<1$ this argument breaks down. Two rays can pass straight through the same empty site, and so a closed trajectory can be crossed by another one.

Simulations by Ziff, Kong and Cohen \cite{ZiffKongCohen} suggested that all trajectories are closed at every positive density of mirrors. Kraemer and Sanders \cite{KraemerSanders} studied the fraction of edges of a large square that lie on trajectories leaving the square, with an argument that relies on numerically estimated exponents. The expected value of this fraction tends to the probability that a given edge lies on an infinite trajectory: every infinite trajectory leaves the square, and an edge at distance at least $r$ from the boundary can lie on a trajectory leaving the square only if this trajectory reaches distance $r$ from the edge.

Several rigorous results for $0<p<1$ are known. Quas \cite{Quas} proved that the number of infinite trajectories is almost surely $0$, $1$ or $\infty$, and that the two halves of an infinite trajectory meet infinitely often. Zerner \cite{Zerner} constructed other planar graphs on which such repeated meetings coexist with infinite trajectories. Kozma and Sidoravicius \cite{KozmaSidoravicius} proved that a ray started at the origin leaves $[-r,r]^2$ with probability at least $1/(2r+1)$ for every $r\ge1$, so long excursions are not rare. On an even cylinder, Li \cite{Li} obtained a polynomial bound on the localization length. A closely related crossing count with periodic transverse boundary conditions appears in Chiffaudel and Lefevere \cite{ChiffaudelLefevere}.

The overall strategy of the present proof and many of its individual arguments are adapted from Misaki's work on random interchange on the square lattice \cite{Misaki}; all proofs are given here in full, and no result of that paper is used as an input.

\subsection{The idea of the proof}\label{sec:idea}

Start from an edge and follow the light ray forwards and backwards as far as it goes. In this way we obtain the \emph{trajectory} of the edge. Every edge lies on exactly one trajectory. A trajectory is either a finite cycle, or it goes to infinity in both directions; in the second case we call it an \emph{infinite trajectory}. The theorem says that almost surely there is no infinite trajectory.

The whole paper uses one basic operation: we change the mirror at a site. The four edges that meet at a site are connected in pairs, and there are three ways to do this: straight on, or with a turn according to one of the two orientations of the mirror; see Figure~\ref{fig:pairings}. The states of all sites together form the \emph{field}. All three ways have positive probability. So if we replace one of them by another, probabilities change only by a bounded factor, but the trajectories that pass through this site now lead to different places. The constructions behind the two estimates below make such changes at only a few sites.

\begin{figure}[!ht]
\centering\figPairings
\caption{The three states of a site: its four edges are connected in pairs in one of three ways.}\label{fig:pairings}
\end{figure}

\subsubsection*{Two estimates that contradict each other}

Let $\theta$ be the probability that a given edge lies on an infinite trajectory. The theorem is equivalent to $\theta=0$. We assume $\theta>0$ and derive a contradiction.

The proof is about one sequence of numbers $K_i$. For $n\ge1$ let $h(n)$ be the probability that a ray which enters a vertical strip of $n$ columns through a given edge on its left side leaves the strip through its right side. Put
\[
 K_i=2^i\,h(2^i),\qquad i=0,1,2,\dots .
\]
Thus $K_i$ is the expected number of rays that cross the strip of width $2^i$ if one ray is launched from each of $2^i$ consecutive entrances. If $\theta>0$, then the following two statements hold:
\begin{align}
 \textbf{(I)}\quad & \sum_{i\ge0}\frac1{K_i}<\infty ; \label{eq:I}\\
 \textbf{(II)}\quad & \log K_i=o(\log i)\quad\text{as } i\to\infty. \label{eq:II}
\end{align}
Statement (I) says that $K_i$ has to grow fast enough. Statement (II) says that $K_i$ grows more slowly than every positive power of $i$. They cannot both be true: by (II) we have $K_i\le (i+2)^{1/2}$ for all large $i$, and then the series in (I) diverges. This contradiction proves $\theta=0$.

We now explain where (I) and (II) come from. The proof of (I) needs infinitely many infinite trajectories, so at the end we also have to exclude the case of exactly one.

\subsubsection*{Where (I) comes from: closing an infinite trajectory}

\para{Construction} Suppose that a fixed edge $\eo$ at the origin lies on an infinite trajectory. By changing the mirrors at only two sites we want to put $\eo$ on a finite cycle of size about $2^i$.

In an annulus at distance about $2^i$ from the origin there are about $K_i$ pieces of trajectories that go around the origin and do not contain $\eo$. The reason is that about $K_i$ rays cross a strip of width $2^i$, and that crossings of several strips can be joined to form a piece that goes around once. By a piece we mean the part of a trajectory between its entrance into a square of size about $2^i$ and its next exit, not the whole trajectory; it may also belong to the infinite trajectory of $\eo$, which can leave the square and come back.

Choose one of these pieces, call it $S$, and let $s$ and $s'$ be its two ends. After going around once, $S$ crosses itself and encloses $\eo$. So both ends of the infinite trajectory have to meet $S$; see Figure~\ref{fig:closing}. A change of the mirrors at the two sites where they meet connects these two ends with each other along $S$. The result is a closed trajectory through $\eo$ whose size is of order $2^i$.

\begin{figure}[!ht]
\centering\figClosing
\caption{The origin of (I), schematically. (a) Both ends of the infinite trajectory of $\eo$ (blue) have to meet $S$ (orange), which goes around the origin; here this happens at $\alpha$ and $\beta$. The annulus at distance about $2^i$ from the origin is grey. The thin lines are other choices for $S$; there are about $K_i$ choices in total. (b) A mirror placed at $\alpha$ changes the way in which the four edges there are connected. (c) After the same change at $\beta$, the edge $\eo$ lies on a closed trajectory of size about $2^i$ (thick line). For the proof see Lemma~\ref{lem:Ci}.}\label{fig:closing}
\end{figure}

\para{Counting} How does this give a probability? If every original field can be changed in $m$ ways, and every changed field arises from at most $M$ original fields, then the probability of the situation after the change is at least a constant times $m/M$ times the probability of the original situation (Lemma~\ref{lem:inverse}). Here the original situation is that $\eo$ lies on an infinite trajectory, and its probability is $\theta>0$. There are about $K_i$ choices for $S$, so $m$ is about $K_i$. To recover the original field from the changed one it is enough to know $s$ and $s'$, and for each of them there are at most a constant times $K_i$ possibilities, so $M$ is at most a constant times $K_i^2$. Hence the probability that $\eo$ lies on a closed trajectory of size about $2^i$ is at least a constant times $K_i/K_i^2=1/K_i$.

\para{Summation} The edge $\eo$ lies on only one trajectory, and a closed trajectory has only one size. So for different $i$ these events are almost mutually exclusive: at most five of them can occur at the same time, and therefore the sum of their probabilities is at most $5$. This is (I). Only exclusiveness is used here; no independence is needed.

\subsubsection*{Where (II) comes from: controlling the mean square displacement}

\para{From crossings to displacement} Crossing a wide strip means travelling far, so $K_i$ is controlled by a mean square displacement. Let $X_l$ be the displacement of a ray after $l$ steps, let $\tau$ be an independent geometric time with mean $t$, and put
\[
 D(t)=\frac1t\,\E\bigl[\one\{\text{the ray has not returned before or at time }\tau\}\,\abs{X_\tau}^2\bigr].
\]
If the ray moved like a diffusion, that is, if it travelled a distance of about $\sqrt l$ in $l$ steps, then $D$ would be bounded. We show that $\Ks_i\le C\,\Ds(4^i)$, where
\[
 \Ks_i=\max(1,K_0,\dots,K_i),\qquad \Ds(t)=1+\sup_{1\le s\le t}D(s).
\]
So it is enough to show that $D$ grows very slowly, that is, that its derivative is small.

\para{What the derivative means} Put independent marks with density $1/t$ on the edges. From an edge $x$ follow its trajectory to both sides, and let $a$ and $b$ be the first marks met on the two sides. A computation shows that $D'(t)$ is a positive multiple of $-\E[(a-x)\cdot(b-x)]$. If $a$ and $b$ lie on opposite sides of $x$, the inner product $(a-x)\cdot(b-x)$ is negative. So $D$ grows only if trajectories tend to keep going, which makes this inner product negative on average.

\para{Why this mean is small} Roughly speaking, the distance of $a$ and $b$ from $x$ is of order $\sqrt t$, so the inner product itself is typically of order $t$. What we have to show is that its mean is much smaller than $t$, in other words, that positive and negative values almost cancel. To this end we take two edges $x$ and $y$ of a small square, cut the trajectories at these two edges, and reconnect the four loose ends in a different way; see Figure~\ref{fig:reconnect}. This can be achieved by changing a few mirrors in the small square, at a bounded cost in probability. If trajectories tended to keep going, such a change would lower the mean of the sum of the squared distances between neighbouring marks by an amount of order $t$. But this mean is determined by many marks that are far away from each other, and a local change cannot have such a systematic effect on it. So $\E[(a-x)\cdot(b-x)]$ is much smaller than $t$, and $\abs{tD'(t)}$ is small.

\begin{figure}[!ht]
\centering\figReconnect
\caption{The origin of (II), schematically. Black dots are marks, and the light green segments join neighbouring marks on the same trajectory. (a) Two trajectories pass through the same small square (grey), at $x$ and at $y$, and both keep going. (b), (c) The two ways to reconnect them after they have been cut at $x$ and $y$; nothing changes outside the small square. In this example the sum of the squared lengths of the green segments changes from $61$ (in suitable units) to $14$ or $47$, so on average it drops to one half. The precise statements are Lemmas~\ref{lem:energy} and~\ref{lem:smallchange}.}\label{fig:reconnect}
\end{figure}

\para{The exceptional case} If $x$ and $y$ lie on the same trajectory with no mark between them, the reconnection does not change which marks are neighbours, and the argument fails. So we also have to show that a single trajectory rarely fills a fixed fraction of a small square. If this happened often, the same local change would split such a trajectory into two large pieces, then split one of these again, and so on. This would produce many large cycles of comparable length, and such configurations are very rare.

\para{Summation} A quantitative version of this argument gives the following: when $t$ increases from $2^j$ to $2^{j+1}$, the logarithm of $\Ds(t)$ increases by at most $C\delta_j$. Up to a summable error, $\delta_j$ is the probability that the length of the trajectory of $\eo$ lies in a certain window around $2^j$; the lengths of the large cycles mentioned above lie in such a window. Since $\eo$ lies on only one trajectory, and every fixed length lies in only finitely many windows, one can deduce that $\sum_{j<2i}\delta_j=o(\log i+\log\Ks_i)$. Together with $\Ks_i\le C\,\Ds(4^i)$ this gives
\[
 \log\Ks_i\le C+C\sum_{j<2i}\delta_j=o(\log i+\log\Ks_i),
\]
and hence $\log\Ks_i=o(\log i)$, which is (II). As in (I), the decisive fact is a simple one: an edge lies on only one trajectory.

\subsubsection*{Excluding exactly one infinite trajectory: a sign that cannot exist}

\para{Why this step is needed} The construction for (I) requires $K_i\to\infty$. This is true if there are infinitely many infinite trajectories: the larger a square is, the more infinite trajectories visit it, and each of them has to go from the square to places far away, so there are more and more crossings of wide strips. By the theorem of Quas, the number of infinite trajectories is almost surely $0$, $1$ or $\infty$. So it remains to exclude the case of exactly one.

Suppose that there is exactly one infinite trajectory, and denote it by $\mathcal P$. We first use the positions of the mirrors to define a sign on every edge of $\mathcal P$ that changes at every step along $\mathcal P$. Then we show that such a sign cannot exist. Figure~\ref{fig:colour} shows the construction of the sign in four steps, which we now explain.

\begin{figure}[!ht]
\centering\figColour
\caption{From the chessboard to the sign along the trajectory, for a random sample of mirrors. The blue line is the backbone of $\mathcal P$, and all other lines are finite cycles; those near the frame have been closed at the frame. (a) The chessboard: the colour changes across every edge. (b) Only the inside of the orange cycle is inverted: $A$ has changed and $B$ has not, and now they have the same colour. (c) The inside of every finite cycle is inverted: the colour changes only across the backbone. On the way from $A$ to $F$ every step crosses an edge of a finite cycle, and the colour never changes. (d) $\mathcal P$ is oriented so that the dark side is on its left. Edges that start from an even site (full dot) get the sign $+$, and edges that start from an odd site (open dot) get the sign $-$. For the proofs see Lemmas~\ref{lem:colour} and~\ref{lem:chi}.}\label{fig:colour}
\end{figure}

\para{Colouring} $\mathcal P$ may cross itself. We cut off all the loops that it makes and count them as finite cycles as well. The path that remains is called the \emph{backbone} of $\mathcal P$. Then every edge lies either on a finite cycle or on the backbone.

The edges of the lattice divide the plane into unit squares (called faces in Section~\ref{sec:unique}). First colour these squares dark and light like a chessboard; see Figure~\ref{fig:colour}(a). At this stage the colour changes across every edge. Then, for every finite cycle, invert the colours of all squares inside it; if the cycle crosses itself, a square counts as inside if the cycle winds around it an odd number of times. The effect can be seen from two pairs of squares in the figure.
\begin{itemize}
\item $A$ and $B$ are separated by an edge of the orange cycle. When the inside of the orange cycle is inverted, $A$ is inside and changes, while $B$ is outside and does not. So $A$ and $B$ now have the same colour. When the inside of another cycle is inverted, $A$ and $B$ are either both inside or both outside. So either both change or neither does, and their colours remain equal.
\item $C$ and $D$ are separated by an edge of the backbone. This edge does not lie on any finite cycle, so in every inversion either both $C$ and $D$ change or neither does. Their colours are different at the beginning, and they are still different at the end.
\end{itemize}
So when all inversions have been made, the colour no longer changes across the edges of finite cycles, but only across the backbone. On one side of the backbone we can walk from any square to any other, one square at a time, without crossing the backbone; an example is the walk from $A$ to $F$ in Figure~\ref{fig:colour}(c). The colour does not change at any step, so the whole side has one colour. Hence one side of the backbone is dark, and the other side is light.

Two points need a comment. First, every square is inside only finitely many cycles (Lemma~\ref{lem:finite}), so it makes sense to carry out the inversion for all of them. Second, after the loops have been cut off, the backbone may still cross itself finitely many times. Then there are finitely many additional bounded regions, and the colours in them may be different. This does not affect the colours far away, and only these are used below.

\para{From colours to a sign} The backbone divides the plane into two sides; no colouring is needed for this. The purpose of the colouring is to decide which of the two sides is the dark one: this is determined by the chessboard and the mirrors, and involves no choice. Orient $\mathcal P$ in such a way that the dark side is to the left of the backbone. As the ray moves along $\mathcal P$, the parity of $x_1+x_2$ at the current site $x$ changes at every step. Give the sign $+$ to every edge that starts from an even site and the sign $-$ to every edge that starts from an odd site. This sign alternates along $\mathcal P$; see Figure~\ref{fig:colour}(d). Moreover, it does not depend on the choice of the origin. Indeed, if the origin is moved by one step, then dark and light are interchanged on the chessboard, and so the orientation of $\mathcal P$ is reversed. At the same time even and odd sites are interchanged. The two changes cancel, and every edge keeps its sign. So the sign is determined by the mirrors alone.

\para{Joining with the wrong parity} A quantity that is determined by the mirrors can always be approximated, with an arbitrarily small error, by a quantity that looks only at the mirrors nearby. So the signs on a long piece of a trajectory depend essentially only on the mirrors near this piece. Now take two very long pieces, one in the lower half-plane and one in the upper half-plane. They use disjoint sets of mirrors and are therefore independent.

Between the two half-planes we leave one row of sites, and there we join the two pieces. This can be done in two ways: either straight on, and then the joint has two steps, or with two mirrors, and then it has three; see Figure~\ref{fig:glue}. The signs on the two pieces are the same in both cases: the second way only shifts the upper piece by one step, and the sign does not depend on the choice of the origin. But the two joints differ by exactly one step. So for one of them the signs do not match: they alternate before the joint and after the joint, but not across it.

\begin{figure}[!ht]
\centering\figGlue
\caption{Two ways to join two independent pieces of a trajectory, schematically. In both pictures the piece in the lower half-plane (blue) is the same, and the piece in the upper half-plane (green) is the same up to a translation. So the signs on the two pieces are the same as well. The signs of the edges are listed below in the order in which the ray meets them. (a) A straight joint with two steps: the last sign of the joint and the first sign of the green piece are both $-$. (b) A joint with two mirrors and three steps: the signs match. If all signs on one of the pieces are reversed, then they match in (a) and do not match in (b). For the proof see Section~\ref{sec:glue}.}\label{fig:glue}
\end{figure}

\para{Contradiction} The true sign alternates along the whole of $\mathcal P$, so it is only its approximation that can fail to match at a joint. An approximation may contain errors, and therefore an occasional mismatch is no contradiction. The contradiction is that mismatches are too frequent.

Multiply the approximate sign that the ray sees at time $t$ by $(-1)^t$. The result does not change as long as the signs alternate. If the ray is just now at a joint where the signs do not match, then the average of the result over the last $n$ steps is close to $\pm1$, and its average over the next $n$ steps is close to $\mp1$. This is restricted by an elementary inequality (Lemma~\ref{lem:averages}): for $n=2^j$, the expected square of the difference between the two averages, summed over all $j$, is at most $4$.

But joints with a mismatch are not rare. After a ray has entered a half-plane, the probability that it stays there for $n$ steps is of order $1/\sqrt n$; here we use that $K_i$ is bounded if there is exactly one infinite trajectory. The two pieces are independent. So at a given time the ray is at such a joint with a probability of at least order $1/n$, and in $n$ successive steps this happens at least once with a probability of at least order $1/\log n$. For $n=2^j$ the last order is $1/j$, and $\sum_j1/j=\infty$. This contradicts the inequality. So there is not exactly one infinite trajectory.

\subsubsection*{Putting the parts together}

Section~\ref{sec:unique} excludes the case of exactly one infinite trajectory. Section~\ref{sec:annuli} deduces that $K_i\to\infty$ and proves (I). Sections~\ref{sec:fast}--\ref{sec:end} prove (II) and end with the contradiction. Figure~\ref{fig:logic} shows how the sections depend on each other.

\begin{figure}[!ht]
\centering\figLogic
\caption{The structure of the proof. All statements in Sections~\ref{sec:unique}--\ref{sec:end} are proved under the assumption $\theta>0$, which is refuted at the end.}\label{fig:logic}
\end{figure}

\subsection{A suggested order of reading}\label{sec:howto}

\emph{First reading.} Read Section~\ref{sec:tools}, in particular the counting principle (Lemma~\ref{lem:inverse}) and the exchange of two arcs (Lemma~\ref{lem:exchange}). Then read only the statements of Proposition~\ref{prop:long} (long crossings), Proposition~\ref{prop:local} (exchange inside a square), Proposition~\ref{prop:unique} (no unique infinite trajectory), Theorem~\ref{thm:summable} (statement (I)), Theorem~\ref{thm:disp} (crossings and displacement), Theorem~\ref{thm:occ} (occupation of a square) and Proposition~\ref{prop:derivative} (the derivative of $D$). Section~\ref{sec:end} combines them and finishes the proof. The pictures in Section~\ref{sec:idea} can be consulted at any time: Figure~\ref{fig:closing} belongs to Section~\ref{sec:annuli}, Figure~\ref{fig:reconnect} to Section~\ref{sec:derivative}, and Figures~\ref{fig:colour} and~\ref{fig:glue} to Section~\ref{sec:unique}.

\emph{What is assumed.} The proof uses only standard facts of probability theory. Other papers are quoted in order to indicate where an idea comes from; no quoted result is used without proof.

\emph{Second reading.} The proofs in Sections~\ref{sec:conc}--\ref{sec:local} are the technical basis. Sections~\ref{sec:unique}, \ref{sec:annuli}, \ref{sec:fast}, \ref{sec:occ} and \ref{sec:derivative} can then be read in any order, except that Section~\ref{sec:annuli} uses the result of Section~\ref{sec:unique}, and Section~\ref{sec:fast} uses the result of Section~\ref{sec:annuli}.
\section{Definitions and basic tools}\label{sec:tools}

\subsection{Conventions}

For $x=(x_1,x_2)\in\R^2$ we write $\norm{x}=\max(\abs{x_1},\abs{x_2})$ and $\abs{x}$ for the Euclidean norm. Distances and diameters are measured in the maximum norm $\norm{\cdot}$. The Euclidean norm is used only for the displacement of rays in Sections~\ref{sec:fast}--\ref{sec:end}. We write $\Lambda_r=\{x\in\Z^2:\norm x\le r\}$.

The letters $c$ and $C$ denote positive finite constants, small and large respectively, whose values may change from line to line. They may depend on $p$ and on fixed numbers such as aspect ratios. In Sections~\ref{sec:unique}--\ref{sec:end}, where $\theta>0$ is assumed, they may also depend on $\theta$. They never depend on the scale $i$, on the time $t$, or on the edges and sites under consideration. A constant that has to be remembered carries an index. The logarithm $\log$ is natural and $\log_2$ has base $2$.

\subsection{Pairings and trajectories}

Four edges meet at a site $x$. The halves of these edges at $x$ are called the \emph{ends} at $x$ and are denoted by N, E, S, W.

\begin{definition}[Pairings]\label{def:pairing}
A \emph{pairing} at $x$ is a partition of the four ends at $x$ into two pairs. There are exactly three pairings, and they correspond to the three states of a site (Figure~\ref{fig:pairings}):
\begin{center}
\begin{tabular}{lll}
no mirror: & $\{\mathrm N,\mathrm S\},\{\mathrm E,\mathrm W\}$ & with probability $1-p$,\\
mirror of slope $+1$: & $\{\mathrm W,\mathrm N\},\{\mathrm S,\mathrm E\}$ & with probability $p/2$,\\
mirror of slope $-1$: & $\{\mathrm W,\mathrm S\},\{\mathrm N,\mathrm E\}$ & with probability $p/2$.
\end{tabular}
\end{center}
The \emph{field} $\omega=(\omega_x)_{x\in\Z^2}$ is the family of all pairings; the $\omega_x$ are independent. A ray that enters $x$ through one end leaves $x$ through the end paired with it.
\end{definition}

Since $0<p<1$, all three pairings have positive probability. At any site we may therefore replace the given pairing by any other one, and this changes probabilities only by a bounded factor. This is the basic operation of the paper. We put
\begin{equation}\label{eq:Gamma}
 \eta=\min(p/2,\,1-p),\qquad \Gamma=\frac{\max(p/2,\,1-p)}{\eta}\ \ge1 .
\end{equation}

\begin{definition}[Trajectories and periods]\label{def:traj}
Join two undirected edges of $\Z^2$ if they have a common endpoint at which their ends are paired. Every edge then has exactly two neighbours, one at each of its endpoints. The connected components are therefore finite cycles or doubly infinite paths. We call them \emph{trajectories}. The \emph{period} $\ell(e)\in\N\cup\{\infty\}$ of an edge $e$ is the number of edges of the trajectory that contains $e$.
\end{definition}

Two consequences will be used all the time.
\begin{enumerate}[label=(\alph*)]
\item A light ray started on a directed edge $e$ runs along the trajectory of $e$. It does not use any undirected edge twice before it has run through the whole trajectory, and after $\ell(e)$ steps it is back on $e$ with its initial direction.
\item Every passage through a site uses two of its four ends. A site is therefore visited at most twice in total, either twice by the same trajectory or once by each of two trajectories.
\end{enumerate}

Let $\eo$ be the edge from $(0,0)$ to $(0,1)$ and put
\begin{equation}\label{eq:theta}
 \theta=\P\bigl(\ell(\eo)=\infty\bigr).
\end{equation}
The law of the field is invariant under translations, under rotations by a right angle and under reflections in the axes and the diagonals; this is where the two orientations of the mirrors have to be equally likely. Hence $\P(\ell(e)=\infty)=\theta$ for every edge $e$. There are only countably many edges. So Theorem~\ref{thm:main} is equivalent to $\theta=0$.

\subsection{Domains, ports, arcs and cuts}\label{sec:ports}

We shall study pieces of trajectories in finite regions. The following terms are used throughout.

\begin{definition}[Ports, arcs, tips]\label{def:ports}
Let $V$ be a finite set of sites, called a \emph{domain}. An edge is an \emph{internal edge} of $V$ if both its endpoints are in $V$, and a \emph{boundary edge} if exactly one is; the \emph{edges of} $V$ are its internal and boundary edges.
\begin{enumerate}[label=(\alph*)]
\item Cut every boundary edge at its midpoint and keep the half attached to $V$. The loose ends are the \emph{ports} of $V$.
\item We follow the pairings from a port. The path cannot repeat an edge, so it ends at another port. This path, including the half-edges at its two ends, is a \emph{port arc}, or simply an \emph{arc}. All other paths in $V$ are closed cycles.
\item An internal edge may be cut at its midpoint as well. This creates two further ports, which we call the two \emph{tips} of the cut.
\item The domain with its pairings and cuts is a \emph{network}. Its arcs match the ports in pairs. For a port $a$ we write $\pi(a)$ for the port at the other end of the arc that starts at $a$.
\item A \emph{visit} is a passage of a path through a site. An arc with $l$ visits consists of $l-1$ internal edges and two half-edges. The \emph{diameter} of an arc is the diameter of this polygonal path.
\end{enumerate}
\end{definition}

Two different arcs of a network have no edge in common. We say that two paths without common edges \emph{meet} if they visit a common site. If two different arcs meet at $v$, then each of them visits $v$ exactly once, and the two visits together use all four ends at $v$.

\subsection{The counting principle for local changes}

Most probability estimates in this paper follow one pattern. We start from a field in some event $\mathcal A$, change the pairings at a few sites, and obtain a field in another event $\mathcal O$. We use four words for this.
\begin{itemize}
\item \emph{Input}: the field before the change, denoted by $\omega$.
\item \emph{Choice}: one way to make a change, denoted by a label $\nu$. Together with $\omega$ it determines which sites are changed and which new pairing is put at each of them. The same input usually has many choices.
\item \emph{Output}: the field after the change, denoted by $\omega^\nu$. If it does not matter how the output was obtained, we denote it by $\omega'$.
\item \emph{Inverse}: an inverse of $\omega'$ is a pair $(\omega,\nu)$ with $\omega^\nu=\omega'$, that is, one way in which $\omega'$ can be obtained.
\end{itemize}
We always assume that the labels $\nu$ come from a finite or countable set and that all objects are measurable.

The estimate depends on two numbers: how many choices an input has, and how many inverses an output has. A small example shows why.
\begin{center}
\figCount
\end{center}
The points on the left are inputs, the points on the right are outputs, and every line is a choice. Counted from the left, every input has $4$ choices; counted from the right, every output has $2$ inverses. Both ways of counting give the same number of lines, so there are $4/2=2$ times as many outputs as inputs. In general, the more choices and the fewer inverses there are, the more outputs there must be.

For fields, numbers have to be replaced by probabilities. The fields at the two ends of a line differ at no more than $k$ sites. Replacing one pairing by another at a single site changes the probability by a factor of at most $\Gamma$; see \eqref{eq:Gamma}. So in the comparison of the two sides only a factor $\Gamma^k$ is lost. The following lemma makes this precise.

\begin{lemma}[Counting inverses]\label{lem:inverse}
Suppose that every choice changes no more than $k$ sites.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Basic form)} Suppose that every field in an event $\mathcal A$ has at least $n_1$ choices, that all outputs obtained in this way lie in an event $\mathcal O$, and that every field in $\mathcal O$ has at most $n_2$ inverses. Then
\begin{equation}\label{eq:ratio}
 \P(\mathcal A)\le \Gamma^k\,\frac{n_2}{n_1}\,\P(\mathcal O).
\end{equation}
\item \textup{(General form)} Let every choice have a weight $w_\nu(\omega)\ge0$. Suppose that the function $B\ge0$ has the following property: for every field $\omega'$, the weights of all inverses of $\omega'$ add up to at most $B(\omega')$, that is,
\begin{equation}\label{eq:inverseB}
 \sum_{(\omega,\nu)\,:\,\omega^\nu=\omega'} w_\nu(\omega)\le B(\omega').
\end{equation}
Then for every function $F\ge0$
\begin{equation}\label{eq:inverse}
 \E\Bigl[\,\sum_\nu w_\nu(\omega)\,F(\omega^\nu)\Bigr]\le \Gamma^k\,\E\bigl[B(\omega')F(\omega')\bigr].
\end{equation}
Here $\omega$ on the left and $\omega'$ on the right are both random fields with the law of the field.
\end{enumerate}
\end{lemma}

The small example above corresponds to (a) with $n_1=4$ and $n_2=2$. In \eqref{eq:inverse} the left side counts forwards from the inputs, and the right side counts backwards from the outputs. The function $F$ decides which outputs are counted: for example, with $F=\one_{\mathcal O}$ only the outputs in $\mathcal O$ are counted. If all weights are $1$, the left side of \eqref{eq:inverseB} is the number of inverses of $\omega'$.

\begin{proof}
We prove (b) first. We divide the pairs $(\omega,\nu)$ into classes. Two pairs belong to the same class if they have the same label $\nu$, the same set $U$ of changed sites, the same old pairings on $U$ and the same new pairings on $U$. Since there are countably many labels and $U$ is finite, there are only countably many classes.

Fix one class. For every input in this class the change is exactly the same: it replaces one fixed pattern on $U$ by another fixed pattern and leaves everything else as it is. This has two consequences.
\begin{itemize}
\item Different inputs lead to different outputs. So every field $\omega'$ has at most one inverse in this class. If there is one, let $W(\omega')$ be its weight; if there is none, let $W(\omega')=0$.
\item $U$ has at most $k$ sites, so the probabilities of the two patterns differ by a factor of at most $\Gamma^k$.
\end{itemize}
Hence the contribution of this class to the left side of \eqref{eq:inverse} is at most $\Gamma^k\,\E[W(\omega')F(\omega')]$. Now we sum over all classes. For every $\omega'$, the values $W(\omega')$ of all classes add up to the total weight of all inverses of $\omega'$, which is at most $B(\omega')$ by \eqref{eq:inverseB}. This proves \eqref{eq:inverse}.

Now we prove (a). We keep only the inputs in $\mathcal A$ and use (b) with all weights equal to $1$, $F=\one_{\mathcal O}$ and $B=n_2\one_{\mathcal O}$. Then the left side of \eqref{eq:inverse} is at least $n_1\P(\mathcal A)$, and the right side is equal to $\Gamma^k\,n_2\,\P(\mathcal O)$.
\end{proof}

\begin{remark}[How the lemma is used]\label{rem:inverse}
In words, \eqref{eq:ratio} says: divide the number of inverses by the number of choices. In part (I) of Section~\ref{sec:idea}, for example, $\mathcal A$ is the event that $\eo$ lies on an infinite trajectory, and $\mathcal O$ is the event that $\eo$ lies on a finite cycle of size about $2^i$. A choice is the choice of a piece $S$, so $n_1$ is about $K_i$. An inverse is determined by $s$ and $s'$, so $n_2$ is at most a constant times $K_i^2$. Two sites are changed each time, so $k=2$.

It is essential that the changed sites need not be recorded, because a list of all possible sites would make $n_2$ far too large. The rule in Lemma~\ref{lem:exchange} below is designed to recover them for free.

The general form (b) is used in two situations. In the first one the number of inverses depends on the output, and then $B$ is random. The second one is Proposition~\ref{prop:local}: there one of many choices is picked at random, and $w_\nu(\omega)$ is the probability that $\nu$ is picked. Everywhere else in this paper the weights are $1$.

Two additions are immediate from the proof. Independent extra randomness, such as marks on the edges, may be part of $\omega$ as long as the change leaves it alone. And if $\mathcal N$ is a null set, then $F=\one_{\mathcal N}$ shows that almost surely no choice leads into $\mathcal N$. Hence a local change can never turn an event of positive probability into an impossible one.
\end{remark}

\subsection{Stationarity}

\begin{lemma}[Three invariance facts]\label{lem:stationary}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The field is mixing under translations: for all events $\mathcal A,\mathcal B$ we have $\P(\mathcal A\cap(\mathcal B+z))\to\P(\mathcal A)\P(\mathcal B)$ as $\norm z\to\infty$, where $\mathcal B+z$ is the event $\mathcal B$ translated by $z$. In particular, a translation invariant event has probability $0$ or $1$.
\item Let a direction be chosen uniformly at random and independently of the field. Let $e_0$ be the directed edge that leaves the origin in this direction, let $e_1,e_2,\dots$ be the directed edges that a ray traverses after $e_0$, and $e_{-1},e_{-2},\dots$ those that it traversed before. Let $\Shift$ be the map that moves the origin of the coordinates to the endpoint of $e_0$ and takes $e_1$ as the new initial edge. Then $\Shift$ is invertible and preserves the joint law of the field and the direction \textup{(}Quas \textup{\cite[p.~232]{Quas})}. The same is true if the edges carry additional independent identically distributed marks.
\item Let $m(x,y)\ge0$, $x,y\in\Z$, be random numbers whose joint law is invariant under the simultaneous shifts $(x,y)\mapsto(x+z,y+z)$. Then
\begin{equation}\label{eq:mtp}
 \sum_{y\in\Z}\E\,m(0,y)=\sum_{y\in\Z}\E\,m(y,0).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For events that depend on finitely many sites this is independence. The events that can be approximated in probability by such events form a $\sigma$-algebra, so the statement extends to all events. For an invariant event $\mathcal A$ we obtain $\P(\mathcal A)=\P(\mathcal A)^2$.

(b) The map is invertible because a ray can be traced backwards. Fix one of the four initial directions and translate the field so that the arrival site of $e_0$ becomes the origin. The translated field has the same law as the original one, whatever the direction. In terms of the translated field, the pairing at the origin assigns to each of the four possible directions of arrival one of the four directions of departure, and this assignment is a bijection. So a uniform direction of arrival leads to a uniform direction of departure, given the field. Marks on the edges are translated together with the field.

(c) By invariance $\E\,m(0,y)=\E\,m(-y,0)$. Sum over $y$.
\end{proof}

If $m(x,y)$ is thought of as a mass sent from $x$ to $y$, then \eqref{eq:mtp} says that the expected mass sent from a point equals the expected mass received at a point. We refer to (c) as \emph{mass transport}.

\subsection{Planarity}

Let $V$ be a lattice rectangle. Its \emph{boundary curve} is the rectangle that runs through the midpoints of the boundary edges; the ports of $V$ that come from boundary edges lie on it.

For a closed polygonal path $\gamma$ and a point $z$ not on it, let $\wind(\gamma,z)$ be the winding number, that is, the total change of the argument of $\gamma-z$ divided by $2\pi$. It is an integer. It does not change if $\gamma$ is deformed without touching $z$, or if $z$ moves without touching $\gamma$. It vanishes if $z$ can be moved to infinity without touching $\gamma$. If $z$ crosses the interior of an edge that $\gamma$ traverses exactly once, then $\wind(\gamma,z)$ changes by $\pm1$.

\begin{lemma}[Paths that have to meet]\label{lem:planar}
Let $V$ be a lattice rectangle.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $P$ and $Q$ be two arcs of $V$ between ports on the boundary curve, and suppose that the ports of $P$ separate those of $Q$ on this curve. Let $P_0$ be a path that has the same ports as $P$, consists of edges of $P$ and visits no site twice. Then $Q$ visits a site of $P_0$.
\item If one lattice path in $V$ connects the left side with the right side and another one connects the bottom side with the top side, then the two paths have a common site.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The path $P_0$ is a simple curve that connects two points of the boundary curve and runs inside it otherwise. We close it by a simple curve outside the rectangle and call the resulting closed curve $\gamma$. When a point moves along the boundary curve, the parity of the winding number of $\gamma$ around it changes exactly at the two ports of $P$. Since these separate the two ports of $Q$, the winding numbers of $\gamma$ around the ports of $Q$ have different parities. So $Q$ crosses $\gamma$, and since it stays inside the rectangle it crosses $P_0$. Two lattice paths without a common edge can cross only at a site.

(b) If the paths have a common edge, there is nothing to prove. Otherwise extend them at both ends by half an edge to the boundary curve and remove the loops of the first path. The argument in (a) applies.
\end{proof}

\subsection{Loop erasure}

\begin{definition}[Loop erasure relative to a set of sites]\label{def:LE}
Let $P$ be an oriented path and $M$ a set of sites. Write down the sites of $M$ visited by $P$ in the order of the visits, and read this list from left to right. Keep a stack of distinct sites: a new site is put on top of the stack; if a site is already in the stack, everything above it is removed. The final stack, read from bottom to top, is denoted by $\LE_M(P)$. If $M$ contains all sites we write $\LE(P)$.
\end{definition}

An equivalent description is this: take the first site of the list, go to its last occurrence, take the site that follows, go to its last occurrence, and so on. We shall use three properties.

\begin{lemma}[Properties of the loop erasure]\label{lem:LE}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The first and the last site of the list are the first and the last site of $\LE_M(P)$.
\item Two consecutive sites of $\LE_M(P)$ are connected by a piece of $P$ whose intermediate sites are outside $M$. In particular $\LE(P)$, together with the first and the last half-edge of $P$, is a path that consists of edges of $P$ and visits no site twice.
\item Suppose that $P$ visits $v$ exactly once and that $v$ belongs to $\LE_M(P)$. Then the stack immediately after the visit to $v$ is an initial segment of $\LE_M(P)$. The sites that precede $v$ in $\LE_M(P)$ are not visited by $P$ after $v$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The bottom of the stack is never removed, and the last site read is on top. (b) follows from the equivalent description: the piece of $P$ from the last visit to a site of the erasure to the next visit to a site of $M$ has no intermediate site in $M$. (c) If a site below $v$ in the stack were visited again later, then $v$ would be removed. Since $P$ does not return to $v$, it could not belong to the final stack. So nothing below $v$ is removed after the visit to $v$.
\end{proof}

\subsection{Exchanging the continuations of two arcs}

The next lemma describes the operation that is used in every construction of the paper. Two arcs meet at a site and continue along each other's way, see Figure~\ref{fig:exchange}. The point is the choice of the site. It is made in such a way that the same rule, applied after the exchange, finds the same site again. A rule of this kind goes back to Fomin \cite[proof of Theorem~6.1]{Fomin}.

\begin{figure}[ht]
\centering\figExchange
\caption{Exchange of the continuations of two arcs at a common site $v$. The new pairing at $v$ connects the first part of $P$ with the second part of $Q$ and vice versa.}\label{fig:exchange}
\end{figure}

\begin{lemma}[Exchange]\label{lem:exchange}
Let $P$ and $Q$ be two different arcs of a network, each oriented from a chosen starting port, and let $M$ be a set of sites. Suppose that some site of $\LE_M(P)$ is visited by $Q$. Let $v$ be the first such site in the order of $\LE_M(P)$. Change the pairing at $v$ so that $P$, having arrived at $v$, continues along $Q$, and $Q$ continues along $P$. Then the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The new network contains arcs $P'$ and $Q'$ with the same starting ports as $P$ and $Q$ and with the final ports interchanged. All other arcs and cycles are unchanged.
\item The same rule, applied to $P'$, $Q'$ and $M$, selects the same site $v$ and restores the original network.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The arcs $P$ and $Q$ meet at $v$. Each of them visits $v$ once, and together they use all four ends. So the described pairing exists, it differs from the old one, and it has the stated effect.

(b) Let $\sigma$ be the part of $\LE_M(P)$ that strictly precedes $v$. By Lemma~\ref{lem:LE}(c), the stack immediately after the visit of $P$ to $v$ consists of $\sigma$ and $v$, and $P$ does not visit $\sigma$ after $v$. By the choice of $v$, the arc $Q$ does not visit $\sigma$ at all. The new arc $P'$ follows $P$ up to $v$ and then $Q$. Hence the stack after its visit to $v$ is again $\sigma$ followed by $v$, and it is not shortened later, because $Q$ visits neither $\sigma$ nor, a second time, $v$. So $\LE_M(P')$ begins with $\sigma$ and $v$. The other new arc $Q'$ consists of the part of $Q$ before $v$, the site $v$, and the part of $P$ after $v$. It visits $v$ but no site of $\sigma$. Therefore $v$ is the first site of $\LE_M(P')$ on $Q'$, and the exchange at $v$ restores the old pairing.
\end{proof}

\begin{remark}[What has to be remembered]\label{rem:exchange}
In order to undo an exchange it is enough to know the two starting ports, their order, and the set $M$. The site $v$ need not be known. The order matters because the loop erasure is applied only to the first arc. We speak of \emph{the exchange at the ordered starts $(a,b)$} if $P$ starts at $a$ and $Q$ at $b$.
\end{remark}
\section{Concentration for adaptive explorations}\label{sec:conc}

An arc explores the field step by step. Which sites it inspects depends on what it has seen before, so the numbers attached to different arcs are not independent, and the sets of sites they depend on are random. There is one restriction, however: a given site is inspected by at most four arcs, because it has only four ends. We show that under a restriction of this kind sums behave as well as sums of independent variables, up to constants. For sets of coordinates that are fixed in advance, related inequalities follow from the work of Finner \cite{Finner} and of Gavinsky, Lovett, Saks and Srinivasan \cite{GLSS}.

\subsection{Statement}

\begin{definition}[Exploration]\label{def:exploration}
Let $(\Omega,\P)=\prod_{i=1}^n(\Omega_i,\P_i)$ be a finite product of finite probability spaces. An \emph{exploration} is a pair $(T,X)$ consisting of a random set $T\subset\{1,\dots,n\}$, the set of \emph{inspected} coordinates, and a real random variable $X$, its \emph{output}. We require that for every fixed set $S$ the event $\{T=S\}$ and the variable $X\one_{\{T=S\}}$ depend only on the coordinates in $S$.
\end{definition}

Every algorithm that chooses the next coordinate to be inspected on the basis of the values found so far, and then computes $X$ from the values it has seen, is an exploration.

\begin{theorem}[Concentration]\label{thm:conc}
Let $(T_1,X_1),\dots,(T_N,X_N)$ be explorations on the same space, and suppose that for every $\omega\in\Omega$ each coordinate belongs to at most $k$ of the sets $T_1,\dots,T_N$. Put $Y=\sum_jX_j$. There is a constant $C=C(k)\ge1$ such that
\begin{align}
 \log\E e^{sY}&\le \frac1C\sum_{j}\log\E e^{CsX_j}\qquad(s\in\R),\label{eq:conc1}\\
 \Var Y&\le C\sum_j\Var X_j.\label{eq:conc2}
\end{align}
If moreover $0\le X_j\le1$ for all $j$, and $\mu=\E Y$, then
\begin{gather}
 \log\E e^{sY}\le \frac{\mu}{C}\,\bigl(e^{Cs}-1\bigr)\qquad(s\in\R),\label{eq:conc3}\\
 \P(Y\le \mu/2)\le e^{-c\mu},\qquad \P(Y\ge a)\le e^{-ca}\quad\text{for }a\ge4\mu.\label{eq:conc4}
\end{gather}
\end{theorem}

\subsection{Proof}

We may assume that all points of $\Omega$ have positive probability. Fix a function $f>0$ on $\Omega$ with $\E f=1$, and let $\Ent=\E[f\log f]\ge0$. The function $f$ plays the role of a density; at the end we shall take $f=e^{sY}/\E e^{sY}$. Let $\mathcal F_i$ be generated by the first $i$ coordinates, and put
\[
 f_i=\E[f\mid\mathcal F_i],\qquad r_i=f_i/f_{i-1},\qquad U_i=\log r_i .
\]
Then $\E[r_i\mid\mathcal F_{i-1}]=1$ and $\sum_iU_i=\log f$. For a set $T$ of inspected coordinates we define
\[
 b_T=\E\Bigl[f\sum_{i\in T}U_i\Bigr].
\]
This is the part of the entropy $\Ent$ that is seen by the exploration.

\step{1}{Two preliminary facts}
For every real random variable $Z$, Jensen's inequality under the probability measure with density $f$ gives
\begin{equation}\label{eq:entropyineq}
 \E[fZ]\le \Ent+\log\E e^{Z}.
\end{equation}
Next, let $(T,X)$ be an exploration, and let $Z_1,\dots,Z_n$ be such that $Z_i$ depends only on the first $i$ coordinates and $\E[e^{Z_i}\mid\mathcal F_{i-1}]=1$. Then
\begin{equation}\label{eq:unseen}
 \E\exp\Bigl(X+\sum_{i\notin T}Z_i\Bigr)=\E e^X .
\end{equation}
To see this, restrict the expectation to the event $\{T=S\}$ and fix the coordinates in $S$. Integrate out the coordinates outside $S$ one after the other, beginning with the largest index. When the coordinate $i\notin S$ is integrated, the only factor that depends on it is $e^{Z_i}$, because $\one_{\{T=S\}}e^X$ depends only on the coordinates in $S$ and the remaining $Z_{i'}$ with $i'\notin S$ have $i'<i$. The integral of $e^{Z_i}$ is $1$.

\step{2}{One exploration sees a bounded multiple of the entropy}
We claim that for every exploration $(T,X)$
\begin{equation}\label{eq:oneexpl}
 \E[fX]-\log\E e^X\le b_T\le 4\Ent,\qquad b_T\ge0.
\end{equation}
\emph{Lower bound.} Take $Z_i=U_i$ in \eqref{eq:unseen} and apply \eqref{eq:entropyineq} to $Z=X+\sum_{i\notin T}U_i$. Since $\E[f\sum_{i\notin T}U_i]=\Ent-b_T$, we obtain $\E[fX]+\Ent-b_T\le\Ent+\log\E e^X$. This is the first inequality. The choice $X=0$ gives $b_T\ge0$.

\emph{Upper bound.} We have to bound $\E[f\sum_{i\notin T}(-U_i)]=b_T-\Ent$ from above. Let
\[
 v(x)=\begin{cases}2-x,&0<x\le1,\\ 1/x,&x>1,\end{cases}\qquad
 c_i=\E[v(r_i)\mid\mathcal F_{i-1}],\qquad W_i=\log\frac{v(r_i)}{c_i}.
\]
Then $\E[e^{W_i}\mid\mathcal F_{i-1}]=1$. Moreover $v(x)+x\ge2$ and $x\,v(x)\le1$ for all $x>0$, and the first of these gives $c_i\ge1$. Hence
\[
 -U_i-W_i=-\log\bigl(r_iv(r_i)\bigr)+\log c_i\le R_i:=-\log\bigl(r_iv(r_i)\bigr)+c_i-1,\qquad R_i\ge0 .
\]
We use the elementary inequality
\begin{equation}\label{eq:scalar}
 -x\log(x\,v(x))+v(x)+x-2\le 2(x\log x-x+1)\qquad(x>0).
\end{equation}
For $x\le1$ the left side is $-x\log(1-(1-x)^2)$, which is at most $(1-x)^2/(2-x)\le(1-x)^2$ because $-\log z\le z^{-1}-1$; and $(1-x)^2$ is at most the right side, since both functions and their first derivatives vanish at $x=1$ and the second derivatives are $2$ and $2/x$. For $x\ge1$ the left side is $x+1/x-2$. Again both sides and their first derivatives vanish at $x=1$, and the second derivatives are $2/x^3\le 2/x$.

Since $c_i-1=\E[v(r_i)+r_i-2\mid\mathcal F_{i-1}]$ and $\E[r_i\mid\mathcal F_{i-1}]=1$, we get from \eqref{eq:scalar}
\begin{align*}
 \E[fR_i]&=\E\bigl[f_{i-1}\bigl(-r_i\log(r_iv(r_i))+v(r_i)+r_i-2\bigr)\bigr]\\
 &\le 2\,\E[f_{i-1}r_i\log r_i]=2\bigl(\E[f_i\log f_i]-\E[f_{i-1}\log f_{i-1}]\bigr).
\end{align*}
Summation over $i$ yields $\E[f\sum_iR_i]\le2\Ent$. By \eqref{eq:unseen} with $X=0$, $Z_i=W_i$, and by \eqref{eq:entropyineq}, also $\E[f\sum_{i\notin T}W_i]\le\Ent$. Altogether
\[
 b_T=\Ent+\E\Bigl[f\sum_{i\notin T}(-U_i)\Bigr]\le\Ent+\E\Bigl[f\sum_{i\notin T}W_i\Bigr]+\E\Bigl[f\sum_iR_i\Bigr]\le4\Ent .
\]

\step{3}{Many explorations together}
We claim that
\begin{equation}\label{eq:manyexpl}
 \sum_jb_{T_j}\le C(k)\,\Ent .
\end{equation}
For any subfamily of the explorations, the union of the sets $T_j$, with output zero, is again an exploration. Indeed, the event that the union equals $S$ is a union of events of the form $\bigcap_j\{T_j=S_j\}$ with $\bigcup_j S_j=S$, and each of them depends only on coordinates in $S$. So \eqref{eq:oneexpl} applies to every such union.

Now select each exploration independently with probability $u\in[0,1]$, and let $T(u)$ be the union of the selected sets. If the coordinate $i$ belongs to $m_i(\omega)$ of the sets $T_j$, then it belongs to $T(u)$ with probability $1-(1-u)^{m_i}$. Averaging $b_{T(u)}$ over the selection gives
\[
 g(u)=\E\Bigl[f\sum_iU_i\bigl(1-(1-u)^{m_i}\bigr)\Bigr],\qquad 0\le g(u)\le4\Ent\quad(0\le u\le1).
\]
Since $m_i\le k$, the function $g$ is a polynomial of degree at most $k$. On the finite dimensional space of these polynomials, $\abs{g'(0)}$ is bounded by a constant $C(k)$ times $\max_{[0,1]}\abs g$. On the other hand, $g'(0)=\E[f\sum_im_iU_i]=\sum_jb_{T_j}$. This proves \eqref{eq:manyexpl}.

\step{4}{Conclusion}
Let $C\ge1$ be the constant in \eqref{eq:manyexpl}. Take $f=e^{sY}/\E e^{sY}$ and apply the first inequality in \eqref{eq:oneexpl} to the explorations $(T_j,CsX_j)$. Summation over $j$ and \eqref{eq:manyexpl} give
\[
 Cs\,\E[fY]-\sum_j\log\E e^{CsX_j}\le\sum_jb_{T_j}\le C\,\Ent=C\bigl(s\,\E[fY]-\log\E e^{sY}\bigr),
\]
which is \eqref{eq:conc1}. Both sides of \eqref{eq:conc1} have the expansion $s\E Y$ to first order at $s=0$; comparing the terms of second order we get \eqref{eq:conc2}. If $0\le X_j\le1$, then $e^{CsX_j}\le1+X_j(e^{Cs}-1)$ by convexity, and \eqref{eq:conc3} follows. Finally, Markov's inequality with $s=-1/C$ gives $\P(Y\le\mu/2)\le\exp(-\frac{\mu}{C}(\frac12-\frac1e))$, and with $s=1/C$ it gives $\P(Y\ge a)\le\exp(-\frac{1}{C}(a-(e-1)\mu))$. For $a\ge4\mu$ the exponent is at most $-ca$.\qed

\subsection{Application to arcs}

\begin{corollary}[Counting arcs]\label{cor:arcs}
Let $V$ be a finite domain, possibly with additional cuts. Consider a property of arcs that can be decided by following the arc from one end to the other, and let $N$ be the number of arcs of $V$ with this property. Then, with constants that do not depend on $V$ or on the property,
\[
 \P\bigl(N\le\tfrac12\E N\bigr)\le e^{-c\,\E N},\qquad \P(N\ge a)\le e^{-ca}\ \text{ for }a\ge4\,\E N,\qquad \Var N\le C\,\E N .
\]
\end{corollary}

\begin{proof}
Number the ports. For every port $a$ consider the exploration that follows the arc from $a$ to its other end and inspects the pairing at every visited site. Its output is $1$ if the arc has the property and $a$ is the end with the smaller number, and $0$ otherwise. The sum of all outputs is $N$. Suppose that an exploration arrives at a site $x$ through a certain end. Tracing the path backwards from this end we find the port at which the exploration started. Since $x$ has four ends, at most four explorations inspect the pairing at $x$. So Theorem~\ref{thm:conc} applies with $k=4$. For the last statement note that the variance of an indicator is at most its expectation.
\end{proof}

\begin{remark}
The same argument applies to explorations that start at marked edges in the interior of a domain and stop at the next marked edge, because tracing backwards then leads to the last marked edge. We shall use this in Sections~\ref{sec:fast}, \ref{sec:occ} and \ref{sec:derivative}.
\end{remark}
\section{Strip crossings and long crossings}\label{sec:strips}

\subsection{Crossing probabilities}

\begin{definition}[Strip crossing]\label{def:strip}
For $n\ge1$ consider the strip $\{1,\dots,n\}\times\Z$. A ray enters it through a horizontal edge from $(0,y)$ to $(1,y)$. It \emph{crosses} the strip if it leaves the strip through its right side, that is, if it reaches column $n+1$ before it returns to column $0$. The \emph{crossing} is the piece of the trajectory from the entering edge to the edge through which the ray leaves. We write $h(n)$ for the probability that the ray crosses.
\end{definition}

By symmetry the probability is the same for all entrances and for all four directions in which a strip can be crossed. For $i\ge0$ we put
\begin{equation}\label{eq:defK}
 h_i=h(2^i),\qquad K_i=2^ih_i,\qquad \Ks_i=\max(1,K_0,\dots,K_i),\qquad d_i=-\log_2h_i .
\end{equation}

\begin{lemma}\label{lem:stripbasic}
Almost surely, a ray that enters a strip leaves it again. Moreover $0<h(n+1)\le h(n)\le1$. Consequently $d_i$ is finite and nondecreasing in $i$, and $K_i\le2^i$, $K_{i+1}\le2K_i$.
\end{lemma}

\begin{proof}
Suppose that all sites of $n+2$ consecutive rows of the strip carry mirrors of slope $+1$. Inside this block a path alternates either between steps to the east and to the north, or between steps to the west and to the south. In order to climb from the lowest to the highest row of the block it has to make $n+1$ steps to the north, with at least $n$ steps to the east in between, and so it leaves the strip before it arrives in the highest row. In the same way no path descends through the block inside the strip. Almost surely there are such blocks above and below the entrance. Let $V$ be the part of the strip between these two blocks, including the blocks. The ray enters $V$ through a port and has to leave it through another one. This port cannot be at the top or at the bottom, so the ray leaves the strip.

A row without mirrors is crossed straight away, hence $h(n)\ge(1-p)^n>0$. A ray that crosses $n+1$ columns has crossed the first $n$ of them before, hence $h(n+1)\le h(n)$.
\end{proof}

The next lemma bounds the number of long arcs in a finite domain. It works because every long arc contains a crossing of a narrower strip whose position can be chosen on a fixed grid.

\begin{lemma}[Counting long arcs]\label{lem:grid}
Let $V$ be a domain of diameter at most $R$, with arbitrary additional cuts, and let $16\le s\le R$ and $1\le b\le s/8$ be integers. The expected number of arcs of $V$ with diameter at least $s$ is at most
\begin{equation}\label{eq:grid}
 C\,\Bigl(1+\frac Rb\Bigr)\,R\;h(b).
\end{equation}
The same bound holds for the expected maximal number of pieces of trajectories that are contained in $V$, have no common edges, and have diameter at least $s$.
\end{lemma}

\begin{proof}
Let $P$ be one of these paths. Its half-edges contribute at most $1$ to the diameter, so in one of the two coordinates the sites visited by $P$ span at least $s-1\ge2b$. Hence there is a multiple $kb$ of $b$ such that $P$, read in the appropriate direction, leads from level $kb$ to level $kb+b+1$ of this coordinate, or conversely. Consider the piece of $P$ between the last visit to the first of these levels and the next visit to the other one. It crosses the $b$ full columns or rows in between, so it is a crossing of a strip of width $b$.

There are four directions, at most $C(1+R/b)$ possible levels, and at most $CR$ possible entrances for each level. An entrance and a direction determine the crossing, and paths without common edges have different entrances. Each entrance leads to a crossing with probability $h(b)$. This proves the bound.
\end{proof}

We use the lemma mostly in the following form. If $R\le C2^i$ and $s\ge c2^i$, then the choice $b=2^{i-a}$ with a sufficiently large fixed $a$ shows that the expected number is at most a constant times $K_{i-a}$.

\subsection{Good scales}

In order to replace $K_{i-a}$ by $K_i$ in the last statement we have to know that $h$ does not drop too much between the scales $i-a$ and $i$. Scales with this property are called good.

\begin{definition}[Good scale]\label{def:good}
Fix an integer $s_0\ge6$. An index $i\ge s_0$ is \emph{good} if
\begin{equation}\label{eq:good}
 d_i-d_{i-s}\le1024\,s\qquad\text{for }s=6\text{ and for }s=s_0 .
\end{equation}
\end{definition}

Since $d_i$ is nondecreasing, a good index satisfies
\begin{equation}\label{eq:goodratio}
 h_{i-s}\le2^{1024s_0}\,h_i\qquad(0\le s\le s_0).
\end{equation}
The number $s_0$ will be fixed once and for all in the proof of Proposition~\ref{prop:long}. It is an absolute constant. The number $1024$ has no special meaning; it is so large that bad scales are rare, as the next lemma shows. We need two tests because the test with $s=6$ is used in order to find $s_0$, and only afterwards the test with $s=s_0$ becomes available.

\begin{lemma}[Most scales are good]\label{lem:manygood}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $i\ge s_0$ and $K_i=\Ks_i$, then $i$ is good.
\item For integers $s_0\le a\le b$,
\begin{equation}\label{eq:badcount}
 \#\{i\in[a,b]:i\text{ is not good}\}\le\frac{b-a+s_0+\log_2(\Ks_b/K_b)}{512}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Since $\log_2K_i=i-d_i$, we have
\begin{equation}\label{eq:dK}
 d_i-d_{i-s}=s+\log_2(K_{i-s}/K_i).
\end{equation}
If $K_i=\Ks_i$, this is at most $s$, and (a) follows. For (b) let $s$ be $6$ or $s_0$. In the sum of $d_i-d_{i-s}$ over $i\in[a,b]$ every increment $d_j-d_{j-1}$ occurs at most $s$ times, so the sum is at most $s(d_b-d_{a-s_0})$. Hence at most $(d_b-d_{a-s_0})/1024$ indices fail the test with this $s$. We add the two bounds and use \eqref{eq:dK} once more, in the form $d_b-d_{a-s_0}\le b-a+s_0+\log_2(\Ks_b/K_b)$.
\end{proof}

\subsection{Joining two families of arcs}

The next lemma turns arcs from $I_1$ to $I_3$ and arcs from $I_2$ to $I_4$ into arcs from $I_1$ to $I_2$, see Figure~\ref{fig:joining}(a). It is the first typical application of the counting principle: two families of about $K$ arcs give about $K^2$ pairs, and after the exchange each pair is determined by the desired arc and one of about $K$ auxiliary arcs.

\begin{lemma}[Joining]\label{lem:joining}
Let $V$ be a lattice rectangle and let $I_1,I_2,I_3,I_4$ be disjoint intervals of its boundary curve, in this cyclic order. Consider a class of arcs from $I_1$ to $I_3$ and a class of arcs from $I_2$ to $I_4$, both defined by properties that can be decided by following the arc. Suppose that the expected numbers of arcs in the two classes are at least $\alpha K$ and $\beta K$, and that the expected number of all arcs between $I_3$ and $I_4$ is at most $\lambda K$. If $K$ is larger than a constant depending on $\alpha,\beta,\lambda$, then the expected number of arcs from $I_1$ to $I_2$ is at least $cK$, where $c>0$ depends only on $\alpha,\beta,\lambda$ and $p$.
\end{lemma}

\begin{proof}
By Corollary~\ref{cor:arcs}, for large $K$ the following holds with probability at least $1/2$: there are at least $\alpha K/2$ arcs in the first class and at least $\beta K/2$ in the second one, and there are at most $\lambda'K$ arcs between $I_3$ and $I_4$, where $\lambda'=4\lambda+1$. On this event we choose an arc $P$ from the first class, oriented from $I_1$ to $I_3$, and an arc $Q$ from the second class, oriented from $I_4$ to $I_2$. This gives at least $\alpha\beta K^2/4$ choices. By Lemma~\ref{lem:planar}(a) the arc $Q$ visits a site of $\LE(P)$. We carry out the exchange of Lemma~\ref{lem:exchange}, where $M$ consists of all sites.

The output contains an arc $P'$ from $I_1$ to $I_2$ and an arc $Q'$ from $I_4$ to $I_3$. These two arcs determine the input. In the output there are at most $\lambda'K+1$ arcs between $I_3$ and $I_4$. So the number of inverses is at most $(\lambda'K+1)$ times the number $N_{12}$ of arcs from $I_1$ to $I_2$, and Lemma~\ref{lem:inverse} yields
\[
 \tfrac12\cdot\tfrac14\alpha\beta K^2\le\Gamma\,(\lambda'K+1)\,\E N_{12}.\qedhere
\]
\end{proof}

By symmetry the lemma can be used to join any end of the first family with any end of the second one. What is needed in each case is that the expected number of arcs between the two \emph{unused} intervals is of order $K$ at most.

\begin{figure}[ht]
\centering\figJoining
\caption{(a) Joining an arc from $I_1$ to $I_3$ with an arc from $I_2$ to $I_4$; the new arc from $I_1$ to $I_2$ is shaded. (b) Step~1 of the proof of Proposition~\ref{prop:long}: a ray that leaves $\mathcal B_j^{\uparrow}$ through the bottom and $\mathcal B_j^{\downarrow}$ through the top crosses the $n$ shaded rows in between. (c) Step~3: one step of the iteration along the left side.}\label{fig:joining}
\end{figure}

\subsection{Crossings of long rectangles}

\begin{proposition}[Long crossings]\label{prop:long}
The integer $s_0$ in Definition~\ref{def:good} can be chosen such that the following holds. For every $H\ge1$ there are constants $c_H>0$ and $C_H<\infty$ such that for every good index $i\ge C_H$ with $K_i\ge C_H$, the expected number of arcs from the bottom side to the top side of a rectangle with $2^i$ columns and $\ceil{H2^i}$ rows is at least $c_HK_i$. The same lower bound holds for every wider rectangle with the same number of rows.
\end{proposition}

In words: a rectangle whose height is a fixed multiple of its width is crossed in the long direction by a number of arcs that is comparable to the number of arcs crossing a square. The last statement is obvious, because an arc from bottom to top in a rectangle remains such an arc if the rectangle is made wider.

\begin{proof}
Let $i$ be good, $K=K_i$ and $2^i=64n$, so that $n=2^{i-6}$. Let $\nu\ge1$ be an integer to be fixed in Step~1, and put $w=2^{-\nu}n$ and
\begin{equation}\label{eq:s0}
 s_0=\nu+12 .
\end{equation}
We assume that $i$ is so large that $w/8$ is an integer. For $R\ge1$ let $\mathcal B_R=\{1,\dots,64n\}\times\{1-R,\dots,R\}$. This rectangle is symmetric under the reflection $x_2\mapsto1-x_2$. On the left side of the strip we consider the two intervals of rows
\[
 I^-=\{1-u:2w<u\le3w\},\qquad I^+=\{u:2w<u\le3w\},
\]
which are exchanged by this reflection.

\step{1}{Rays from $I^-$ that do not leave through the bottom}
For $0\le j<2^\nu$ let $a_j=4n+8wj$ and $H_j=a_j+4w$. Let $E_j$ be the expected number of rays that enter $\mathcal B_{H_j}$ from the left through a row in $I^-$ and leave it through the top or the right side. We claim that $\nu$ can be chosen such that for some $j$
\begin{equation}\label{eq:Ej}
 E_j\ge\tfrac14\,w\,h(64n)=2^{-\nu-8}K .
\end{equation}

Fix $u$ with $2w<u\le3w$ and a row $y\in\{1,\dots,n\}$. Consider the ray that enters the strip $\{1,\dots,64n\}\times\Z$ through row $y$. For each $j$ we look at two vertical translates of $\mathcal B_{H_j}$, namely
\begin{itemize}
\item $\mathcal B^{\uparrow}_j$, placed such that $y$ is the translate of the row $1-u$, slightly below the middle; it consists of the rows from $y-(H_j-u)$ to $y+(H_j+u-1)$;
\item $\mathcal B^{\downarrow}_j$, placed such that $y$ is the translate of the row $u$, slightly above the middle; it consists of the rows from $y-(H_j+u-1)$ to $y+(H_j-u)$.
\end{itemize}
Suppose that the ray crosses the strip. We call the stage $j$ a \emph{success} if the ray leaves $\mathcal B_j^{\uparrow}$ through the top or the right side, or if it leaves $\mathcal B^{\downarrow}_j$ through the bottom or the right side. Otherwise $j$ is a \emph{failure}.

\emph{Failures are rare.} The crossing ray does not return to the left side. So if $j$ is a failure, the ray leaves $\mathcal B^{\uparrow}_j$ through its bottom and $\mathcal B^{\downarrow}_j$ through its top, see Figure~\ref{fig:joining}(b). It therefore visits both rows $y\pm(H_j-u+1)$ before it has crossed the strip. The distance of these rows from $y$ is larger than $a_j+w\ge4n+w$. Between these two exits the ray passes from below row $0$ to above row $n+1$ or conversely, and so it crosses the $n$ rows $1,\dots,n$ at least once. We assign to the failure $(y,j)$ the first such crossing after the first of the two exits.

Different failures are assigned different crossings. For different $y$ this is clear, because the ray can be traced back to its entrance. Now fix $y$. Until the later of the two exits belonging to stage $j$, the ray stays within distance $H_j+u\le a_j+7w$ from row $y$. The first exit belonging to a later stage $j'>j$ happens at a distance larger than $a_{j'}+w\ge a_j+9w$. So the time intervals between the two exits are disjoint for different stages.

A crossing of the rows $1,\dots,n$, upwards or downwards, can start in each of $64n$ columns. By the definition of $h$, the expected number of failures $(y,j)$ with $1\le y\le n$ is therefore at most $128\,n\,h(n)$.

\emph{Counting successes.} Let $E_{u,j}$ be the probability that a ray entering $\mathcal B_{H_j}$ from the left through row $1-u$ leaves it through the top or the right side, so that $E_j=\sum_uE_{u,j}$. By translation invariance and by the reflection $x_2\mapsto1-x_2$, the probability that the ray from row $y$ crosses the strip and that $j$ is a success is at most $2E_{u,j}$. The ray from row $y$ crosses the strip with probability $h(64n)$, and then each stage is a success or a failure. Summing over $y$ and $j$ we get
\[
 2^\nu n\,h(64n)\le128\,n\,h(n)+2n\sum_jE_{u,j}.
\]
Since $64=2^6$, the test with $s=6$ gives $h(n)\le2^{6144}h(64n)$. We now fix $\nu=6152$. Then the first term on the right is at most half of the left side, and $\sum_jE_{u,j}\ge2^{\nu}h(64n)/4$. Summation over the $w$ values of $u$ gives $\sum_jE_j\ge2^\nu w\,h(64n)/4$, so at least one of the $2^\nu$ numbers $E_j$ satisfies \eqref{eq:Ej}.

\step{2}{Arcs from $I^-$ to $I^+$ in a square}
Let $\mathcal B_\square=\mathcal B_{32n}$, a square of side $64n$. We claim that the expected number of arcs of $\mathcal B_\square$ from $I^-$ to $I^+$ is at least $cK$.

Take $j$ from Step~1 and put $R=H_j$. Then $4n\le R\le16n$. By \eqref{eq:Ej} the expected number of arcs of $\mathcal B_R$ from $I^-$ to the top, or the expected number of arcs from $I^-$ to the right side, is at least $cK$.

\emph{First case: arcs from $I^-$ to the top of $\mathcal B_R$, where $4n\le R\le32n$.} By reflection there are, in expectation, equally many arcs from $I^+$ to the bottom. The intervals $I^-$, $I^+$, top, bottom follow each other in this cyclic order. We apply Lemma~\ref{lem:joining}. The unused intervals are the top and the bottom; arcs between them have diameter at least $8n$, and by Lemma~\ref{lem:grid} with $b=n/8=2^{i-9}$ and \eqref{eq:goodratio} their expected number is at most $CK$. Here we use $s_0\ge9$. So the expected number of arcs of $\mathcal B_R$ from $I^-$ to $I^+$ is at least $cK$. Such an arc is also an arc of $\mathcal B_\square$, because $\mathcal B_\square$ contains $\mathcal B_R$ and its left side lies on the same line.

\emph{Second case: arcs from $I^-$ to the right side of $\mathcal B_R$, where $4n\le R\le16n$.} These are also arcs of $\mathcal B_\square$ from $I^-$ to the right side, and they end in rows $x_2$ with $\abs{x_2}\le16n$. The reflection in the diagonal of $\mathcal B_\square$ with slope $+1$ maps them to arcs from the bottom to the top. These start in an interval $I^\perp$ of the bottom side within distance $3w$ of its midpoint, and they end at a distance of at least $16n-1$ from the corners. We join the arc from $I^-$ to the right side with the arc from $I^\perp$ to the top, and obtain arcs from $I^-$ to the top. The unused intervals, one on the right side and one on the bottom side, have distance at least $n$, so that Lemma~\ref{lem:grid} with $b=n/8$ gives the required bound $CK$. We are now in the first case with $R=32n$.

\step{3}{Iteration along the left side}
Put $I_j^\pm=I^\pm+(0,2wj)$ and $\mathcal B_{\square,j}=\mathcal B_\square+(0,2wj)$. For $J\ge0$ let $\mathcal B^{(J)}$ be the rectangle with the columns $1,\dots,64n$ that contains exactly the rows of $\mathcal B_{\square,0},\dots,\mathcal B_{\square,J}$. We claim that for every fixed $J$ the expected number of arcs of $\mathcal B^{(J)}$ from $I^-_0$ to $I^+_J$ is at least $c_JK$, provided that $i$ and $K$ are large enough.

For $J=0$ this is Step~2. Suppose that it holds for $j$. Then it holds for the same intervals in $\mathcal B^{(j+1)}$, because the left side stays on the same line. By Step~2 there are also at least $cK$ arcs, in expectation, from $I^-_{j+1}$ to $I^+_{j+1}$. Along the left side the four intervals follow each other from bottom to top in the order
\[
 I^-_0,\quad I^-_{j+1},\quad I^+_j,\quad I^+_{j+1},
\]
see Figure~\ref{fig:joining}(c). So Lemma~\ref{lem:joining} applies and gives arcs from $I_0^-$ to $I^+_{j+1}$. The unused intervals $I^-_{j+1}$ and $I^+_j$ have distance at least $2w$. By Lemma~\ref{lem:grid} with $b=w/8=2^{i-\nu-9}$ the expected number of arcs between them is at most $CK$; here we use \eqref{eq:goodratio} with $s=\nu+9\le s_0$. This proves the claim for $j+1$.

Finally choose $J$ such that there are at least $\ceil{H2^i}$ rows between $I^-_0$ and $I^+_J$. This is possible with $J$ depending only on $H$. Let $\mathcal B'$ be a rectangle consisting of $\ceil{H2^i}$ of these rows and the columns $1,\dots,64n$. An arc from $I^-_0$ to $I^+_J$ starts below $\mathcal B'$ and ends above it. Consider its first visit to a site above $\mathcal B'$ and its last visit to a site below $\mathcal B'$ before that. The piece in between is an arc of $\mathcal B'$ from the bottom to the top. Different arcs give different pieces. This proves the proposition.
\end{proof}

\emph{From now on $s_0=6164$ is fixed, and \emph{good} refers to this value.}

\subsection{A strict decrease of the crossing probability}

The estimate $h_{i+3}\le h_i$ is not enough for the iteration in Section~\ref{sec:fast}. At good scales we gain a constant factor.

\begin{lemma}[Strict decrease]\label{lem:decrease}
There are constants $c_0>0$ and $C_0$ such that $d_{i+3}\ge d_i+c_0$ for every good index $i\ge C_0$ with $K_i\ge C_0$.
\end{lemma}

\begin{proof}
Let $r=2^i$ and $K=K_i$. We construct many rays that cross the first $r$ columns but then turn back and do not cross $8r$ columns.

In the square $V=\{1,\dots,8r\}^2$ consider two horizontal strips, consisting of the rows $r+1,\dots,2r$ and $6r+1,\dots,7r$, and the vertical strip consisting of the columns $3r+1,\dots,4r$. Choose an arc $L$ that crosses the lower strip from left to right, an arc $W$ that crosses the vertical strip from bottom to top, and an arc $U$ that crosses the upper strip from right to left; all three stay in their strips.
\begin{itemize}
\item \emph{First exchange}, of $L$ and $W$. The ports of $L$ separate those of $W$, so the exchange is possible. We obtain an arc $L'$ from the left side to the top and an arc from the bottom to the right side.
\item \emph{Second exchange}, of $L'$ and $U$. Again the ports separate each other. We obtain an arc $L''$ from the left side to the left side and an arc from the right side to the top.
\end{itemize}
The first exchange takes place in the lower strip. Since $U$ stays in the upper strip, $L'$ meets $U$ only on the part of $L'$ that comes from $W$, and so the second exchange takes place in the vertical strip. Hence $L''$ starts on the left side, reaches a column larger than $3r$ and returns to the left side. The two other arcs, from the bottom to the right side and from the right side to the top, have diameter at least $r$.

\emph{Number of choices.} By Proposition~\ref{prop:long} and Corollary~\ref{cor:arcs}, with probability at least $1/2$ each strip is crossed by at least $cK$ arcs, and by Lemma~\ref{lem:grid} with $b=r/8$ there are at most $CK$ arcs of diameter at least $r$. Then there are at least $c^3K^3$ choices.

\emph{Number of inverses.} Given $L''$, there are at most $CK^2$ possibilities for the two other arcs, because the output has at most $CK+4$ arcs of diameter at least $r$. The three arcs contain the starting ports of all exchanged arcs, and so they determine the input by Remark~\ref{rem:exchange}.

By Lemma~\ref{lem:inverse} the expected number of arcs of $V$ that lead from the left side to the left side and reach a column larger than $r$ is at least $cK=cr h_i$. A ray that enters $V$ through the beginning of such an arc crosses the strip of width $r$ but not the strip of width $8r$. There are $8r$ entrances, hence $8r(h_i-h_{i+3})\ge c\,r\,h_i$. So $h_{i+3}\le(1-c/8)h_i$.
\end{proof}
\section{Exchanging two connections inside a square}\label{sec:local}

We want to exchange the destinations of two given loose ends by changing at most three sites of a square, without disturbing any other connection. If the two arcs that start at these ends meet, one exchange is enough. If they do not meet, we need the help of a third arc, which must be there with high probability, must be met by both arcs, and must return to its old connection in the end. We construct such auxiliary arcs in Section~\ref{sec:follow} and study their geometry in Section~\ref{sec:auxgeom}.

\subsection{Setting}\label{sec:localsetting}

Throughout this section $i$ is a good index, and $i$ and $K_i$ are larger than suitable constants. We abbreviate
\[
 w=2^i,\qquad K=K_i=w\,h(w).
\]
For $s>0$ let $Q_s=\{x\in\Z^2:\norm x\le sw\}$. The square in which everything takes place is
\[
 \QQ=Q_{1000}.
\]
For integers $a$ with $\abs a\le500$ let
\[
 V_a=\{x\in\QQ:\abs{x_1-aw}\le w\},\qquad H_a=\{x\in\QQ:\abs{x_2-aw}\le w\}
\]
be a vertical and a horizontal strip of $\QQ$. We need two counts. First, the expected number of arcs of $\QQ$ that stay in $V_a$ and connect its bottom end with its top end is at least $cK$, and the same holds for $H_a$. This is Proposition~\ref{prop:long}, applied to rectangles with $2w+1$ columns and at most $2001w$ rows. Second, let
\begin{equation}\label{eq:defN}
 N=\text{the number of arcs of }\QQ\text{ (without additional cuts) of diameter at least }w .
\end{equation}
By Lemma~\ref{lem:grid} with $b=w/8$ and \eqref{eq:goodratio} we have $\E N\le CK$.

\subsection{Arcs that follow six strips}\label{sec:follow}

Let
\begin{equation}\label{eq:sixstrips}
 S_1=V_{-400},\quad S_2=H_{-120},\quad S_3=V_{120},\quad S_4=H_{120},\quad S_5=V_{-120},\quad S_6=H_{-400},
\end{equation}
and orient them to the north, east, north, west, south and west, respectively. A path that follows these strips one after the other comes from the south, goes once around the centre of $\QQ$, crosses its own way twice and leaves to the west; see Figure~\ref{fig:strips}(a). Parallel strips are disjoint.

\begin{figure}[ht]
\centering\figSixStrips
\caption{(a) An auxiliary arc from $s$ to $s'$, drawn along the centre lines of the six strips; the distances to the outer walls are shortened. The closed path $\gamma$ surrounds $Q_{10}$. (b) The last of the three exchanges in the proof of Proposition~\ref{prop:local}. Inside the corner region $\Corner$, the arc from $s$ crosses the small square $R_0$ from bottom to top, and the loop erasure of the arc from $b$ crosses it from right to left.}\label{fig:strips}
\end{figure}

\begin{definition}\label{def:follow}
Let $1\le k\le6$. An oriented arc of $\QQ$ \emph{follows} $S_1,\dots,S_k$ if it starts at the southern end of $S_1$, ends at the final end of $S_k$, and can be divided into $k$ consecutive pieces $P_1,\dots,P_k$ such that $P_j$ stays in $S_j$. Here the arc is divided at visits to sites, and consecutive pieces share the site at which it is divided.
\end{definition}

The pieces are allowed to run back and forth inside their strips. Whether an arc follows the strips can be decided by looking at this arc alone.

\begin{lemma}\label{lem:follow}
For $1\le k\le6$ the expected number of arcs that follow $S_1,\dots,S_k$ is at least $c_kK$.
\end{lemma}

\begin{proof}
For $k=1$ this is the first count in Section~\ref{sec:localsetting}. Let $1\le k<6$ and suppose that the lemma holds for $k$. We take an arc $Q$ that follows $S_1,\dots,S_k$ and an arc $P$ that crosses $S_{k+1}$ from its first to its final end inside this strip. These arcs are different, because the ends of the strips involved are disjoint. We want to lead $Q$ into $S_{k+1}$ by an exchange in the square
\[
 M=S_k\cap S_{k+1}.
\]

\emph{Where $Q$ visits $M$.} The last piece $P_k$ of $Q$ crosses $M$ in the direction of $S_k$: it starts in $S_{k-1}\cap S_k$, or at the southern wall if $k=1$, and it ends at the final end of $S_k$. The earlier pieces do not visit $M$ at all. Indeed, each earlier strip is parallel to $S_k$ or to $S_{k+1}$ and disjoint from it.

\emph{The exchange is possible.} We have to show that $Q$ visits a site of $\LE_M(P)$. Since $P$ stays in $S_{k+1}$, it enters $M$ for the first time and leaves it for the last time through the two opposite sides of $M$ that are transverse to $S_{k+1}$. So $\LE_M(P)$ begins on one of these sides and ends on the other. By Lemma~\ref{lem:LE}(b) we can fill in the gaps between consecutive sites of $\LE_M(P)$ by pieces of $P$ that run outside $M$. This gives a path in $S_{k+1}$ from one side to the other whose sites in $M$ all belong to $\LE_M(P)$. Consider its first visit to the second side and its last visit to the first side before that. The piece in between stays in $M$, because it does not leave $S_{k+1}$. It crosses $M$ in the direction of $S_{k+1}$, and $P_k$ crosses $M$ in the perpendicular direction. By Lemma~\ref{lem:planar}(b) they have a common site, and this site belongs to $\LE_M(P)$.

\emph{The result.} We carry out the exchange of Lemma~\ref{lem:exchange} with this $M$, with $P$ as the first arc and $Q$ as the second. The changed site lies in $M$, hence on the last piece of $Q$. The new arc that starts where $Q$ started follows $Q$ up to this site and then runs along $P$ in $S_{k+1}$. So it follows $S_1,\dots,S_{k+1}$. The other new arc leads from the first end of $S_{k+1}$ to the final end of $S_k$. These ends lie on two perpendicular sides of $\QQ$, far from the corners, so this arc has diameter at least $w$.

\emph{Counting.} By the induction hypothesis and Corollary~\ref{cor:arcs}, with probability at least $1/2$ there are at least $cK^2$ choices of $(P,Q)$ and $N\le CK$. In the output, given the arc that follows $S_1,\dots,S_{k+1}$, there are at most $2(CK+2)$ possibilities for the other new arc with its orientation, and the two arcs determine the input. Lemma~\ref{lem:inverse} gives
\[
 cK^2\le CK\cdot\E\bigl[\text{number of arcs that follow }S_1,\dots,S_{k+1}\bigr].\qedhere
\]
\end{proof}

\begin{definition}[Auxiliary arcs]\label{def:aux}
An \emph{auxiliary arc} is an arc $S$ that follows all six strips. Its first port on the southern wall is denoted by $s$, its last port on the western wall by $s'$. For every auxiliary arc we fix one division into pieces $P_1,\dots,P_6$, chosen by a deterministic rule. Let $\Good$ be the event that there are at least $c_1K$ auxiliary arcs and that $N\le C_1K$.
\end{definition}

By Lemma~\ref{lem:follow} and Corollary~\ref{cor:arcs} we can choose $c_1$ and $C_1$ such that
\begin{equation}\label{eq:PGood}
 \P(\Good^c)\le Ce^{-cK}.
\end{equation}

\subsection{The geometry of an auxiliary arc}\label{sec:auxgeom}

Let
\[
 \Corner=\{x\in\R^2:x_1<-121w,\ x_2<-121w\},\qquad R_0=S_1\cap S_6\subset\Corner .
\]
We call $\Corner$ the \emph{corner region}. It contains the part of the auxiliary arc close to its two ends, where the arc crosses itself.

\begin{lemma}\label{lem:auxgeom}
Let $S$ be an auxiliary arc, oriented from $s$ to $s'$, with pieces $P_1,\dots,P_6$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $S$ does not visit $Q_{118}$, and the pieces $P_2,\dots,P_5$ do not visit $\Corner$. A site that is visited by both $P_1$ and $P_6$ lies in $R_0$.
\item Let $P$ be a lattice path that starts in $Q_{100}$, has no edge in common with $S$, and ends at a port on the boundary curve of $\QQ$. Then $P$ visits $S$. Up to and including its first visit to a site of $S$, the path $P$ does not visit $\Corner$.
\item Let $v\notin\Corner$ be a site visited by $S$. The part of $S$ from $s$ to a visit to $v$ contains a path that crosses $R_0$ from the bottom row to the top row and stays in $R_0$.
\item Let $P$ be a lattice path in $\QQ$ that starts outside $\Corner$ and ends at $s'$, and suppose that all sites of $\Corner$ that it visits lie in $S_6$. Then $P$ contains a path that crosses $R_0$ from the right column to the left column and stays in $R_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) All sites of the six strips satisfy $\norm x\ge119w$. The strips $S_2$, $S_3$, $S_4$, $S_5$ satisfy $x_2\ge-121w$, $x_1\ge119w$, $x_2\ge119w$ and $x_1\ge-121w$, respectively, and so they do not meet $\Corner$. The last statement is the definition of $R_0$.

(b) The piece $P_2$ runs inside $S_2$ from $S_1\cap S_2$ to $S_2\cap S_3$, so it crosses the square $S_2\cap S_5$ from left to right. The piece $P_5$ runs inside $S_5$ from $S_4\cap S_5$ to $S_5\cap S_6$, so it crosses the same square from top to bottom. By Lemma~\ref{lem:planar}(b) both visit a common site $z$. Let $\gamma$ be the part of $S$ from the visit of $P_2$ to $z$ up to the visit of $P_5$ to $z$. This is a closed path in $S_2\cup S_3\cup S_4\cup S_5$.

We claim that $\wind(\gamma,\cdot)=\pm1$ on $Q_{118}$. The path $\gamma$ consists of four parts, one in each of the strips $S_2,\dots,S_5$. Since the strips are convex, each part can be deformed inside its strip to the straight segment between its end points. The four end points can then be moved inside the squares $S_2\cap S_3$, $S_3\cap S_4$, $S_4\cap S_5$ and $S_5\cap S_2$ to the points $(\pm120w,\pm120w)$, while each side stays in its strip. None of this touches $Q_{118}$, and the result is the boundary of a square around $Q_{118}$.

On the other hand, $\Corner$ is connected and unbounded and does not meet $\gamma$, and the boundary curve of $\QQ$ can be connected with infinity outside $\QQ$. So $\wind(\gamma,\cdot)=0$ on $\Corner$ and on this curve. The path $P$ starts at a site where the winding number is $\pm1$. It therefore has to cross $\gamma$ before it can reach $\Corner$ or the boundary curve. Since $P$ and $\gamma$ have no common edge, they cross at a site.

(c) The piece $P_1$ starts at the southern wall, where $x_2<-999w$, and ends in $S_1\cap S_2$, where $x_2\ge-121w$. A point of $S_1$ that is not in $\Corner$ satisfies $x_2\ge-121w$ as well. So whether $v$ is visited by $P_1$ or later, $P_1$ has reached a row $x_2\ge-121w$ before the visit to $v$. Inside $S_1$ it has crossed all rows of $R_0$, and the columns of $R_0$ are those of $S_1$.

(d) Read $P$ backwards from $s'$ until it leaves $\Corner$. All these sites lie in $S_6$, whose rows satisfy $x_2\le-399w$. So $P$ leaves $\Corner$ through its right boundary $x_1=-121w$. It starts at the western wall and has crossed all columns of $R_0$ in between, and the rows of $R_0$ are those of $S_6$.
\end{proof}

\subsection{The exchange}

Let $e$ and $f$ be two different edges with endpoints in $Q_{10}$. Cut both of them at their midpoints. The tips of $e$ are called $a$ and $\ha$, those of $f$ are called $b$ and $\hb$. In the network $\QQ$ with these two cuts, each of the four tips is connected either with a port on the boundary curve or with another tip.

\begin{proposition}[Exchange inside a square]\label{prop:local}
There is a random modification $\omega\mapsto\omega'$ of the field with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On $\Good$, if all four tips are connected with ports on the boundary curve, then the destinations of $a$ and $b$ are exchanged. That is, if $\pi$ and $\pi'$ denote the matchings of the ports before and after the change, then
\[
 \pi'(a)=\pi(b),\qquad \pi'(b)=\pi(a),
\]
and $\pi'(q)=\pi(q)$ for all ports and tips $q$ other than $a,b,\pi(a),\pi(b)$.
\item In all other cases $\omega'=\omega$.
\item At most three sites are changed, all of them in $\QQ$. The law of $\omega'$ has a density with respect to the law of $\omega$. This density depends only on the field in $\QQ$, and it is bounded by a constant $C$ that does not depend on $i$, $e$, $f$ or the choice of the tips.
\end{enumerate}
The event $\Good$ satisfies \eqref{eq:PGood} and is the same for all edges $e,f$ and all choices of tips.
\end{proposition}

\begin{proof}
Outside the event described in (i) we do nothing. Suppose now that this event occurs. By Lemma~\ref{lem:auxgeom}(a) the cuts do not affect the auxiliary arcs. Let $P_a$ and $P_b$ be the arcs that start at $a$ and $b$. In all exchanges below, $M$ consists of all sites, so that the loop erasures are ordinary paths.

\step{1}{The direct case}
If $P_b$ visits a site of $\LE(P_a)$, we carry out the exchange at the ordered starts $(a,b)$. If this is not the case but $P_a$ visits a site of $\LE(P_b)$, we carry out the exchange at the ordered starts $(b,a)$. One exchange suffices, and (i) holds.

\step{2}{The auxiliary arc}
Suppose now that $P_b$ does not visit $\LE(P_a)$ and $P_a$ does not visit $\LE(P_b)$. We choose one of the auxiliary arcs uniformly at random and call it $S$. The paths $\LE(P_a)$ and $\LE(P_b)$ lead from $Q_{10}$ to the boundary curve. By Lemma~\ref{lem:auxgeom}(b) they visit $S$. Let $\alpha$ be the first site of $\LE(P_a)$ on $S$ and $\beta$ the first site of $\LE(P_b)$ on $S$. By the same lemma, both paths avoid $\Corner$ up to and including these sites. Moreover $\alpha\ne\beta$, because three different arcs cannot visit the same site; and $S$ visits each of these sites only once.

\emph{Orientation.} We may assume that $S$ visits $\alpha$ before $\beta$ and that $\beta$ is not visited by the first piece $P_1$ of $S$. To see this, suppose first that $\alpha$ and $\beta$ are both visited by $P_1$. They are not in $\Corner$, so by Lemma~\ref{lem:auxgeom}(a) neither of them is visited by the last piece $P_6$. In this case we reverse the orientation of $S$ and reflect the picture in the diagonal $x_1=x_2$. The reflection turns $V_a$ into $H_a$ and vice versa, so the reversed and reflected arc again follows the strips \eqref{eq:sixstrips}, in the right order and in the right directions, and now neither $\alpha$ nor $\beta$ is on its first piece. In all cases at least one of the two sites is not on the first piece. The later of the two has this property as well, and we give it the name $\beta$, interchanging the names of $a$ and $b$ if necessary. This is allowed because the assertion is symmetric in $a$ and $b$.

\step{3}{Three exchanges}
We carry out the exchange at the ordered starts
\[
 (a,s),\qquad (b,a),\qquad (b,s),
\]
each time with the arcs that are present at that moment. The following table shows the ports with which $a$, $b$ and $s$ are connected.
\begin{center}
\begin{tabular}{lccc}
\toprule
 & $a$ & $b$ & $s$\\
\midrule
original network & $\pi(a)$ & $\pi(b)$ & $s'$\\
after $(a,s)$ & $s'$ & $\pi(b)$ & $\pi(a)$\\
after $(b,a)$ & $\pi(b)$ & $s'$ & $\pi(a)$\\
after $(b,s)$ & $\pi(b)$ & $\pi(a)$ & $s'$\\
\bottomrule
\end{tabular}
\end{center}
In the last line the destinations of $a$ and $b$ are exchanged and the auxiliary arc has its old ports again. We have to check that all three exchanges are possible.

\emph{The exchange $(a,s)$} takes place at $\alpha$. Afterwards the arc from $a$ follows $P_a$ up to $\alpha$ and then $S$ up to $s'$, and the arc from $s$ follows $S$ up to $\alpha$ and then $P_a$.

\emph{The exchange $(b,a)$.} The arc $P_b$ has not been changed. Its erasure $\LE(P_b)$ does not meet the old arc $P_a$, because we are not in the direct case. The first site of $\LE(P_b)$ on $S$ is $\beta$, and since $S$ visits $\beta$ after $\alpha$, the site $\beta$ is on the present arc from $a$. So this exchange takes place at $\beta$. Afterwards the arc from $b$ follows $P_b$ up to $\beta$ and then $S$ up to $s'$.

\emph{The exchange $(b,s)$.} Let $P_b'$ be the present arc from $b$. We show that $\LE(P_b')$ meets the present arc from $s$ in the small square $R_0$, see Figure~\ref{fig:strips}(b). The arc from $s$ follows $S$ up to $\alpha\notin\Corner$. By Lemma~\ref{lem:auxgeom}(c) it crosses $R_0$ from bottom to top. Now consider $\LE(P_b')$. The part of $\LE(P_b)$ up to $\beta$ is also the initial part of $\LE(P_b')$: the sites before $\beta$ are not on $S$, and $S$ does not return to $\beta$. This part avoids $\Corner$. All later sites of $\LE(P_b')$ are on $S$ after the visit to $\beta$, hence on $P_2,\dots,P_6$, and by Lemma~\ref{lem:auxgeom}(a) those in $\Corner$ are on $P_6\subset S_6$. By Lemma~\ref{lem:auxgeom}(d) the path $\LE(P_b')$ crosses $R_0$ from right to left. By Lemma~\ref{lem:planar}(b) the two crossings have a common site. So the third exchange is possible. It may take place at an earlier site of $\LE(P_b')$, which does not matter.

\step{4}{The cost in probability}
We count the inverses. In the direct case, the output and the order of $a$ and $b$ determine the input, by Lemma~\ref{lem:exchange}(b). So there are at most two inverses.

In the case of three exchanges, the output, the order of $a$ and $b$ and the port $s$ determine the input: we undo the exchanges in the reverse order, and in the end we also know the auxiliary arc $S$. In the output, $s$ is connected with $s'$ by an arc that does not contain any tip, and since $s$ and $s'$ are on different walls and far from their common corner, this arc has diameter at least $w$. A change at one site creates at most two new arcs, so in the output there are at most $C_1K+6$ arcs of diameter at least $w$. Hence there are at most $2(C_1K+6)$ possibilities for $s$. Finally, the auxiliary arc was chosen with probability at most $1/(c_1K)$, because $\Good$ occurs. We apply Lemma~\ref{lem:inverse} separately to the unchanged fields, to the direct case and to the case of three exchanges. For every $F\ge0$ we obtain
\[
 \E F(\omega')\le\Bigl(1+2\Gamma+\Gamma^3\,\frac{4(C_1K+6)}{c_1K}\Bigr)\,\E F(\omega).
\]
The bracket is bounded. The operation uses only the field in $\QQ$ and independent randomness, so the density depends only on the field in $\QQ$.
\end{proof}

\subsection{The effect outside the square}

After the exchange we restore the two edges $e$ and $f$, that is, we connect $a$ with $\ha$ and $b$ with $\hb$ again. The paths inside $\QQ$ may have changed in a complicated way. Seen from outside, however, the result is very simple.

\begin{definition}[Virtual reconnection]\label{def:virtual}
Cut $e$ and $f$. In the \emph{virtual reconnection} belonging to the tips $a$ and $b$, the field is left as it is, but $a$ is connected with $\hb$, and $b$ with $\ha$.
\end{definition}

If $a$ is fixed and the names of $b$ and $\hb$ are interchanged, we obtain the other possible reconnection, in which $a$ is connected with $b$ and $\ha$ with $\hb$. An edge that is not an internal edge of $\QQ$ is called an \emph{exterior edge}.

\begin{lemma}[Exterior connections]\label{lem:exterior}
Let $\Good$ occur, and let $\omega'$ be the field from Proposition~\ref{prop:local}, with $e$ and $f$ restored.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The ports of $\QQ$ on the boundary curve are matched in the same way in $\omega'$ and in the virtual reconnection of $\omega$. Consequently, if further exterior edges are cut, then the ends of these cuts are connected in the same way in $\omega'$ and in the virtual reconnection.
\item Suppose that all four tips are connected with ports on the boundary curve, and that in $\omega$ a trajectory, or a piece of a trajectory between two further cuts, contains both $e$ and $f$. Traverse it such that $e$ comes before $f$, and let $a$ and $b$ be the tips through which it leaves $e$ and $f$. Then in $\omega'$ the exterior edges between $e$ and $f$ lie on a finite cycle that contains $f$. The remaining exterior edges of the trajectory, or of the piece, stay connected with $e$. Every other trajectory keeps its exterior edges and their order.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Suppose first that all four tips are connected with ports on the boundary curve. In $\omega'$ the ports $\pi(\ha)$ and $\pi(b)$ are connected, namely via $\ha$, $e$ and $a$, and so are $\pi(\hb)$ and $\pi(a)$ via $\hb$, $f$ and $b$. In the virtual reconnection, $\pi(\ha)$ is connected via $\ha$ and $b$ with $\pi(b)$, and $\pi(\hb)$ via $\hb$ and $a$ with $\pi(a)$. These are the same pairs. All other pairs are unchanged in both cases.

If not all four tips are connected with the boundary curve, then $\omega'=\omega$, and the number of tips connected with it is $2$ or $0$. If it is $2$, the two corresponding ports on the boundary curve are connected with each other, whatever way the tips are reconnected, because no other partner is available. If it is $0$, no port on the boundary curve is involved. The statement about further cuts follows, because the field outside $\QQ$ is the same in both cases.

(b) The trajectory leaves $e$ through $a$, runs to $\pi(a)$, then outside $\QQ$ and through other arcs of $\QQ$, and enters $f$ through $\hb$, coming from $\pi(\hb)$. All arcs of $\QQ$ used in between are preserved. In $\omega'$ the ports $\pi(\hb)$ and $\pi(a)$ are connected through $f$. This closes the part between $e$ and $f$ to a finite cycle that contains $f$. The ports $\pi(\ha)$ and $\pi(b)$ are connected through $e$, so the rest of the trajectory stays with $e$. All other trajectories use only arcs of $\QQ$ with unchanged ports.
\end{proof}

\subsection{Connections between two edges inside a square}

Let $e$ and $f$ be two different edges of $\QQ$, where boundary edges are allowed. We say that $e$ and $f$ are \emph{connected inside} $\QQ$ if one can get from $e$ to $f$ along a piece of a trajectory all of whose visits are to sites of $\QQ$. The next lemma bounds the probability of this event. It will be used in Section~\ref{sec:unique} and, summed over $f$, in Section~\ref{sec:fast}.

\begin{lemma}\label{lem:connect}
Let $r$ be the distance between the midpoints of $e$ and $f$. Then
\begin{equation}\label{eq:connect}
 \P(e\text{ and }f\text{ are connected inside }\QQ)\le\frac{Cw}{K\,r}.
\end{equation}
\end{lemma}

\begin{figure}[ht]
\centering\figSeparators
\caption{The proof of Lemma~\ref{lem:connect}. Every arc that crosses the shaded strip from bottom to top separates $z_0$ from $z_J$, and hence two consecutive points $z_j$ and $z_{j+1}$. For some $j$ many arcs do so. The edges $e$ and $f$ are placed at these two points.}\label{fig:separators}
\end{figure}

\begin{proof}
The idea is to place $e$ and $f$ in such a way that many vertical arcs separate them. A connection between $e$ and $f$ would have to meet all these arcs, and at each of them we could make an exchange.

Since $K\le w$, the claim is trivial for $r<4$. Let $r\ge4$. By a rotation we may assume that the horizontal component of the displacement from $e$ to $f$ is $r$.

\step{1}{Separators}
Let $\Lambda$ be the square $\{-4096w+1,\dots,4096w\}^2$, and consider the arcs of $\Lambda$ that lead from its bottom to its top and stay in the vertical strip $-8w<x_1\le8w$. We call them \emph{separators}. By Proposition~\ref{prop:long} their expected number is at least $cK$. If $S$ is a separator, then $\LE(S)$ is a simple path from the bottom to the top. It divides $\Lambda$ into a left and a right side.

\step{2}{The position of $e$ and $f$}
Replace the midpoint $z=(z_1,z_2)$ of an edge by the centre $z^*=(\floor{z_1}+\frac12,\floor{z_2}+\frac12)$ of an adjacent face. A lattice path that does not contain the edge does not cross the segment from $z$ to $z^*$. Let $u=f^*-e^*$, where edges also denote their midpoints. This vector has integer components, and $u_1\ge r-1$ and $\abs{u_2}\le r+1\le2u_1$. Put
\[
 z_0=(-9w+\tfrac12,\tfrac12),\qquad z_j=z_0+ju ,
\]
and let $J$ be the first index for which the first coordinate of $z_J$ exceeds $8w$. Since $r\le2001w$, we have $J\le1+17w/u_1\le Cw/r$. All points $z_j$ with $j<J$ satisfy $\norm{z_j}\le35w$. For every $j<J$ we can therefore translate $\QQ$, together with $e$ and $f$, inside $\Lambda$ such that $e^*=z_j$ and $f^*=z_{j+1}$.

Every separator has $z_0$ on its left and $z_J$ on its right side, so it separates $z_j$ from $z_{j+1}$ for at least one $j<J$, see Figure~\ref{fig:separators}. By adding up the expected numbers we find a $j$ such that the expected number $\mu$ of separators between $z_j$ and $z_{j+1}$ satisfies
\[
 \mu\ge\frac{cK}{J}\ge\frac{c'Kr}{w}.
\]
We fix this $j$ and the corresponding translate of $\QQ$. By translation invariance the probability in \eqref{eq:connect} has not changed.

\step{3}{A connection can be destroyed in many ways}
If $\mu<8$, then \eqref{eq:connect} holds with a large $C$. Let $\mu\ge8$. By Corollary~\ref{cor:arcs}, with probability at least $1-e^{-c\mu}$ there are at least $\mu/2$ separators between $e^*$ and $f^*$. At most two of them contain $e$ or $f$. We remove these, and at least $\mu/4$ separators remain.

Cut $e$ and $f$, and suppose that a tip $a$ of $e$ is connected with a tip $b$ of $f$ by a path $P$ in the translate of $\QQ$. A remaining separator $S$ has no edge in common with $P$: otherwise, following $S$ from this edge in both directions, we would arrive at $e$ or $f$ before arriving at an end of $S$. Since $S$ separates $e^*$ from $f^*$, the path $P$ meets $\LE(S)$. We carry out the exchange in $\Lambda$ with $S$, oriented from its bottom port $s$ to its top port $s'$, as the first arc and with $P$, oriented from $a$ to $b$, as the second one. In the output $s$ is connected with $b$, and $a$ with $s'$. Given the tips $a$ and $b$, the output determines $s$, because we can trace the path back from $b$. So it determines the input. For fixed tips there are at least $\mu/4$ choices and at most one inverse. By \eqref{eq:ratio} the probability of the connection from $a$ to $b$, together with the event that there are at least $\mu/2$ separators, is at most $4\Gamma/\mu$. We sum over the four pairs of tips and obtain
\[
 \P(e\text{ and }f\text{ are connected inside }\QQ)\le\frac{16\,\Gamma}{\mu}+e^{-c\mu}\le\frac{C}{\mu}\le\frac{Cw}{Kr}.\qedhere
\]
\end{proof}
\section{There is not exactly one infinite trajectory}\label{sec:unique}

\begin{proposition}\label{prop:unique}
For every $0<p<1$, the probability that there is exactly one infinite trajectory is zero.
\end{proposition}

The number of infinite trajectories is invariant under translations. If the event in the proposition has positive probability, then by Lemma~\ref{lem:stationary}(a) it has probability one. \emph{Throughout this section we assume that this is the case}, and we denote the unique infinite trajectory by $\mathcal P$. Then $\theta>0$, because there are only countably many edges.

\para{Plan of the proof} The proof has three steps.
\begin{enumerate}[label=(\arabic*)]
\item The numbers $K_i$ are bounded (Section~\ref{sec:Kbounded}). This follows from the exchange inside a square, which would otherwise put a fixed edge on arbitrarily large finite cycles with a probability bounded away from zero.
\item There is a sign $\chi$ on the edges of $\mathcal P$ that commutes with translations and changes at every step along $\mathcal P$ (Sections~\ref{sec:twohalves}--\ref{sec:sign}). This uses uniqueness, but not (1).
\item Multiply the sign $\chi(e_t)$, seen along the ray at time $t$, by $(-1)^t$. The product is constant in time. So its average over the next $n$ steps equals its average over the last $n$ steps. If $\chi$ is replaced by an observable that depends only on the mirrors near the edge, the two averages should still be close to each other. On the other hand, by gluing together two pieces of $\mathcal P$ in two half-planes with the wrong parity we can make them differ. By (1) this happens with a probability of order $1/n$ at a given time and, up to a logarithm, at some time in every interval of length $n$. This contradicts an elementary inequality for averages over dyadic intervals (Sections~\ref{sec:averages}--\ref{sec:glue}).
\end{enumerate}

\subsection{The crossing counts are bounded}\label{sec:Kbounded}

\begin{lemma}\label{lem:Kbounded}
Under the assumption of this section $\sup_iK_i<\infty$. Consequently
\begin{equation}\label{eq:hCn}
 h(n)\le C/n\qquad(n\ge1).
\end{equation}
\end{lemma}

\begin{proof}
Suppose that $K_i$ is unbounded. Then there are infinitely many $i$ with $K_i=\Ks_i$, and $K_i\to\infty$ along this sequence. By Lemma~\ref{lem:manygood}(a) these indices are good if they are large. Let $i$ be one of them and $w=2^i$. Let $f$ be the edge from $(0,0)$ to $(1,0)$ and $e$ its translate by $(3w,0)$. As $i\to\infty$ along the sequence, the probability that both edges lie on infinite trajectories tends to $\theta^2$ by Lemma~\ref{lem:stationary}(a). By uniqueness they then lie on the same trajectory $\mathcal P$.

Cut $e$ and $f$ in the square $\QQ$. By Lemma~\ref{lem:connect} with $r=3w$, the probability that $e$ and $f$ are connected inside $\QQ$ is at most $C/K_i$. The two tips of one and the same edge cannot be connected with each other either if this edge lies on $\mathcal P$. Hence, for all large $i$ in the sequence, with probability at least $\theta^2/2$ both edges lie on $\mathcal P$, all four tips are connected with ports on the boundary curve, and the event $\Good$ occurs.

Orient $\mathcal P$ such that $e$ comes before $f$, and let $a$ and $b$ be the tips through which it leaves $e$ and $f$. If the modification of Proposition~\ref{prop:local} is carried out with these tips, then by Lemma~\ref{lem:exterior}(b) the edge $f$ lies on a finite cycle in $\omega'$, and this cycle contains a boundary edge of $\QQ$. We do not know the two tips in advance. We therefore choose one tip of each edge at random; with probability $1/4$ we get the right ones. Since the law of $\omega'$ has a density of at most $C$ with respect to the law of $\omega$, we conclude that
\[
 \tfrac18\theta^2\le C\,\P\bigl(f\text{ lies on a finite cycle that contains a boundary edge of }\QQ\bigr).
\]
The square $\QQ=\{\norm x\le1000\cdot2^i\}$ grows with $i$, and every finite cycle is bounded. So the right side tends to $0$ as $i\to\infty$. This is a contradiction. For $2^i\le n<2^{i+1}$ we have $h(n)\le h(2^i)=2^{-i}K_i$, which gives \eqref{eq:hCn}.
\end{proof}

\subsection{The two halves of the infinite trajectory}\label{sec:twohalves}

Let $e$ be a directed edge and let $I_e$ be the event that $e$ lies on $\mathcal P$. On $I_e$ we cut $e$ at its midpoint and obtain two infinite paths. The \emph{forward half} $A$ starts in the direction of $e$ and visits the sites $A_1,A_2,\dots$. The \emph{backward half} $B$, read away from the cut, visits the sites $B_1,B_2,\dots$. So $B_1$ is the starting point and $A_1$ the end point of $e$. The letters $A$ and $B$ also denote the sets of these sites.

Every site is visited at most twice by $A$ and $B$ together. The loop erasure $\LE(A)$ can therefore be formed as for finite paths: it takes the last departure from $A_1$, then the last departure from the site reached in this way, and so on. It is an infinite path without repeated sites, and each of its finite initial segments is determined by a finite initial segment of $A$. The same applies to $\LE(B)$.

\begin{lemma}\label{lem:halves}
For every $n\ge0$
\begin{equation}\label{eq:halves}
 \P\bigl(I_e,\ \LE(A)\text{ visits }B_j\text{ for some }j>n\bigr)\le\eta^{-1}\,\P\bigl(n<\ell(e)<\infty\bigr).
\end{equation}
Consequently, almost surely on $I_e$, only finitely many sites are visited by both $\LE(A)$ and $B$, and only finitely many by both $\LE(B)$ and $A$.
\end{lemma}

\begin{proof}
\step{1}{A local change}
At a site that is visited by both halves, a change of the pairing can close the trajectory through $e$; see Zerner \cite[Lemma~11]{Zerner}. The question is which site to choose. On the event on the left side of \eqref{eq:halves} let $v$ be the first site of $\LE(A)$ that belongs to $\{B_j:j>n\}$. Write $v=A_i=B_j$ with $j>n$. Each half visits $v$ exactly once. We change the pairing at $v$ such that the part of $A$ before $v$ is connected with the part of $B$ before $v$, and the part of $A$ after $v$ with the part of $B$ after $v$. The first two parts form a finite cycle through $e$ with $i+j-1$ edges, and $i+j-1>n$. The last two form an infinite trajectory. It is the only infinite trajectory of the new field.

\step{2}{Recovering the site $v$}
We show that $v$ is determined by the new field. Starting from $e$ in the forward direction, the new cycle visits the sites
\[
 A_1,\dots,A_{i-1},\,v,\,B_{j-1},\dots,B_1 .
\]
Delete the last $n$ sites $B_n,\dots,B_1$ of this list, and apply the loop erasure to the remaining list
\begin{equation}\label{eq:truncated}
 A_1,\dots,A_{i-1},\,v,\,B_{j-1},\dots,B_{n+1}.
\end{equation}
We claim that $v$ is the first site of the result that lies on the infinite trajectory of the new field. Let $\sigma$ be the part of $\LE(A)$ before $v$. By Lemma~\ref{lem:LE}(c), after the visit to $v$ the stack consists of $\sigma$ and $v$, and $A$ does not return to $\sigma$ after $v$. By the choice of $v$, no site $B_k$ with $k>n$ belongs to $\sigma$. So the remaining entries of \eqref{eq:truncated} do not touch $\sigma$ or $v$, and the result begins with $\sigma$ and $v$. For the same reasons $\sigma$ does not meet the infinite trajectory of the new field, which consists of $v$, $A_{i+1},A_{i+2},\dots$ and $B_{j+1},B_{j+2},\dots$. This proves the claim.

It is important here that the last $n$ sites are deleted before the loops are erased. Otherwise the sites $B_1,\dots,B_n$, about which the choice of $v$ says nothing, could destroy a part of $\sigma$.

\step{3}{Counting}
For a site $z$ let $\mathcal A_z$ be the event on the left side of \eqref{eq:halves} with $v=z$, and let $\mathcal O_z$ be the event that $n<\ell(e)<\infty$ and that the recipe of Step~2 is applicable and yields $z$. Fix the pairings at all sites other than $z$. If they are compatible with $\mathcal A_z$, then at least one pairing at $z$ leads to $\mathcal O_z$, and it has probability at least $\eta$. Hence $\P(\mathcal A_z)\le\eta^{-1}\P(\mathcal O_z)$. The events $\mathcal O_z$ are disjoint for different $z$ and contained in $\{n<\ell(e)<\infty\}$. Summation over $z$ gives \eqref{eq:halves}.

For the last statement let $n\to\infty$. The right side of \eqref{eq:halves} tends to $0$. If $\LE(A)$ and $B$ had infinitely many common sites, the event on the left side would occur for every $n$. For $\LE(B)$ and $A$ reverse the direction of $e$.
\end{proof}

\subsection{Residual cycles}\label{sec:residual}

On $I_e$ let $\Pi_e$ be the doubly infinite path that comes from infinity along $\LE(B)$, traverses $e$, and goes to infinity along $\LE(A)$. Both halves of $\Pi_e$ visit no site twice, and by Lemma~\ref{lem:halves} they have only finitely many sites in common.

\begin{definition}[Residual cycles]\label{def:residual}
Remove all edges of $\Pi_e$. At a site that is visited once by $\Pi_e$ two ends are left, and we pair them with each other. At a site that is visited twice no end is left. At all other sites we keep the pairing. The components of the remaining edges are called the \emph{residual cycles} of $e$.
\end{definition}

\begin{lemma}\label{lem:residual}
The residual cycles are the following finite closed paths: the finite trajectories of the field; and, for any two successive edges of $\Pi_e$ that are not successive on $\mathcal P$, the piece of $\mathcal P$ between them, closed at the common site of the two edges. In particular, every edge of $\Z^2$ belongs either to $\Pi_e$ or to exactly one residual cycle, and a residual cycle traverses each of its edges once.
\end{lemma}

\begin{proof}
Let $g$ and $g'$ be two successive edges of $\Pi_e$ and $v$ their common site. By the definition of the loop erasure, $\mathcal P$ arrives at $v$ through $g$, possibly makes an excursion that starts and ends at $v$, and leaves $v$ through $g'$. If there is an excursion, its first and its last end at $v$ are the two ends left at $v$, so they are paired with each other in Definition~\ref{def:residual}. Now let $v'\ne v$ be another site of the excursion. If $\Pi_e$ does not visit $v'$, the pairing at $v'$ is kept. If $\Pi_e$ visits $v'$, then $\mathcal P$ visits $v'$ exactly twice, once during the excursion and once on $\Pi_e$. The two ends used by the excursion are the ones that are left at $v'$. They were paired before and are paired now. So the excursion becomes a residual cycle. In the same way, a finite trajectory that visits a site of $\Pi_e$ keeps its pairing there. Along $\mathcal P$ the edges of $\Pi_e$ follow each other in their natural order, from $-\infty$ to $+\infty$. Hence every other edge of $\mathcal P$ belongs to exactly one of the excursions.
\end{proof}

\begin{lemma}[Finiteness]\label{lem:finite}
Almost surely on $I_e$ the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Only finitely many residual cycles meet both $\LE(A)$ and $\LE(B)$.
\item For the centre $z$ of any face, only finitely many residual cycles have a nonzero winding number around $z$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) \emph{Excursions.} An excursion of the forward half that meets $\LE(B)$ visits a site of $A\cap\LE(B)$. By Lemma~\ref{lem:halves} there are only finitely many such sites, and each of them is visited by at most one excursion. The same applies to excursions of the backward half that meet $\LE(A)$.

\emph{Finite trajectories.} We compare them with excursions by inserting them into $\mathcal P$, an operation that was also used by Zerner \cite[proof of Proposition~12]{Zerner}. List all residual cycles that meet both $\LE(A)$ and $\LE(B)$ in a fixed order that depends only on their sets of edges. Among the first $N$ cycles of this list (or among all, if there are fewer) let $F_N$ be the number of finite trajectories and $G_N$ the number of excursions. We claim that
\begin{equation}\label{eq:FNGN}
 \E[\one_{I_e}F_N]\le\Gamma\,\E[\one_{I_e}G_N].
\end{equation}
Let $\gamma$ be one of the $F_N$ finite trajectories and let $v$ be the first site of $\LE(A)$ that is visited by $\gamma$. Change the pairing at $v$ such that $\mathcal P$, on arriving at $v$, first runs through $\gamma$ once and then continues as before; one of the two directions of $\gamma$ is chosen by a fixed rule. The path $\LE(A)$ does not change. Indeed, the part of the stack below $v$ is not visited by $\gamma$, by the choice of $v$, and when the ray returns to $v$, the sites of $\gamma$ are removed from the stack again. Also $\LE(B)$ does not change. So $\Pi_e$ is the same as before. The set of remaining edges is the same, and at $v$ the same two ends are left as before. Hence the residual cycles and their list are the same. The only difference is that $\gamma$ is now an excursion.

Conversely, from the new field and the position of $\gamma$ in the list we find $\gamma$, then $v$ as the first site of $\LE(A)$ on $\gamma$, and then the old pairing at $v$. So for every new field the number of inverses is at most $G_N$, and Lemma~\ref{lem:inverse} gives \eqref{eq:FNGN}.

Now divide by $N$ and let $N\to\infty$. Since the total number of excursions in the list is finite, $G_N/N\to0$. If the list is infinite, then $F_N/N\to1$. Both quotients are at most $1$, so by dominated convergence the list is almost surely finite.

(b) Connect $z$ with the midpoint of $e$ by a segment. Only finitely many residual cycles touch this segment. Let $\gamma$ be one of the others, with $\wind(\gamma,z)\ne0$. Then $\gamma$ has the same nonzero winding number around the midpoint of $e$. Both halves of $\Pi_e$ lead from this midpoint to infinity, so both cross $\gamma$. Since they have no common edge with $\gamma$, they do so at sites. By (a) there are only finitely many such $\gamma$.
\end{proof}

\subsection{An alternating sign}\label{sec:sign}

Quas \cite[Lemmas~6 and~7]{Quas} used winding numbers of the two infinite rays. Here we use the parity of the winding numbers of the residual cycles; for a similar sign defined by random walk loop soups see van de Brug, Camia and Lis \cite{BCL}. For the centre $z=(z_1,z_2)$ of a face let
\begin{equation}\label{eq:colour}
 b_e(z)=(-1)^{\,z_1+z_2-1+\sum_\gamma\wind(\gamma,z)}\in\{-1,+1\},
\end{equation}
where the sum extends over all residual cycles of $e$. By Lemma~\ref{lem:finite}(b) only finitely many terms are different from zero, and the parity of the sum does not depend on the orientations of the cycles. In other words, we first colour the faces with two colours like a chessboard, and then, for every residual cycle, we invert the colour of all faces around which it winds an odd number of times; see Figure~\ref{fig:colour}(a)--(c).

\begin{lemma}\label{lem:colour}
Let $z$ and $z'$ be the centres of two adjacent faces. Then $b_e(z)\ne b_e(z')$ if and only if the edge between these faces belongs to $\Pi_e$.
\end{lemma}

\begin{proof}
The parity of $z_1+z_2-1$ is different for $z$ and $z'$. If the edge between the faces belongs to a residual cycle, then this cycle is unique and traverses the edge once, so the parity of the sum is different as well, and $b_e(z)=b_e(z')$. If the edge belongs to $\Pi_e$, no residual cycle contains it, and the sum is the same for $z$ and $z'$.
\end{proof}

So $b_e$ colours the faces with two colours, and $\Pi_e$ is the border between the colours. For a directed edge $g$ of $\Pi_e$ let $z(g)$ be the centre of the face to the left of $g$. How does $b_e(z(g))$ change along $\Pi_e$? Let $g$ and $g'$ be successive edges with common site $v$.
\begin{itemize}
\item If $\Pi_e$ turns left at $v$, then $z(g)=z(g')$, and nothing changes.
\item If $\Pi_e$ turns right at $v$, we can go from $z(g)$ to $z(g')$ by crossing the two other edges at $v$. Either both of them belong to $\Pi_e$ or none. So nothing changes.
\item If $\Pi_e$ goes straight on at $v$, then the faces of $z(g)$ and $z(g')$ are separated by the edge to the left at $v$. The colour changes if and only if this edge belongs to $\Pi_e$, that is, if $\Pi_e$ visits $v$ a second time. In this case it goes straight on the second time as well.
\end{itemize}
Therefore a change occurs exactly at those sites that $\Pi_e$ passes twice in straight lines. There are finitely many of them, and each contributes two changes. Hence $b_e(z(g))$ is constant near both ends of $\Pi_e$, with the same value at both ends. We denote this value by $\varsigma_e$.

\begin{lemma}[Independence of the cut]\label{lem:indep}
If $\mathcal P$ is oriented, then $\varsigma_e$ has the same value for all edges $e$ of $\mathcal P$, directed according to this orientation.
\end{lemma}

\begin{proof}
It is enough to compare $e$ with the next edge $e'$ of $\mathcal P$. Let $A',B'$ be the two halves at $e'$, and let $v=A_1=B'_1$ be the common site of $e$ and $e'$. Since $\mathcal P$ visits $v$ at most twice, $v$ does not belong to both $B$ and $A'$.

\emph{Case 1: $v$ is not visited by $B$.} Then $\LE(B')$ consists of $v$ followed by $\LE(B)$. So $\Pi_e$ and $\Pi_{e'}$ have the backward part in common. The residual cycles of $e$ and of $e'$ are the same, except for cycles that consist of edges of $A$. By Lemma~\ref{lem:halves} the path $\LE(B)$ does not visit $A$ beyond a certain point. From the left face of an edge $g$ of $\LE(B)$ beyond this point we can go to the midpoint of $g$ and then along $\LE(B)$ to infinity without touching a cycle that consists of edges of $A$. So all these cycles have winding number $0$ around $z(g)$. It follows that $b_e(z(g))=b_{e'}(z(g))$ for all $g$ near the backward end, and $\varsigma_e=\varsigma_{e'}$.

\emph{Case 2: $v$ is not visited by $A'$.} Then $\LE(A)$ consists of $v$ followed by $\LE(A')$. The same argument applies to the common forward part.
\end{proof}

By the lemma we may write $\varsigma(\mathcal P)$ for an oriented $\mathcal P$. Let $g$ be an undirected edge. If $g$ lies on $\mathcal P$, denote its endpoints by $x$ and $y$, orient $\mathcal P$ such that $g$ is traversed from $x$ to $y$, and put
\begin{equation}\label{eq:chi}
 \chi(g)=(-1)^{x_1+x_2}\,\varsigma(\mathcal P).
\end{equation}
If $g$ does not lie on $\mathcal P$, put $\chi(g)=0$.

\begin{lemma}[The alternating sign]\label{lem:chi}
The function $\chi$ is well defined, it is a measurable function of the field, and it commutes with translations. Any two successive edges of $\mathcal P$ have opposite signs.
\end{lemma}

\begin{proof}
If the orientation of $\mathcal P$ is reversed, then the path $\Pi_e$ is reversed, and the residual cycles and the colours stay the same. The left face of an edge becomes the right face, and these two faces have different colours by Lemma~\ref{lem:colour}. So $\varsigma$ changes its sign. The factor $(-1)^{x_1+x_2}$ changes its sign too, when the roles of $x$ and $y$ are interchanged. Hence $\chi(g)$ is well defined. If the field is translated by a vector $u$, then $(-1)^{x_1+x_2}$ is multiplied by $(-1)^{u_1+u_2}$, and because of the term $z_1+z_2$ in \eqref{eq:colour} so is $\varsigma$. Hence $\chi$ commutes with translations. Along the oriented trajectory, $\varsigma(\mathcal P)$ is constant and the parity of $x_1+x_2$ changes at every step. All quantities involved arise from the field by countably many measurable operations.
\end{proof}

\subsection{Averages before and after time zero}\label{sec:averages}

Let $e_t$, $t\in\Z$, be the edges traversed by a ray with uniform initial direction, and let $\Shift$ be the shift by one step from Lemma~\ref{lem:stationary}(b). Let $\varphi$ be a function of the field and the initial direction with $\abs\varphi\le1$, and let $\varphi_t=\varphi\circ\Shift^t$ be its value at time $t$. Put
\begin{equation}\label{eq:Av}
 \Av_n^+=\frac1n\sum_{t=1}^n(-1)^t\varphi_t,\qquad
 \Av_n^-=\frac1n\sum_{t=1-n}^0(-1)^t\varphi_t,\qquad
 \Psi_n=\Av_n^+-\Av_n^-.
\end{equation}

\begin{lemma}\label{lem:averages}
We have
\begin{equation}\label{eq:square}
 \sum_{j\ge0}\E\bigl[\Psi_{2^j}^2\bigr]\le4,\qquad\qquad
 \bigl|\,\abs{\Psi_n\circ\Shift^h}-\abs{\Psi_n}\,\bigr|\le\frac{4\abs h}n\quad(h\in\Z).
\end{equation}
\end{lemma}

\begin{proof}
Since $\Shift$ preserves the probability, the second moment of an average of $(-1)^t\varphi_t$ over an interval depends only on the length of the interval. For length $n$ we call it $m_n$. The interval from $1-n$ to $n$ has length $2n$, and $\frac12(\Av_n^++\Av_n^-)$ is the average over it. By the parallelogram identity
\[
 \E[\Psi_n^2]=2\,\E[(\Av_n^+)^2]+2\,\E[(\Av_n^-)^2]-\E[(\Av_n^++\Av_n^-)^2]=4m_n-4m_{2n}.
\]
We sum this over $n=2^j$. The sum telescopes and is at most $4m_1\le4$. The second statement holds because a shift by $h$ replaces, up to a common sign, at most $2\abs h$ terms in each of the two sums. This is a simple case of a square function inequality; see Jones, Ostrovskii and Rosenblatt \cite{JOR} for the general theory.
\end{proof}

If $\varphi_t=\chi(e_t)$ and $e_0$ lies on $\mathcal P$, then $(-1)^t\varphi_t$ does not depend on $t$ and $\Psi_n=0$. We shall apply the lemma to a local approximation of $\chi$, for which $\abs{\Psi_n}$ is not small often enough.

\subsection{Long excursions into a half-plane}\label{sec:halfplane}

Let $\Hp$ be an upper half-plane $\{x_2\ge k\}$ or a lower half-plane $\{x_2\le k\}$, $k\in\Z$. We consider a ray that enters $\Hp$ through a vertical edge, and we number the edges such that this edge is $e_0$. An edge is \emph{internal} if both its endpoints are in $\Hp$. Let $\alpha_n$ be the probability that the edges $e_1,\dots,e_n$ are internal. It does not depend on the entrance.

\begin{lemma}\label{lem:alpha}
We have $\alpha_n\le C/\sqrt n$. The expected number of visits of the ray to the first $k$ rows of $\Hp$, before it leaves $\Hp$ for the first time, is at most $4k$.
\end{lemma}

\begin{proof}
We begin with the second statement. Let a ray enter $\Hp$ through each vertical boundary edge. A given site is visited at most four times by all these rays before they leave $\Hp$, because an end at the site determines the ray that arrives through it. If the ray from column $x$ sends unit mass to column $y$ for each visit to one of the first $k$ sites of this column, then every column receives at most $4k$. By mass transport \eqref{eq:mtp} the expected mass sent is at most $4k$.

If the ray does not reach row $k+1$ of $\Hp$ before it leaves $\Hp$, and $e_1,\dots,e_n$ are internal, then it makes at least $n$ visits to the first $k$ rows. By Markov's inequality and \eqref{eq:hCn},
\[
 \alpha_n\le h(k)+\frac{4k}n\le\frac Ck+\frac{4k}n .
\]
Take $k=\floor{\sqrt n}$.
\end{proof}

\para{Local approximation of the sign} Let $\xi>0$. A measurable function can be approximated in $L^1$ by functions of finitely many coordinates. So there are an integer $\rho$ and a function $\varphi(g)\in[-1,1]$ on the undirected edges with the following properties: $\varphi(g)$ depends only on the field at sites within distance $\rho$ of $g$, it commutes with translations, and
\begin{equation}\label{eq:approx}
 \E\abs{\varphi(g)-\chi(g)}\le\xi\qquad\text{for every edge }g .
\end{equation}
We call the set of sites within distance $\rho$ of $g$ the \emph{window} of $g$. For a half-plane $\Hp$ let $\varphi_{\Hp}(g)=\varphi(g)$ if the window of $g$ is contained in $\Hp$, and $\varphi_{\Hp}(g)=0$ otherwise.

\begin{lemma}[Good excursions]\label{lem:excursion}
If $\xi$ is a sufficiently small constant, then for all sufficiently large $n$, every half-plane $\Hp$ and every entrance, the following three properties hold simultaneously with probability at least $c/\sqrt n$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item the edges $e_1,\dots,e_n$ are internal;
\item at most $n/20$ of these edges have a window that is not contained in $\Hp$;
\item $\displaystyle\Bigl|\frac1n\sum_{t=1}^n(-1)^t\varphi_{\Hp}(e_t)\Bigr|\ge\frac9{10}$.
\end{enumerate}
Whether \textup{(i)--(iii)} hold depends only on the field in $\Hp$.
\end{lemma}

\begin{proof}
The last statement is clear from the definitions. For the estimate let $\Hp=\{x_2\ge0\}$. The case of a lower half-plane is symmetric. Let $r=\ceil{T_0\sqrt n}$ and $L=400r^2$, where the constant $T_0\ge1$ will be chosen in Step~2. The idea is to start rays at height about $r$ inside $\Hp$, to wait until they leave $\Hp$, and to read them backwards.

\step{1}{Rays that start inside $\Hp$}
From every site at height $r,r+1,\dots,2r$ we start a ray in each of the four directions. Such a ray, with edges $e_0,e_1,\dots$, is called \emph{useful} if it lies on $\mathcal P$, if it leaves $\Hp$ within the first $L$ steps, and if
\begin{equation}\label{eq:useful}
 \sum_{j=0}^{L-1}\abs{\varphi(e_j)-\chi(e_j)}\le\frac n{20}.
\end{equation}
If the ray lies on $\mathcal P$, its first $L$ edges are different. A square of side $6r$ has at most $2(6r+1)^2<L$ edges. So within the first $L$ steps the ray moves a distance of more than $3r$ in at least one of the four directions. By symmetry, a ray with a random initial direction lies on $\mathcal P$ and moves down by more than $3r$ within $L$ steps with probability at least $\theta/4$. Then it leaves $\Hp$. By \eqref{eq:approx} and stationarity, the expectation of the left side of \eqref{eq:useful} is at most $L\xi$, so that \eqref{eq:useful} fails with probability at most $20L\xi/n$. If $\xi$ is small enough, depending on $T_0$, this is at most $\theta/8$. So a ray with a random initial direction is useful with probability at least $\theta/8$.

\step{2}{Rays that arrive at a given boundary edge}
Let every useful ray send unit mass from its initial column to the column in which it leaves $\Hp$ for the first time. The expected mass sent by a column is at least $4r\cdot\theta/8=c_1r$, where $c_1$ does not depend on $T_0$. By mass transport the expected mass received by a column is at least $c_1r$.

Consider a boundary edge and the useful rays that leave $\Hp$ through it, and let $e_s$ be this edge in the numbering of such a ray. Since the ray started at height at least $r\ge1$, we have $1\le s\le L-1$, and the ray is determined by the boundary edge and by $s$. How large is the contribution of the rays with $s<n$? There are at most $n$ of them, and there are none unless the reversed ray, entering $\Hp$ through the boundary edge, reaches height $r$ before it leaves $\Hp$. By \eqref{eq:hCn} their expected number is at most $n\,h(r)\le Cn/r$. Choose $T_0$ so large that $Cn/r\le c_1r/2$ for $r\ge T_0\sqrt n$, and fix $\xi$ according to Step~1. Then the expected number of useful rays with $s\ge n$ that arrive at the given boundary edge is at least $c_1r/2$. This number is at most $L$. So with probability at least $c_1r/(2L)=c_1/(800r)\ge c/\sqrt n$ there is at least one.

\step{3}{Reading the ray backwards}
Suppose that such a ray exists. The reversed ray enters $\Hp$ through the given boundary edge, and its next $n$ edges are $e_{s-1},\dots,e_{s-n}$. They are internal, so (i) holds. They lie on $\mathcal P$, so the signs $\chi$ alternate along them and the average in (iii), with $\chi$ in place of $\varphi_{\Hp}$, has absolute value $1$. By \eqref{eq:useful} it changes by at most $1/20$ if $\chi$ is replaced by $\varphi$.

If the window of an internal edge is not contained in $\Hp$, then the edge has an endpoint in one of the first $\rho+2$ rows of $\Hp$. By Lemma~\ref{lem:alpha} and Markov's inequality, the probability that there are more than $n/20$ such edges before the ray leaves $\Hp$ is at most $80(\rho+2)/n$. This is much smaller than $c/\sqrt n$. Outside this event (ii) holds, and replacing $\varphi$ by $\varphi_{\Hp}$ changes the average by at most $1/20$. So the average in (iii) is at least $1-\frac1{20}-\frac1{20}=\frac9{10}$ in absolute value.
\end{proof}

\subsection{Gluing two excursions with the wrong parity}\label{sec:glue}

We now complete the proof of Proposition~\ref{prop:unique}. Fix $\xi$ and $\varphi$ as in Lemma~\ref{lem:excursion}, and let $\Psi_n$ be defined by \eqref{eq:Av} with $\varphi_t=\varphi(e_t)$. We show that $\E[\Psi_n^2]\ge c/(1+\log n)$ for all large $n$. With $n=2^j$ this contradicts the first inequality in \eqref{eq:square}.

\begin{figure}[ht]
\centering\figHalfPlanes
\caption{Left and middle: an excursion into $\Hp_-$, read backwards in time, and an excursion into $\Hp_+$ are glued together in the row $x_2=1$, either straight on or with two mirrors (for an overview see Figure~\ref{fig:glue}). Right: if the event $\mathcal J_n$ occurs at the times $0$ and $t$, the trajectory uses three disjoint sets of rows.}\label{fig:halfplanes}
\end{figure}

\step{1}{Construction}
Let $\Hp_-=\{x_2\le0\}$ and $\Hp_+=\{x_2\ge2\}$. By Lemma~\ref{lem:excursion} there are signs $\sigma_-$ and $\sigma_+$, which may depend on $n$, such that for a ray entering $\Hp_\pm$ the properties (i)--(iii) hold with probability at least $c/(2\sqrt n)$ and the average in (iii) has the sign $\sigma_\pm$. By translation invariance the signs are the same for all entrances. Let $\mathcal A_n$ be the event that the following holds, see Figure~\ref{fig:halfplanes}.
\begin{itemize}
\item The edge $e_0$ leads from $(0,0)$ to $(0,1)$. The reversed ray enters $\Hp_-$ through it and has the properties (i)--(iii) with the sign $\sigma_-$.
\item If $\sigma_+=\sigma_-$, there is no mirror at $(0,1)$. The ray goes straight on and enters $\Hp_+$ through $e_1$. In this case let $\iota=1$.
\item If $\sigma_+\ne\sigma_-$, there are mirrors of slope $+1$ at $(0,1)$ and $(1,1)$. The ray turns to the east, then to the north, and enters $\Hp_+$ through $e_2$. In this case let $\iota=2$.
\item After entering $\Hp_+$ through $e_\iota$, the ray has the properties (i)--(iii) with the sign $\sigma_+$.
\end{itemize}
The initial direction, the field in $\Hp_-$, in the row $x_2=1$ and in $\Hp_+$ are independent. Hence
\begin{equation}\label{eq:PAn}
 \P(\mathcal A_n)\ge\frac14\cdot\min\Bigl(1-p,\frac{p^2}4\Bigr)\cdot\Bigl(\frac c{2\sqrt n}\Bigr)^2\ge\frac cn .
\end{equation}

\emph{On $\mathcal A_n$ we have $\abs{\Psi_n}\ge8/5$ if $n$ is large.} In the time of the ray, the excursion into $\Hp_-$ consists of the edges $e_{-1},\dots,e_{-n}$. The average of $(-1)^t\varphi_{\Hp_-}(e_t)$ over $t=-n,\dots,-1$ has the sign $\sigma_-$ and absolute value at least $9/10$. The excursion into $\Hp_+$ consists of $e_{\iota+1},\dots,e_{\iota+n}$. The average of $(-1)^t\varphi_{\Hp_+}(e_t)$ over $t=\iota+1,\dots,\iota+n$ has the sign $(-1)^\iota\sigma_+$, and by the choice of $\iota$ this is $-\sigma_-$. If we replace $\varphi_{\Hp_\pm}$ by $\varphi$, each average changes by at most $1/20$, because of (ii). If we replace the two time intervals by $1-n,\dots,0$ and $1,\dots,n$, the averages change by at most $2/n$ and $4/n$. So $\Av_n^+$ and $\Av_n^-$ have opposite signs and absolute values of at least $17/20-4/n$.

\step{2}{The construction occurs in every long time interval}
Let $\mathcal J_n$ be the event that $e_0$ points north, that $e_{-1},\dots,e_{-n}$ are internal to $\{x_2\le0\}$ and that $e_1,\dots,e_n$ are internal to $\{x_2\ge1\}$. Then $\mathcal A_n\subset\mathcal J_n$ and $\P(\mathcal J_n)=\alpha_n^2/4$. We estimate the probability that $\mathcal J_n$ occurs at time $0$ and again at time $t$, where $1\le t\le n$.

At time $t$ the edge $e_t$ leads from a site $(x,u)$ to $(x,u+1)$. The edges $e_1,\dots,e_{t-1}$ belong to the $n$ edges after $e_0$ and to the $n$ edges before $e_t$. So they run in the rows $1\le x_2\le u$, and $1\le u\le t$. In other words, the ray enters the strip $\{1\le x_2\le u\}$ from below through $e_0$ and leaves it through its top at time $t$. Let $q_{u,t}$ be the probability of this. The three parts of the trajectory before $e_0$, between $e_0$ and $e_t$, and after $e_t$ use the disjoint sets of rows $x_2\le0$, $1\le x_2\le u$ and $x_2\ge u+1$, see Figure~\ref{fig:halfplanes}. For fixed $u$ and $x$ the corresponding events are independent. We sum over $x$ and $u$ and obtain
\begin{equation}\label{eq:twotimes}
 \P\bigl(\mathcal J_n\cap\Shift^{-t}\mathcal J_n\bigr)\le\frac{\alpha_n^2}4\sum_{u=1}^tq_{u,t}.
\end{equation}
By the definition of $h$ and by \eqref{eq:hCn} we have $\sum_tq_{u,t}=h(u)\le C/u$.

Let $W$ be the number of times $t\in\{0,\dots,\floor{n/10}\}$ at which $\mathcal A_n$ occurs. Then $\E W\ge c$ by \eqref{eq:PAn}. Using $\mathcal A_n\subset\mathcal J_n$, stationarity, \eqref{eq:twotimes} and Lemma~\ref{lem:alpha} we get
\[
 \E W^2\le2n\Bigl(\P(\mathcal J_n)+\sum_{t=1}^n\P(\mathcal J_n\cap\Shift^{-t}\mathcal J_n)\Bigr)
 \le n\,\alpha_n^2\Bigl(1+\sum_{u=1}^nh(u)\Bigr)\le C(1+\log n).
\]
By the Cauchy--Schwarz inequality $\P(W>0)\ge(\E W)^2/\E W^2\ge c/(1+\log n)$.

\step{3}{Conclusion}
If $W>0$, then $\abs{\Psi_n\circ\Shift^h}\ge8/5$ for some $0\le h\le n/10$. By the second inequality in \eqref{eq:square} $\abs{\Psi_n}\ge8/5-4/10>1$. Therefore $\E[\Psi_n^2]\ge c/(1+\log n)$ for all large $n$, and in particular $\E[\Psi_{2^j}^2]\ge c/(1+j)$ for all large $j$. The sum over $j$ diverges, in contradiction to \eqref{eq:square}. This proves Proposition~\ref{prop:unique}.\qed
\section{Closing trajectories in annuli}\label{sec:annuli}

\begin{theorem}\label{thm:summable}
If $\theta>0$, then
\begin{equation}\label{eq:summable}
 K_i\to\infty\qquad\text{and}\qquad\sum_{i\ge0}\frac1{K_i}<\infty .
\end{equation}
\end{theorem}

The proof has two parts. First we show that there are infinitely many infinite trajectories, following Quas \cite{Quas}; this gives $K_i\to\infty$. Then we close an infinite trajectory inside an annulus.

\subsection{Infinitely many infinite trajectories}

\begin{lemma}\label{lem:infmany}
If $\theta>0$, there are almost surely infinitely many infinite trajectories.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:stationary}(a) the number of infinite trajectories is almost surely constant. It is not $0$, because $\theta>0$, and it is not $1$, by Proposition~\ref{prop:unique}. So there are at least two.

\step{1}{Two infinite trajectories meet with positive probability}
We claim that
\begin{equation}\label{eq:twomeet}
 q:=\P(\text{two different infinite trajectories visit the origin})>0 .
\end{equation}
Any two trajectories can be connected by a finite chain of trajectories in which successive members visit a common site: walk along a lattice path from one to the other. Among all such chains between two different infinite trajectories take a shortest one. Its intermediate members are finite cycles. We insert these cycles, one after the other, into the first infinite trajectory by changing the pairing at the successive common sites. This is always possible, because at a common site of an infinite trajectory and a finite cycle each of the two other pairings unites them. The last trajectory of the chain is not changed. After these finitely many changes two different infinite trajectories visit a common site. There are only countably many ways to prescribe such a finite change, and by Remark~\ref{rem:inverse} none of them can lead from an event of positive probability into a null set. So with positive probability there is a site visited by two different infinite trajectories, and by translation invariance the origin is such a site with positive probability.

\step{2}{A finite number is impossible}
Suppose that the number of infinite trajectories is almost surely finite. Choose $\eps>0$ such that $q-\eps>3\Gamma\eps$. Choose $r$ such that with probability at least $1-\eps/2$ all infinite trajectories visit $\Lambda_r$. Then choose $R>r$ such that with probability at least $1-\eps$ all infinite trajectories visit $\Lambda_r$ and moreover every piece of an infinite trajectory between two visits to $\Lambda_r$ stays in $\Lambda_R$. This is possible, because there are at most $2\abs{\Lambda_r}$ visits to $\Lambda_r$, and so there are finitely many such pieces and all of them are finite. Call this event $\mathcal E$.

Fix a site $z\notin\Lambda_R$. By \eqref{eq:twomeet} and translation invariance, with probability at least $q-\eps$ the event $\mathcal E$ occurs and two different infinite trajectories visit $z$. On $\mathcal E$ the site $z$ does not lie between two visits to $\Lambda_r$. So for each of the two trajectories exactly one of its two halves, seen from $z$, visits $\Lambda_r$, and the other half avoids it. We change the pairing at $z$ and connect the two halves that avoid $\Lambda_r$ with each other. The new field contains an infinite trajectory that does not visit $\Lambda_r$, so $\mathcal E$ does not occur in it. The changed site is fixed and there are at most three possibilities for the old pairing. By Lemma~\ref{lem:inverse}
\[
 q-\eps\le3\,\Gamma\,\P(\mathcal E^c)\le3\Gamma\eps ,
\]
which contradicts the choice of $\eps$.
\end{proof}

\begin{proof}[Proof that $K_i\to\infty$]
For $r=2^i$ let $Z_r$ be the number of arcs of $\Lambda_{32r}$ that visit $\Lambda_r$. Every infinite trajectory that visits $\Lambda_r$ contains at least one such arc, and different trajectories contain different arcs. By Lemma~\ref{lem:infmany} we have $Z_r\to\infty$ almost surely as $i\to\infty$. Every arc counted by $Z_r$ has diameter at least $8r$, so Lemma~\ref{lem:grid} with $R=65r$, $s=8r$ and $b=r$ gives $\E Z_r\le CK_i$. By Fatou's lemma $K_i\to\infty$.
\end{proof}

\subsection{A closed trajectory of prescribed size}\label{sec:closing}

We now prove the second statement in \eqref{eq:summable}. On an even cylinder, Li \cite[Lemma~4.3 and Proposition~4.4]{Li} joins two passages of a winding closed trajectory by changes at two sites and counts the inverse choices. In the plane we use an auxiliary arc instead. A related one-dimensional argument for spatial random permutations is due to Drogin and Hern\'andez \cite[proof of Lemma~2]{DroginHernandez}. Let $i$ be a good index, so large that the results of Section~\ref{sec:local} apply; this is possible because $K_i\to\infty$. We use the notation of that section: $w=2^i$, $K=K_i$, $\QQ=Q_{1000}$, the corner region $\Corner$ and the auxiliary arcs. Let $\mathcal C_i$ be the event that $\eo$ lies on a finite cycle whose sites are all contained in $Q_{1000}$ but not all in $Q_{50}$.

\begin{lemma}\label{lem:Ci}
For every sufficiently large good $i$ we have $\P(\mathcal C_i)\ge c/K_i$.
\end{lemma}

\begin{figure}[ht]
\centering\figAnnulus
\caption{The proof of Lemma~\ref{lem:Ci}; see Figure~\ref{fig:closing} for an overview. (a) The two ends of the infinite trajectory of $\eo$ meet the auxiliary arc $S$, oriented from $s$ to $s'$, at $\alpha$ and $\beta$. (b) After two exchanges $\eo$ lies on a finite cycle (shaded) that consists of the two ends up to $\alpha$ and $\beta$ and of the part of $S$ in between.}\label{fig:annulus}
\end{figure}

\begin{proof}
Cut $\eo$ at its midpoint. If $\ell(\eo)=\infty$, its two tips are connected with two ports on the boundary curve of $\QQ$. By \eqref{eq:PGood}, with probability at least $\theta-\P(\Good^c)\ge\theta/2$ this is the case and there are at least $c_1K$ auxiliary arcs and at most $C_1K$ arcs of diameter at least $w$. None of the auxiliary arcs contains $\eo$. We choose one of them, call it $S$, and denote its ports by $s$ and $s'$.

\step{1}{The two contacts}
We want the changed sites to lie outside $Q_{50}$. Therefore we use the loop erasure relative to the set
\[
 M=\QQ\setminus Q_{50}.
\]
Let $P$ be the arc that starts at one of the two tips. We claim that $S$ visits a site of $\LE_M(P)$, and that the sites of $\LE_M(P)$ up to and including the first such site are not in $\Corner$. To see this, go along $P$ to its first visit to $M$ and then from each site of $\LE_M(P)$ to the next one, filling in pieces of $P$ whose intermediate sites are in $Q_{50}$ (Lemma~\ref{lem:LE}(b)). This gives a lattice path from $\eo$ to a port on the boundary curve, and all its sites in $M$ belong to $\LE_M(P)$. The auxiliary arc does not visit $Q_{50}$. So the claim follows from Lemma~\ref{lem:auxgeom}(b).

Let $\alpha$ and $\beta$ be the first contacts obtained in this way for the two tips. They are different, because three arcs cannot visit the same site. We name the tips $a$ and $b$ such that $S$, oriented from $s$ to $s'$, visits the contact $\alpha$ of $a$ before the contact $\beta$ of $b$. Let $P_a$ and $P_b$ be the arcs that start at $a$ and $b$.

\step{2}{Two exchanges}
We carry out the exchange first at the ordered starts $(a,s)$ and then at the ordered starts $(b,s')$, both times with the set $M$; see Figure~\ref{fig:annulus}.

The first exchange takes place at $\alpha$. Afterwards $a$ is connected with $s'$, and $s$ with $\pi(a)$. The arc from $s'$ to $a$ runs along $S$ from $s'$ back to $\alpha$, so it still visits $\beta$. The arc $P_b$ has not changed. So the second exchange is possible. It takes place at $\beta$ or at an earlier site of $\LE_M(P_b)$; in any case this site is neither in $\Corner$ nor in $Q_{50}$. Afterwards $b$ is connected with $a$, and $s'$ with $\pi(b)$.

When $\eo$ is restored, it lies on a finite cycle in $\QQ$, and this cycle visits the second changed site, which is outside $Q_{50}$. So the output belongs to $\mathcal C_i$.

\step{3}{Counting}
In the output, the arcs that start at $s$ and at $s'$ visit a changed site outside $\Corner$. The ports $s$ and $s'$ are at a distance of at least $(399-121)w$ from the complement of $\Corner$ in $\QQ$. So both arcs have diameter at least $w$. Since two changes create at most four new arcs, there are at most $C_1K+4$ arcs of diameter at least $w$ in the output, and hence at most $CK^2$ possibilities for the pair $(s,s')$. Given $s$, $s'$ and the names of the two tips, we cut $\eo$ again and undo the exchanges in the reverse order. So every output has at most $CK^2$ inverses, and there are at least $c_1K$ choices. By \eqref{eq:ratio}
\[
 \frac\theta2\le\Gamma^2\,\frac{CK^2}{c_1K}\,\P(\mathcal C_i).\qedhere
\]
\end{proof}

\begin{proof}[Proof that $\sum1/K_i<\infty$]
A finite cycle belongs to $\mathcal C_i$ only if the largest norm of its sites lies in the interval $(50\cdot2^i,1000\cdot2^i]$. For a given cycle this is possible for at most five values of $i$. Hence $\sum_i\P(\mathcal C_i)\le5$, and Lemma~\ref{lem:Ci} gives
\begin{equation}\label{eq:sumgood}
 \sum_{i\text{ good}}\frac1{K_i}<\infty .
\end{equation}

It remains to treat the indices that are not good. There are infinitely many good indices, since $K_i\to\infty$ and hence $K_i=\Ks_i$ for infinitely many $i$. Let $i\ge s_0$ be an index that is not good, and let $k>i$ be the next good index. Starting from $k-1$ we go backwards. At each index $i'$ with $i\le i'<k$ one of the two tests in \eqref{eq:good} fails, say the one with $s\in\{6,s_0\}$; then $d_{i'}-d_{i'-s}>1024s$, and we pass on to $i'-s$. We stop before we would get below $i$. The steps cover the interval from $i$ to $k-1$ up to a remainder of length less than $s_0$. Since $d$ is nondecreasing,
\[
 d_k-d_i\ge1024\,(k-1-i-s_0).
\]
Together with $\log_2K_i=i-d_i$ this gives
\[
 \frac1{K_i}=\frac{2^{(k-i)-(d_k-d_i)}}{K_k}\le2^{1024(1+s_0)}\,\frac{2^{-1023(k-i)}}{K_k}.
\]
For fixed $k$ we sum over all $i$ whose next good index is $k$. The sum is at most a constant times $1/K_k$. By \eqref{eq:sumgood} the sum over all $i\ge s_0$ is finite. The finitely many remaining terms are finite, because all $K_i$ are positive.
\end{proof}
\section{Fast crossings and the stopped displacement}\label{sec:fast}

\emph{From here to the end of Section~\ref{sec:end} we assume $\theta>0$.} We shall use freely that $K_i\to\infty$ and $\sum_i1/K_i<\infty$ (Theorem~\ref{thm:summable}).

\subsection{Definitions and result}

\para{Fast crossings and time scales} Let $h(n;l)$ be the probability that a ray which enters a strip of width $n$ crosses it with at most $l$ visits, where a site visited twice counts twice. Put
\begin{equation}\label{eq:Fdef}
 F_i(l)=2^i\,h(2^i;l)\le K_i,\qquad t_i=\frac{4^i}{\Ks_i}.
\end{equation}
So $F_i(l)$ is the expected number of \emph{fast} crossings from $2^i$ consecutive entrances. The number $t_i$ is the natural time for a crossing of width $2^i$: if $\Ks_i$ rays share the $4^i$ sites of a square, each of them gets about $t_i$ visits. Since $h$ is nonincreasing, $\Ks_i\le\Ks_{i+1}\le2\Ks_i$, and therefore
\begin{equation}\label{eq:titi}
 2t_i\le t_{i+1}\le4t_i,\qquad t_0=1,\qquad 2^i\le t_i\le4^i.
\end{equation}

\para{Stopped displacement} Let $e_0,e_1,\dots$ be the edges traversed by a ray with uniform initial direction, and let $X_l$ be the vector from the midpoint of $e_0$ to the midpoint of $e_l$. For $t\ge1$ let $\tau=\tau_t$ be a geometric random time with mean $t$, independent of everything else, that is, $\P(\tau=l)=\frac1t(1-\frac1t)^{l-1}$ for $l\ge1$. For $k\in\{1,2,4\}$ let
\begin{equation}\label{eq:moments}
 m_k(l)=\E\bigl[\one_{\{\ell(e_0)>l\}}\abs{X_l}^{2k}\bigr],\qquad
 M_k(t)=\E\bigl[\one_{\{\ell(e_0)>\tau\}}\abs{X_\tau}^{2k}\bigr]=\frac1t\sum_{l\ge1}\Bigl(1-\frac1t\Bigr)^{l-1}m_k(l).
\end{equation}
The ray is stopped when it returns to $e_0$; displacements after the first period do not count. We define
\begin{equation}\label{eq:Dbeta}
 D(t)=\frac{M_1(t)}t,\qquad \Ds(t)=1+\sup_{1\le s\le t}D(s),\qquad \beta(t)=1+\frac{M_4(t)^{1/4}}t.
\end{equation}
If the ray moved diffusively, with $\abs{X_l}^2$ of order $l$, then $D$ and $\beta$ would be bounded. Since $\abs{X_l}\le l$, all these quantities are finite.

\begin{theorem}\label{thm:disp}
There is a constant $C$ such that
\begin{equation}\label{eq:disp}
 \Ks_i\le C\,\Ds(4^i)\quad(i\ge0)\qquad\text{and}\qquad\beta(t)\le C\,\Ds(t)\quad(t\ge1).
\end{equation}
\end{theorem}

\para{Plan of the proof} The main step is Proposition~\ref{prop:fast}: for $l$ much smaller than $t_i$, fast crossings are rare, $F_i(l)\le C\Ks_i(l/t_i)^8$. We prove it by comparing fast crossings of width $2^i$ with fast crossings of the smaller width $2^{i-8}$. A fast arc across a wide rectangle is cut open at many places with the help of many short connections (Lemma~\ref{lem:short}). This produces two shorter fast arcs in so many ways that the original one must have been unlikely (Lemma~\ref{lem:compare}). In Section~\ref{sec:moments} we translate the result into moments of the displacement.

\subsection{Short connections in a tall rectangle}

For a good index $j$ we put
\begin{equation}\label{eq:lambdaj}
 a=2^j,\qquad\lambda_j=\frac{4^j}{K_j},\qquad\Rect_j=\{1,\dots,16a\}\times\{1-500a,\dots,500a\}.
\end{equation}
The number $\lambda_j$ is the typical length of an arc at scale $j$. We have $\lambda_j\ge a$, because $K_j\le2^j$, and $\lambda_j\ge t_j$, because $K_j\le\Ks_j$. For an edge $e$ of $\Rect_j$ let $\conn(e)$ be the number of other edges of $\Rect_j$ to which $e$ is connected inside $\Rect_j$.

\begin{lemma}\label{lem:connlength}
For every sufficiently large good $j$ and every edge $e$ of $\Rect_j$ we have $\E\conn(e)\le C\lambda_j$.
\end{lemma}

\begin{proof}
The rectangle $\Rect_j$ is contained in the square $Q_{1000}$ belonging to the scale $w=a$. By Lemma~\ref{lem:connect} an edge at distance $r$ from $e$ is connected with $e$ with probability at most $Ca/(K_jr)$. There are at most $C(k+1)$ edges at a distance between $k$ and $k+1$, and different midpoints have distance at least $\frac12$. Summing over $0\le k\le1001a$ we get $\E\conn(e)\le Ca\cdot a/K_j$.
\end{proof}

Let $\mathcal A_-$ and $\mathcal A_+$ be the sets of internal edges of $\Rect_j$ whose midpoints have distance at most $a$ from $(7a,-350a)$ and $(7a,350a)$, respectively. For a constant $B_0$, to be chosen, let $J=\floor{B_0\lambda_j}$.

\begin{definition}[Short connection]\label{def:short}
A \emph{short connection} is a piece of a trajectory that leads from an edge $e\in\mathcal A_-$ to an edge $f\in\mathcal A_+$, visits only sites of $\Rect_j$, makes at most $J$ visits and does not contain $e$ or $f$ in between. The edges $e$ and $f$ are its \emph{end edges}.
\end{definition}

\begin{lemma}[Many short connections]\label{lem:short}
There are constants $B_0$ and $c>0$ such that for every sufficiently large good $j$ the following holds with probability at least $1-Ce^{-cK_j}$: for every set $\mathcal Z$ of at most $\lambda_j$ edges there are at least $cK_j\lambda_j^2$ short connections whose end edges do not belong to $\mathcal Z$.
\end{lemma}

\begin{figure}[ht]
\centering\figRectangle
\caption{The rectangle $\Rect_j$, with the vertical direction compressed. (a) Proof of Lemma~\ref{lem:short}: two exchanges at the marked sites create a connection between $e_-$ and $e_+$. (b) Proof of Lemma~\ref{lem:compare}: a fast arc crosses the shaded band and must meet every short connection. After an exchange, two arcs lead from the ends of the fast arc to $\mathcal A_-$ and $\mathcal A_+$.}\label{fig:rectangle}
\end{figure}

\begin{proof}
Let $N$ be the number of short connections. We first show that $\E N\ge cK_j\lambda_j^2$.

\step{1}{Two rays to the left side}
Take sites $z_-$ and $z_+$ within distance $a/2$ of $(7a,-350a)$ and $(7a,350a)$. At each of them choose a direction uniformly at random, and let $e_\pm$ be the edge that leaves $z_\pm$ in this direction. Cut $e_-$ and $e_+$, and let $u_\pm$ be the tips from which the rays start in the chosen directions. Let $\mathcal S_\pm$ be the square with centre $z_\pm$ whose leftmost column is column $1$. These two squares are disjoint and contained in $\Rect_j$. If a ray from $z_\pm$ is infinite, it leaves $\mathcal S_\pm$, and by symmetry all four sides are equally likely for the first exit. So it leaves $\mathcal S_\pm$ through the left side with probability at least $\theta/4$. For the two rays these events are independent. On their intersection we have two arcs of $\Rect_j$, from $u_-$ and from $u_+$ to ports $v_-$ and $v_+$ on the left side, which stay in $\mathcal S_-$ and $\mathcal S_+$. All edges of these arcs are connected with $e_\pm$ inside $\Rect_j$. By Lemma~\ref{lem:connlength} and Markov's inequality, both arcs have at most $C_2\lambda_j$ visits with probability at least $\theta^2/16-\theta^2/32=\theta^2/32$, if $C_2$ is large.

\step{2}{Vertical arcs}
By Proposition~\ref{prop:long} and Corollary~\ref{cor:arcs}, with probability close to $1$ there are at least $cK_j$ arcs that connect the bottom of $\Rect_j$ with its top inside the strip $a+1\le x_1\le2a$. This strip has $1000a^2=1000K_j\lambda_j$ sites, and each site is visited at most twice. So at least half of these arcs have at most $C_3\lambda_j$ visits, if $C_3$ is large. We also require that there are at most $C_4K_j$ ports of $\Rect_j$ from which the arc reaches a distance of at least $a/2$. By Lemma~\ref{lem:grid} with $b=2^{j-5}$ and \eqref{eq:goodratio}, and by Corollary~\ref{cor:arcs}, this holds with probability close to $1$ as well.

\step{3}{Two exchanges}
All requirements of Steps~1 and~2 hold together with probability at least $\theta^2/64$. Choose one of the at least $cK_j$ vertical arcs, with bottom port $s_0$ and top port $s_1$. We carry out the exchanges at the ordered starts $(u_-,s_0)$ and then $(v_+,u_-)$, with $M$ consisting of all sites; see Figure~\ref{fig:rectangle}(a).
\begin{center}
\begin{tabular}{lccc}
\toprule
original network & $u_-\to v_-$ & $s_0\to s_1$ & $v_+\to u_+$\\
after $(u_-,s_0)$ & $u_-\to s_1$ & $s_0\to v_-$ & $v_+\to u_+$\\
after $(v_+,u_-)$ & $u_-\to u_+$ & $s_0\to v_-$ & $v_+\to s_1$\\
\bottomrule
\end{tabular}
\end{center}
The first exchange is possible: the loop erasure of the arc from $u_-$ crosses the strip $a+1\le x_1\le2a$ inside $\mathcal S_-$ from right to left, and the vertical arc crosses it from bottom to top. The changed site is in $\mathcal S_-$. From there the new arc from $u_-$ runs along the vertical arc to the top. So it crosses $\mathcal S_+$ inside the strip from bottom to top. The loop erasure of the arc from $v_+$ to $u_+$ crosses the strip inside $\mathcal S_+$ from left to right. So the second exchange is possible.

The result is a connection from $u_-$ to $u_+$ with at most $(2C_2+C_3)\lambda_j$ visits. We choose $B_0\ge2C_2+C_3+1$. Then $e_-$ and $e_+$ are the end edges of a short connection.

\step{4}{Counting}
The two other arcs of the output lead from $s_0$ at the bottom to $v_-$ at the height of $\mathcal S_-$, and from $v_+$ at the height of $\mathcal S_+$ to $s_1$ at the top. Both reach a distance of at least $a$ from their first port. In the output there are at most $C_4K_j+C$ ports with this property. So there are at most $CK_j^2$ possibilities for the two arcs, and together with $u_-$ they contain all the starting ports that are needed in order to undo the two exchanges. By \eqref{eq:ratio}, applied for fixed directions and then averaged over them, the edges $e_-$ and $e_+$ are the end edges of a short connection with probability at least $cK_j/K_j^2=c/K_j$. There are at least $ca^4$ pairs $(z_-,z_+)$, and a pair of edges arises from at most four of them. Hence
\[
 \E N\ge\frac{ca^4}{K_j}=cK_j\lambda_j^2 .
\]

\step{5}{Concentration}
The number $N$ counts pairs of edges and is not a sum over arcs. We make it one by means of marks. Mark every edge independently with probability $1/\lambda_j$. For every edge $e\in\mathcal A_-$ and each of the two directions consider the following exploration. It checks whether $e$ is marked. If so, it follows the ray from $e$ until it arrives at a marked edge, leaves $\Rect_j$, or has made $J$ visits. Its output is $1$ if it has arrived at a marked edge and this edge belongs to $\mathcal A_+$; in all other cases it is $0$. Let $Y$ be the sum of the outputs. Tracing backwards to the last marked edge we see that every pairing and every mark is inspected by at most four of these explorations.

Let $\overline Y$ be the conditional expectation of $Y$ given the pairings. A short connection with $k\le J$ visits contributes $\lambda_j^{-2}(1-1/\lambda_j)^{k-1}$ to $\overline Y$, and this lies between $e^{-2B_0}\lambda_j^{-2}$ and $\lambda_j^{-2}$. Hence
\[
 e^{-2B_0}\lambda_j^{-2}N\le\overline Y\le\lambda_j^{-2}N,\qquad\E Y=\E\overline Y\ge cK_j .
\]
Let $C$ be the constant of Theorem~\ref{thm:conc} for $k=4$. By Jensen's inequality for conditional expectations and \eqref{eq:conc3} with $s=-1/C$,
\[
 \E e^{-\overline Y/C}\le\E e^{-Y/C}\le\exp\Bigl(-\bigl(1-\tfrac1e\bigr)\frac{\E Y}C\Bigr).
\]
So $\P(\overline Y\le\frac12\E Y)\le e^{-cK_j}$ by Markov's inequality. Outside this event $N\ge\lambda_j^2\,\overline Y\ge cK_j\lambda_j^2$.

\step{6}{Removing edges}
An edge is an end edge of at most $2J$ short connections, because there are two directions and at most $J$ possible lengths. The removal of $\lambda_j$ edges therefore destroys at most $2J\lambda_j\le2B_0\lambda_j^2$ short connections. Since $K_j\to\infty$, this is less than half of $cK_j\lambda_j^2$ if $j$ is large.
\end{proof}

\subsection{Comparing fast crossings at two scales}

\begin{lemma}\label{lem:compare}
For every sufficiently large good index $j$, every $i\ge j+20$ and every $1\le l\le\lambda_j$
\begin{equation}\label{eq:compare}
 F_i(l)\le C\,\frac{h_{i-8}}{h_j}\,F_{i-8}(l)+C\Ks_i\,\exp\bigl(i-j-cK_j\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Let $n=2^i$, $a=2^j$ and $\mathcal V=\{1,\dots,n\}\times\{-3n,\dots,3n\}$. Let $N_{\mathrm f}$ be the number of arcs of $\mathcal V$ that lead from the left to the right side with at most $l$ visits and stay in the rows $\abs{x_2}\le2n$. We call them \emph{fast arcs}.

\step{1}{Reduction to a finite rectangle}
We claim that $F_i(l)\le3\,\E N_{\mathrm f}$. Consider the $n+1$ entrances of the strip $\{1,\dots,n\}\times\Z$ in the rows $\abs y\le n/2$. The expected number of them from which the strip is crossed with at most $l$ visits is $(n+1)h(n;l)\ge F_i(l)$. If the crossing stays in the rows $\abs{x_2}<2n$, it is a fast arc. If it reaches the row $2n$ first, then its piece from the last visit to row $n-1$ to the first visit to row $2n$ crosses the $n$ rows $n,\dots,2n-1$ upwards inside the columns $1,\dots,n$. This piece is a fast arc of a suitable rotated copy of $\mathcal V$, and it determines the entrance by backward tracing. If the crossing reaches the row $-2n$ first, the same holds with a reflected copy. The expected numbers of fast arcs are the same in all three rectangles.

\step{2}{An auxiliary count}
Let $Z$ be the number of ports of $\mathcal V$ from which the arc reaches a distance of at least $n/8$ from the port within at most $l$ visits. We claim that
\begin{equation}\label{eq:Z}
 \E Z\le CF_{i-8}(l),\qquad\E Z^2\le CK_{i-8}F_{i-8}(l).
\end{equation}
The initial piece of such an arc contains a crossing of a strip of width $n/256=2^{i-8}$ whose position is a multiple of $n/256$, as in the proof of Lemma~\ref{lem:grid}, and this crossing has at most $l$ visits. There are at most $C$ positions and at most $Cn$ entrances for each of them, and the crossing determines the port by backward tracing. This gives the first claim. By \eqref{eq:conc2}, as in Corollary~\ref{cor:arcs}, $\Var Z\le C\,\E Z$. Hence $\E Z^2\le C\,\E Z+(\E Z)^2$, and the second claim follows because $F_{i-8}(l)\le K_{i-8}$ and $K_{i-8}\ge1$. Since $N_{\mathrm f}\le Z$, we also have $\E N_{\mathrm f}^2\le C(\Ks_i)^2$.

\step{3}{Rectangles along a fast arc}
For every $y\in a\Z^2$ with $\norm y\le4n$ and each of the four rotations by multiples of a right angle, rotate the rectangle $\Rect_j+(10a,0)$ about the origin and then translate it by $y$. Let $\mathcal B$ be the event that the statement of Lemma~\ref{lem:short} fails for at least one of these rectangles. Then $\P(\mathcal B)\le C(n/a)^2e^{-cK_j}$.

Let $P$ be a fast arc, oriented from left to right. For every multiple $\zeta$ of $4096a$ between $n/3$ and $2n/3$ we choose one of these rectangles as follows. Let $x$ be the first site of $P$ in column $\zeta$, and let $y=(\zeta,y_2)$, where $y_2$ is the multiple of $a$ closest to $x_2$. Follow $P$ from $x$ until it reaches the boundary of the square with centre $y$ and radius $32a$ for the first time. Choose the rotation such that, in coordinates $(u_1,u_2)$ centred at $y$ and rotated accordingly, this happens on the side $u_1=32a$. In these coordinates $P$ contains a path that starts with $\abs{u_1}\le a$, stays in $\abs{u_2}\le32a$ and ends at $u_1=32a$. It crosses the set
\[
 \{10a<u_1\le26a,\ \abs{u_2}\le32a\}
\]
from left to right. The rectangle consists of the points with $10a<u_1\le26a$ and $-500a<u_2\le500a$. Every short connection in it, and also its loop erasure, leads from $u_2\le-349a$ to $u_2\ge349a$ and crosses the same set from bottom to top; see Figure~\ref{fig:rectangle}(b). By Lemma~\ref{lem:planar}(b) it meets $P$.

Since $a\le2^{-20}n$, the chosen rectangles are contained in $\mathcal V$, all their sites have distance more than $n/8+1$ from all ports of $\mathcal V$, rectangles belonging to different $\zeta$ are disjoint, and there are at least $2^{-14}n/a$ of them.

\step{4}{The exchange}
Suppose that $\mathcal B$ does not occur. The fast arc $P$ has at most $l-1\le\lambda_j$ internal edges. By Lemma~\ref{lem:short}, applied with the set $\mathcal Z$ of these edges, each of the chosen rectangles contains at least $cK_j\lambda_j^2$ short connections whose end edges $e$ and $f$ are not on $P$. Such a connection has no edge in common with $P$. Otherwise it would be a piece of the same trajectory, and following $P$ from the common edge in both directions we would find $e$ or $f$ on $P$. In total we can choose the connection in at least
\begin{equation}\label{eq:choicesfast}
 c\,\frac na\,K_j\lambda_j^2
\end{equation}
ways. We cut $e$ and $f$. Let $S$ be the connection, oriented from the tip $u$ of $e\in\mathcal A_-$ to the tip $u'$ of $f\in\mathcal A_+$, and let $s$ and $s'$ be the left and the right port of $P$. We carry out the exchange at the ordered starts $(u,s)$ with $M$ consisting of all sites. Afterwards $u$ is connected with $s'$, and $s$ with $u'$. Then we restore $e$ and $f$.

\step{5}{Counting inverses}
Consider the ray that enters $\mathcal V$ at $s$ in the output. It follows $P$ up to the changed site and then the connection $S$ up to $f$, without using $e$ or $f$ before. So it arrives at $f$ after at most $l+J$ visits. In the same way the ray that enters at $s'$ arrives at $e$ after at most $l+J$ visits. Therefore the input is determined by $s$, $s'$ and the two numbers of visits: they give us $e$, $f$ and the tips $u$, $u'$, we cut these edges and undo the exchange at the ordered starts $(u,s)$. Then we know $P$, hence all rectangles chosen for $P$, and the one that contains $e$ and $f$. Moreover, both $s$ and $s'$ are counted by $Z$ in the output. Indeed, the first part of the ray, up to the changed site, is the same as before, it has at most $l$ visits, and the changed site has distance more than $n/8$ from the port. So the number of inverses is at most $C(l+J)^2Z^2$.

\step{6}{Conclusion}
From Lemma~\ref{lem:inverse}, \eqref{eq:choicesfast} and $l+J\le(1+B_0)\lambda_j$ we get
\[
 \E[N_{\mathrm f}\one_{\mathcal B^c}]\le C\,\frac{a}{nK_j}\,\E Z^2\le C\,\frac{aK_{i-8}}{nK_j}\,F_{i-8}(l)=2^{-8}C\,\frac{h_{i-8}}{h_j}\,F_{i-8}(l).
\]
On $\mathcal B$ we use the Cauchy--Schwarz inequality:
\[
 \E[N_{\mathrm f}\one_{\mathcal B}]\le(\E N_{\mathrm f}^2)^{1/2}\,\P(\mathcal B)^{1/2}\le C\Ks_i\,\frac na\,e^{-cK_j}\le C\Ks_i\exp(i-j-cK_j).
\]
Together with Step~1 this proves \eqref{eq:compare}.
\end{proof}

\subsection{Iteration}

In order to use \eqref{eq:compare} repeatedly we have to find good scales $j$ at which $K_j$ is large and $h_{i-8}/h_j$ is small. This is where the summability of $1/K_i$ is needed.

\begin{lemma}\label{lem:iterate}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $\delta>0$ there are $i_0$ and $L_0$ such that $h_{k'}\le\delta h_{k}$ for all $k\ge i_0$ and $k'\ge k+L_0$.
\item For every $A>0$ there is $q_0$ such that the following holds for all integers $q\ge q_0$ and $i\ge4q$: if $K_i\ge\Ks_ie^{-64(q+1)}$, then there is a good index $j\in[i-2q,i-q]$ with $K_j\ge Aq$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $k$ be large. If $d_{k+s_0}-d_k>1$, the sequence $d$ has increased by more than $1$ between $k$ and $k+s_0$. If $d_{k+s_0}-d_k\le1$, then $k+s_0$ is good, and by Lemma~\ref{lem:decrease} $d_{k+s_0+3}\ge d_{k+s_0}+c_0$. In both cases $d_{k+s_0+3}\ge d_k+\min(1,c_0)$. We iterate this.

(b) By \eqref{eq:badcount} the number of indices in $[i-2q,i]$ that are not good is at most
\[
 \frac{2q+s_0+64(q+1)/\log2}{512}<\frac q2
\]
if $q$ is large. So at least $q/2$ indices in $[i-2q,i-q]$ are good. If all of them satisfied $K_j<Aq$, the sum of $1/K_j$ over this interval would be larger than $1/(2A)$. Since $i-2q\ge2q$ and $\sum1/K_j<\infty$, this is impossible for large $q$.
\end{proof}

\begin{proposition}[Fast crossings are rare]\label{prop:fast}
There is a constant $C_5$ such that for all $i\ge0$ and $l\ge1$
\begin{equation}\label{eq:fast}
 F_i(l)\le C_5\,\Ks_i\,\Bigl(\frac l{t_i}\Bigr)^8 .
\end{equation}
\end{proposition}

The exponent $8$ has no special meaning. It is chosen such that the eighth moment of the displacement, which enters $\beta(t)$ and is needed in Section~\ref{sec:derivative}, can be bounded in Section~\ref{sec:moments}.

\begin{proof}
We use induction on $i$. Let $C$ and $c$ be the constants in \eqref{eq:compare}. Choose $\delta$ in Lemma~\ref{lem:iterate}(a) such that $C\delta4^{64}\le\frac12$ and $A$ in Lemma~\ref{lem:iterate}(b) such that $cA\ge130$. Let $Q$ be a large integer, to be fixed at the end, and put $C_5=e^{64Q}$.

If $l<2^i$, the strip cannot be crossed and $F_i(l)=0$. Let $l\ge2^i$ and $\varrho=\log(t_i/l)$. The right side of \eqref{eq:fast} is $\Ks_ie^{64Q-8\varrho}$. If $\varrho\le8Q$, this is at least $\Ks_i\ge F_i(l)$. So let $\varrho>8Q$, and put $q=\floor{\varrho/8}\ge Q$. Since $t_i/l\le2^i$, we have $\varrho\le i$ and therefore $i\ge8q$. If $K_i<\Ks_ie^{-64(q+1)}$, then
\[
 F_i(l)\le K_i<\Ks_ie^{-64(q+1)}\le\Ks_ie^{-8\varrho},
\]
and we are done. Otherwise Lemma~\ref{lem:iterate}(b) gives a good index $j\in[i-2q,i-q]$ with $K_j\ge Aq$. If $Q$ is large enough, then $j$ is as large as required in Lemma~\ref{lem:compare}, $i\ge j+20$, and $h_{i-8}\le\delta h_j$ by Lemma~\ref{lem:iterate}(a). Moreover, by \eqref{eq:titi},
\[
 l=t_ie^{-\varrho}\le4^{2q}t_je^{-8q}\le t_j\le\lambda_j .
\]
So Lemma~\ref{lem:compare} applies. By the induction hypothesis for $i-8$ and since $t_i\le4^8t_{i-8}$, the first term on the right side of \eqref{eq:compare} is at most
\[
 C\delta\,C_5\Ks_{i-8}\Bigl(\frac l{t_{i-8}}\Bigr)^8\le C\delta\,4^{64}\,C_5\Ks_i\Bigl(\frac l{t_i}\Bigr)^8\le\frac12C_5\Ks_i\Bigl(\frac l{t_i}\Bigr)^8 .
\]
The second term is at most $C\Ks_ie^{2q-cAq}\le C\Ks_ie^{-128q}$. For $q\ge Q$ and $Q$ large, this is at most $\frac12\Ks_ie^{-64(q+1)}\le\frac12\Ks_ie^{-8\varrho}\le\frac12C_5\Ks_i(l/t_i)^8$. This completes the induction.
\end{proof}

\subsection{From crossings to moments of the displacement}\label{sec:moments}

\begin{lemma}\label{lem:moments}
For all integers $i\ge0$, $l\ge1$ and $N\ge1$
\begin{align}
 \P\Bigl(\max_{0\le u\le l}\norm{X_u}\ge8\cdot2^i\Bigr)&\le C\,\frac{l\,F_i(l)}{4^i}\le C\Bigl(\frac l{t_i}\Bigr)^9,\label{eq:maxdisp}\\
 K_{i+2}&\le8F_i(l)+\frac{C\,4^i}N+\frac C{l^2}\sum_{u=1}^Nm_1(u).\label{eq:Kmoment}
\end{align}
\end{lemma}

The first estimate says that a large displacement within a short time requires a fast crossing. The second one goes in the opposite direction: if crossings are frequent but not fast, then there are many pairs of edges on one trajectory that are far apart, and this makes the second moments large.

\begin{proof}
Let $n=2^i$.

\step{1}{Proof of \eqref{eq:maxdisp}}
For $n=1$ the claim holds with a large $C$, since $F_0(l)\ge1-p$. Let $n\ge2$. Start a ray from every site of $\Lambda_n$ in one fixed direction, and call it \emph{far} if it moves a distance of at least $8n$ within $l$ steps. A far ray leaves $\Lambda_{2n}$. Consider the signed coordinate which exceeds $2n$ at the first exit from $\Lambda_{2n}$. Between its last step from level $n$ to level $n+1$ before this exit and the exit, the ray crosses a strip of width $n$ with at most $l$ visits. There are $4(4n+1)$ possible entrances for this crossing. The entrance together with the time at which the ray passes it determines the starting point, and there are at most $l$ possible times. So the expected number of far rays is at most $4(4n+1)\,l\,h(n;l)$. Division by $\abs{\Lambda_n}=(2n+1)^2$ gives the first inequality in \eqref{eq:maxdisp}. The second one follows from \eqref{eq:fast} and $t_i\Ks_i=4^i$.

\step{2}{Fast and slow crossings}
For \eqref{eq:Kmoment} we consider crossings of the strip $\{1,\dots,4n\}\times\Z$. The \emph{first part} of a crossing ends when it reaches column $n+1$ for the first time. The \emph{last part} begins with the last step from column $3n$ to column $3n+1$. Both parts are crossings of strips of width $n$. We call the crossing \emph{slow} if both parts have more than $l$ visits. The probability that the first part has at most $l$ visits is at most $h(n;l)$. The same bound holds for the last part. To see this, let the ray from row $y$ send unit mass to the row in which its last part begins, if this part has at most $l$ visits. A row receives mass from at most one ray, and only if a fast crossing begins there, so mass transport gives the claim. Therefore
\begin{equation}\label{eq:slowfast}
 h(4n)\le2h(n;l)+\P(\text{the ray crosses the strip of width }4n\text{ slowly}).
\end{equation}

\step{3}{A slow crossing is expensive}
For a directed edge $e$ let $X_u(e)$ be the displacement after $u$ steps of the ray that starts at $e$, and define its cost
\[
 \kappa(e)=\frac1{N+1}+\frac1{4n^2l^2}\sum_{u=1}^N\one_{\{\ell(e)>u\}}\abs{X_u(e)}^2 .
\]
Let $e_0,\dots,e_s$ be the edges of a slow crossing. We claim that $\sum_{v=0}^s\kappa(e_v)\ge1$. The edges are all different, and $\ell(e_v)>s$. If $s\ge N$, the first $N+1$ edges have total cost at least $1$ because of the first term. Let $s<N$. The first $l$ edges belong to the first part, and their midpoints have a first coordinate of at most $n$. The last $l$ edges belong to the last part, and their midpoints have a first coordinate larger than $3n$. For each of the $l^2$ pairs consisting of one of the first and one of the last $l$ edges, the time difference is between $1$ and $N$, and the displacement is larger than $2n$. So the second terms add up to at least $l^2(2n)^2/(4n^2l^2)=1$.

\step{4}{The expected cost}
Each slow crossing starting in row $y$ sends the cost of each of its edges to the row of this edge. Every directed edge lies on at most one crossing, and there are at most $Cn$ directed edges of the strip in every row. The expected cost of a directed edge is $\frac1{N+1}+\frac1{4n^2l^2}\sum_{u\le N}m_1(u)$, because by symmetry the moments are the same for all initial directions. Mass transport and Step~3 give
\[
 \P(\text{slow crossing})\le Cn\Bigl(\frac1N+\frac1{n^2l^2}\sum_{u=1}^Nm_1(u)\Bigr).
\]
We insert this into \eqref{eq:slowfast} and multiply by $4n$. Since $K_{i+2}=4n\,h(4n)$, this is \eqref{eq:Kmoment}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:disp}]
\step{1}{The eighth moment}
For $t\ge1$ let $i=i(t)$ be the largest index with $t_i\le t$. We claim that
\begin{equation}\label{eq:betaK}
 \beta(t)\le C\Ks_{i(t)} .
\end{equation}
By \eqref{eq:titi} we have $t_{i+g}\ge2^gt_i\ge2^gt/4$ for all $g\ge0$. So \eqref{eq:maxdisp} gives
\[
 \P\bigl(\norm{X_l}\ge8\cdot2^{i+g}\bigr)\le C\,2^{-9g}\Bigl(\frac lt\Bigr)^9 .
\]
We split the eighth moment according to the size of $\norm{X_l}$ and obtain
\[
 \E\abs{X_l}^8\le C\,2^{8i}\Bigl(1+\Bigl(\frac lt\Bigr)^9\sum_{g\ge0}2^{8g}2^{-9g}\Bigr)\le C\,2^{8i}\Bigl(1+\Bigl(\frac lt\Bigr)^9\Bigr).
\]
Since $\E\tau^9\le Ct^9$, it follows that $M_4(t)\le C2^{8i}$. Hence $\beta(t)\le1+C4^i/t\le1+C4^i/t_i=1+C\Ks_i$.

\step{2}{Indices at which the maximum is attained}
Let $r$ be an index with $K_r=\Ks_r$. We claim that $K_r\le C\Ds(t_r)$. Let $s=t_r=4^r/K_r$; then $s\ge2^r$. We may assume that $r$ is large. We apply \eqref{eq:Kmoment} with $i=r-2$, $l=\ceil{\epsilon s}$ and $N=\floor{A's}$, where the constants $\epsilon$ and $A'$ are chosen as follows. By \eqref{eq:fast} and $t_{r-2}\ge s/16$,
\[
 8F_{r-2}(l)\le8\,C_5\,K_r\,(32\epsilon)^8\le\tfrac14K_r
\]
if $\epsilon$ is small. The second term in \eqref{eq:Kmoment} is at most $C4^r/(A's)=CK_r/A'\le\frac14K_r$ if $A'$ is large. For $u\le N$ the geometric weight $\frac1s(1-\frac1s)^{u-1}$ is at least $e^{-2A'}/s$, so that
\[
 \frac1{l^2}\sum_{u=1}^Nm_1(u)\le\frac{e^{2A'}s\,M_1(s)}{\epsilon^2s^2}=C\,D(s).
\]
Together these estimates give $K_r\le\frac12K_r+C\,D(t_r)$, and the claim follows.

\step{3}{Conclusion}
For an arbitrary $i$ either $\Ks_i=1$, or $\Ks_i=K_r=\Ks_r$ for some $r\le i$. In the second case $\Ks_i\le C\Ds(t_r)\le C\Ds(t_i)$, because $\Ds$ is nondecreasing. So
\begin{equation}\label{eq:KDs}
 \Ks_i\le C\Ds(t_i)\qquad(i\ge0).
\end{equation}
Since $t_i\le4^i$, this is the first inequality in \eqref{eq:disp}. The second one follows from \eqref{eq:betaK} and \eqref{eq:KDs}, because $t_{i(t)}\le t$.
\end{proof}
\section{How much of a square can one trajectory occupy?}\label{sec:occ}

We show that a single trajectory rarely occupies a fixed fraction of a square. The idea is simple. If a cycle occupies a large fraction of a square, then there are many pairs of edges $x$, $y$ on it that are close to each other in the plane but far from each other along the cycle. If we cut the cycle at such a pair and reconnect the ends in the other way, we obtain two cycles that are both large. So large pieces tend to come in larger numbers. On the other hand, it is unlikely that there are very many large cycles whose periods lie in a given range, if few edges have a period in this range.

\subsection{Setting and result}

For $n\ge0$ let
\[
 W_n=\{0,\dots,2^n-1\}^2,\qquad \abs{W_n}=4^n .
\]
In this section and the next one we identify a site $x\in W_n$ with the horizontal edge from $x$ to $x+(1,0)$. So $x\in W_n$ also denotes an edge, $\ell(x)$ is its period, and by symmetry $\ell(x)$ has the same law as $\ell(\eo)$.

\para{Marks and open arcs} Let $t\ge2$. We mark every undirected edge of $\Z^2$ independently with probability $1/t$. Expectations with respect to the field and the marks are denoted by $\E_t$, and probabilities by $\P_t$. We cut all trajectories at the marked edges. An \emph{open arc} is the sequence of unmarked edges between two successive marks on a trajectory, together with these two marks, which are called its \emph{end marks}. A finite cycle with exactly one mark gives one open arc whose two end marks coincide. A cycle without marks gives no open arc. Open arcs are not oriented and are counted once. Almost surely an infinite trajectory has infinitely many marks in both directions, and so all its unmarked edges lie on open arcs.

\para{Occupation moments} For a cycle or an open arc $\gamma$ let
\[
 \sigma_n(\gamma)=\frac{\abs{\gamma\cap W_n}}{4^n}
\]
be its \emph{share} of the edges in $W_n$. For $b\ge1$ we define
\begin{equation}\label{eq:CA}
 \Cyc_n(b)=\E\sum_{\gamma:\,\ell(\gamma)\le b}\sigma_n(\gamma)^3,\qquad
 \Arc_n=\Arc_n(t)=\E_t\sum_{\gamma\text{ open arc}}\sigma_n(\gamma)^3 .
\end{equation}
The first sum extends over the finite trajectories of period at most $b$, irrespective of the marks. We use the third power because it fits the counting below: $\sigma^2$ measures the number of pairs $(x,y)$ on $\gamma$, and one further factor $\sigma$ is the share itself.

Both quantities are nonincreasing in $n$. Indeed, $W_{n+1}$ consists of four translates of $W_n$, the share of $\gamma$ in $W_{n+1}$ is the mean of its shares in these four squares, and the cube of a mean is at most the mean of the cubes.

\para{Two scales} Let $i$ be a good index such that $i$ and $K_i$ are large. We compare the squares $W_m$ and $W_n$ with
\[
 m=i-1,\qquad n=m+L,\qquad\kappa=2^L,
\]
where $L$ is a constant. The square $W_n$ is divided into $\kappa^2$ translates of $W_m$, which we call \emph{tiles}. If $x$ and $y$ are different edges in the same tile or in two tiles with a common side, then their distance is at most $2^i$, and we can apply Proposition~\ref{prop:local} to them in the translate $\QQ(x,y)$ of $Q_{1000}$ centred at the left endpoint of $x$. Let $\cUU(x,y)$ be the set of all edges with at least one endpoint in $\QQ(x,y)$. There is a constant $C_6$, not depending on $L$, such that $\cUU(x,y)$ has at most $C_64^m$ elements and meets at most $C_6$ tiles. We fix $L$ so large that
\begin{equation}\label{eq:L}
 \kappa\ge4,\qquad C_6\,4^m\le4^n,\qquad\frac{3C_6}{2\kappa^2}\le\frac1{32\kappa}.
\end{equation}
Finally, let $c_2>0$ be a constant such that the exceptional probability in \eqref{eq:PGood} is at most $Ce^{-c_2K_i}$.

\begin{theorem}[Occupation at two scales]\label{thm:occ}
There are constants $k_0\in\N$, $A_0,C>0$ and $0<\rho_0<1$ such that the following holds for the quantity
\begin{equation}\label{eq:Phi}
 \Phi_n(b)=\sqrt{\Arc_n}+A_0\,\Cyc_n(b)^{1/3}.
\end{equation}
Let $i$ be good, with $i$ and $K_i$ sufficiently large, and let $m=i-1$ and $n=m+L$. Let $1\le a\le b$ and $b+k_04^n\le b'<\infty$, and suppose that $0<\eps\le1$ satisfies
\begin{equation}\label{eq:occhyp}
 \P\bigl(a\le\ell(\eo)\le b'\bigr)\le\eps,\qquad
 \max\Bigl\{\frac a{4^n},\ e^{-c_2K_i},\ \frac{4^n}t,\ e^{-b/(3t)}\Bigr\}\le\eps^3 .
\end{equation}
Then
\begin{equation}\label{eq:occ}
 \Phi_n(b)\le\rho_0\,\Phi_m(b')+C\eps .
\end{equation}
\end{theorem}

The hypotheses say that few edges have a period between $a$ and $b'$; that $a$ is much smaller and $t$ much larger than the number of edges of the square; and that the marks are so dense that long open arcs, with more than $b$ edges, are rare. The conclusion says that $\Phi$ decreases by a fixed factor from scale $m$ to scale $n$, up to an error $C\eps$. The two different powers in \eqref{eq:Phi} reflect the two ways of splitting. If a cycle is split, both cut edges have a period in the given range afterwards. If an open arc is split, this is true for only one of them.

\subsection{The largest shares}

We fix a finite interval of periods. Let $\bar I$ be the fraction of the edges $x\in W_n$ whose period lies in this interval, and let $\xi_1\ge\xi_2\ge\cdots$ be the shares $\sigma_n(\gamma)$ of the cycles with period in this interval, in decreasing order and continued by zeros. So $\bar I=\sum_k\xi_k$.

\begin{lemma}\label{lem:shares}
There is an integer $k_0\ge2$ such that $\E\bar I\le\eps$ implies
\begin{equation}\label{eq:shares}
 \E\bar I^3\le C\bigl(\E\xi_1^3+\eps^3\bigr)\qquad\text{and}\qquad
 \E\xi_{k_0}^3\le\frac{\E\xi_1^3}{h^3}+C_h\,\eps^3\quad\text{for all }h\ge1 .
\end{equation}
\end{lemma}

The first inequality says that the total share is large only if the largest share is large. The second one says that $k_0$ large shares of comparable size are very unlikely.

\begin{proof}
\step{1}{Random flags}
Put a flag on each edge in $W_n$ independently with probability $v$, and let $Y$ be the number of cycles with period in the given interval that carry exactly one flag. (The flags are an auxiliary device and have nothing to do with the marks.) Then $\E Y\le v\,4^n\,\E\bar I\le v\,4^n\eps$. We claim that for a suitable $k_0$
\begin{equation}\label{eq:flags}
 \P(Y\ge k_0)\le C(\E Y)^4 .
\end{equation}
The number $Y$ is a sum of outputs of explorations. For $x\in W_n$ check whether $x$ carries a flag. If so, follow the trajectory from $x$ in a fixed direction until it returns to $x$, meets another flag, or exceeds the largest admissible period; the output is $1$ if it returns after an admissible number of steps without having met another flag. By backward tracing every pairing and every flag is inspected by at most four explorations. Hence \eqref{eq:conc3} applies with the constant $C$ for $k=4$. We may assume $\mu=\E Y<1$ and take $s$ in \eqref{eq:conc3} equal to $C^{-1}\log(1/\mu)$. This gives $\E\mu^{-Y/C}\le e^{1/C}$ and $\P(Y\ge k_0)\le e^{1/C}\mu^{k_0/C}$. Choose $k_0\ge4C$.

\step{2}{Two tail estimates}
We claim that for all $r>0$ and $h\ge1$, with a small constant $\alpha$,
\begin{equation}\label{eq:tails}
 \P(\bar I\ge r,\ \xi_1<\alpha r)\le C\Bigl(\frac\eps r\Bigr)^4,\qquad
 \P(\xi_{k_0}\ge r,\ \xi_1<hr)\le C_h\Bigl(\frac\eps r\Bigr)^4 .
\end{equation}
For the first inequality let $v=(2\alpha r4^n)^{-1}$. If $\alpha r4^n<1$, the event is empty, because every nonzero share is at least $4^{-n}$. Otherwise $v\le\frac12$. Condition on the trajectories, and suppose that the event occurs. A cycle with $g$ edges in $W_n$ carries exactly one flag with probability $gv(1-v)^{g-1}\ge gv(1-gv)\ge gv/2$, since $g<\alpha r4^n$. For different cycles this happens independently. So the conditional expectation of $Y$ is at least $\frac12v4^n\bar I\ge\frac1{4\alpha}$, and its conditional variance is not larger than its conditional expectation. If $\alpha$ is small, Chebyshev's inequality shows that $Y\ge k_0$ with conditional probability at least $\frac12$. By \eqref{eq:flags} the probability of the event is at most $2C(v4^n\eps)^4=C'(\eps/r)^4$.

For the second inequality let $v=(2hr4^n)^{-1}$. On the event, each of the $k_0$ largest cycles carries exactly one flag with conditional probability at least $\frac1{4h}$. So $Y\ge k_0$ with conditional probability at least $(4h)^{-k_0}$, and we conclude as before.

\step{3}{Integration}
We multiply the estimates \eqref{eq:tails} by $3r^2$ and integrate over $r$, using the trivial bound $1$ for $r\le\eps$. For the first one this gives
\[
 \E\bar I^3=\int_0^\infty3r^2\,\P(\bar I\ge r)\,\rmd r\le\eps^3+3C\eps^3+\int_0^\infty3r^2\,\P(\xi_1\ge\alpha r)\,\rmd r=(1+3C)\eps^3+\alpha^{-3}\E\xi_1^3 .
\]
The second one is treated in the same way.
\end{proof}

\subsection{Where to cut}

Let $\gamma$ be a cycle or an open arc with $g=\abs{\gamma\cap W_n}>0$. We call $\gamma$ \emph{balanced} if every tile contains at least $g/(2\kappa^2)$ and at most $3g/(2\kappa^2)$ edges of $\gamma$. A trajectory that is not balanced loses share when we pass from the small to the large square, as the next lemma shows. So we have to work only with balanced ones.

\begin{lemma}[Unbalanced trajectories]\label{lem:defect}
Let $\sigma_B(\gamma)$ be the share of $\gamma$ in the tile $B$. Then
\[
 \frac1{\kappa^2}\sum_B\sigma_B(\gamma)^3-\sigma_n(\gamma)^3\ge0,
\]
and if $\gamma$ is not balanced, the left side is at least $\sigma_n(\gamma)^3/(2\kappa^2)$. Consequently
\begin{equation}\label{eq:defect}
 \E\sum_{\substack{\ell(\gamma)\le b\\ \gamma\text{ not balanced}}}\sigma_n(\gamma)^3\le2\kappa^2\bigl(\Cyc_m(b)-\Cyc_n(b)\bigr),\qquad
 \E_t\sum_{\substack{\gamma\text{ open arc}\\ \text{not balanced}}}\sigma_n(\gamma)^3\le2\kappa^2\bigl(\Arc_m-\Arc_n\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Write $u=\sigma_n(\gamma)$ and $u_B=\sigma_B(\gamma)$. The mean of the $u_B$ is $u$. Since $u_B^3-u^3-3u^2(u_B-u)=(u_B-u)^2(u_B+2u)$, the left side equals $\kappa^{-2}\sum_B(u_B-u)^2(u_B+2u)\ge0$. If $\gamma$ is not balanced, then $\abs{u_B-u}>u/2$ for some $B$, and this tile alone contributes at least $\kappa^{-2}\frac{u^2}4\cdot2u$. By translation invariance the expectation of the sum of $\sigma_B(\gamma)^3$ over $\gamma$ is the same for all tiles, namely $\Cyc_m(b)$ or $\Arc_m$. This gives \eqref{eq:defect}.
\end{proof}

\begin{lemma}[Many good pairs of cuts]\label{lem:pairs}
Let $\gamma$ be balanced, with $g=\abs{\gamma\cap W_n}$, and list the edges of $\gamma\cap W_n$ in some order. For $x$ before $y$ let $\gamma[x,y)$ be the part of the list from $x$ up to, but not including, $y$. There are at least $c\,g^2$ pairs $(x,y)$, with $x$ before $y$, such that $x$ and $y$ lie in the same tile or in tiles with a common side, and such that both $\gamma[x,y)$ and its complement in the list contain at least $g/(32\kappa)$ edges that do not belong to $\cUU(x,y)$.
\end{lemma}

\begin{proof}
We number the list by $0,\dots,g-1$ and use the cyclic distance between these numbers. Two edges are called \emph{far apart} if their cyclic distance is at least $g/(16\kappa)$.

\emph{Many pairs are far apart.} Suppose that there were fewer than $g^2/(64\kappa^4)$ ordered pairs of edges that are far apart and lie in the same tile or in tiles with a common side. We discard every edge that has at least $g/(8\kappa^2)$ partners of this kind. These are fewer than $g/(8\kappa^2)$ edges. Each tile contains at least $g/(2\kappa^2)$ edges of $\gamma$, so an edge survives in every tile.

Let $x$ and $y$ be two surviving edges in the same tile or in tiles with a common side. In the tile of $x$, fewer than $2g/(8\kappa^2)$ edges are far from $x$ or far from $y$, and this is less than the number of edges of $\gamma$ in the tile. So some edge $z$ of this tile is not far from $x$ and not far from $y$. Hence the cyclic distance between $x$ and $y$ is less than $g/(8\kappa)$. Any two tiles are connected by a path of at most $2(\kappa-1)$ steps between tiles with a common side. So any two surviving edges have cyclic distance less than $g/4$. But then there are at most $g/2+1$ surviving edges, whereas more than $g-g/(8\kappa^2)$ edges survive. Since $g\ge\kappa^2\ge16$, this is a contradiction.

\emph{Conclusion.} So at least $g^2/(128\kappa^4)$ pairs, with $x$ before $y$, are far apart and lie in the same tile or in tiles with a common side. For each of them $\gamma[x,y)$ and its complement contain at least $g/(16\kappa)$ edges. The set $\cUU(x,y)$ meets at most $C_6$ tiles and, since $\gamma$ is balanced, contains at most $3C_6g/(2\kappa^2)\le g/(32\kappa)$ edges of the list, by \eqref{eq:L}. So at least $g/(32\kappa)$ edges remain in each of the two parts.
\end{proof}

\subsection{Splitting cycles}

We prove the first half of Theorem~\ref{thm:occ}, which concerns closed cycles only.

\begin{proposition}\label{prop:cycles}
There is a constant $0<\zeta<1$ such that under the hypotheses of Theorem~\ref{thm:occ}
\begin{equation}\label{eq:cycles}
 \Cyc_n(b)\le\zeta\,\Cyc_m(b')+\eps^3 .
\end{equation}
\end{proposition}

For $x\in W_n$ let $I_x=\one_{\{a\le\ell(x)\le b'\}}$ and $\bar I=4^{-n}\sum_{x\in W_n}I_x$. By \eqref{eq:occhyp} we have $\E\bar I\le\eps$. For $k\ge1$ and $s\ge1$ let $\xi_k(s)$ be the $k$-th largest share $\sigma_n(\gamma)$ among all cycles of period at most $s$.

\begin{lemma}[From $k$ large cycles to $k+1$]\label{lem:split}
For $1\le k<k_0$ and $b\le s\le b'-4^n$
\begin{equation}\label{eq:split}
 \E\,\xi_k(s)^3\le C\Bigl(\Cyc_m(s)-\Cyc_n(s)+\eps^3+\E\bigl[\bar I^2\,\xi_{k+1}(s+4^n)\bigr]\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
Let $\gamma_1,\dots,\gamma_k$ be the $k$ cycles of period at most $s$ with the largest shares, where ties are broken by a fixed rule. If one of them is not balanced, then by \eqref{eq:defect} this case contributes at most $2\kappa^2(\Cyc_m(s)-\Cyc_n(s))$ to the left side, because $\xi_k(s)$ is the smallest of the $k$ shares.

Now suppose that all of them are balanced. List the edges of $\gamma_k\cap W_n$ in the order in which they are traversed from a fixed starting edge in a fixed direction. Let $\mathcal G_{xy}$ be the event that this case occurs and that $(x,y)$ is one of the pairs of Lemma~\ref{lem:pairs} for $\gamma_k$. Since there are at least $c\,(4^n\xi_k(s))^2$ such pairs, in this case
\begin{equation}\label{eq:paircount}
 \xi_k(s)^3\le\frac C{16^n}\sum_{x,y\in W_n}\xi_k(s)\,\one_{\mathcal G_{xy}} .
\end{equation}
If $\xi_k(s)\le32\kappa a4^{-n}$, then $\xi_k(s)\le32\kappa\eps^3$ by \eqref{eq:occhyp}, and the contribution of this case to the left side of \eqref{eq:split} is at most $C\eps^3$. So we assume $\xi_k(s)>32\kappa a4^{-n}$.

\emph{The exchange.} Fix $x$ and $y$. We cut these two edges. The cycle $\gamma_k$ splits into the part from $x$ to $y$ and the part from $y$ to $x$. Each of them contains edges outside $\cUU(x,y)$. Therefore each of the four tips is connected with a port on the boundary curve of $\QQ(x,y)$. We apply Proposition~\ref{prop:local} with the two tips through which $\gamma_k$ leaves $x$ and $y$. If the modification is successful, then by Lemma~\ref{lem:exterior}(b) the exterior edges of the two parts lie on two different cycles, one through $x$ and one through $y$.

\emph{The new cycles are large, and the old ones survive.} By Lemma~\ref{lem:pairs} each of the two new cycles contains at least $4^n\xi_k(s)/(32\kappa)>a$ edges of $W_n$ outside $\cUU(x,y)$. So both have a period of at least $a$. Their periods are at most $s+\abs{\cUU(x,y)}\le s+4^n\le b'$. The cycles $\gamma_1,\dots,\gamma_{k-1}$ keep their exterior edges and remain different from each other and from the two new cycles. Each of them loses at most a fraction $3C_6/(2\kappa^2)\le\frac12$ of its share, and its period is at most $s+4^n$ afterwards. Hence the modified field satisfies
\[
 I_x=I_y=1\qquad\text{and}\qquad\xi_{k+1}(s+4^n)\ge\frac{\xi_k(s)}{32\kappa},
\]
where $\xi_k(s)$ on the right side is the value in the original field.

\emph{The cost.} The modification fails with probability at most $Ce^{-c_2K_i}\le C\eps^3$. The tips are chosen depending on the field; we sum over the four possibilities. Since the law of the modified field has a bounded density,
\[
 \E\bigl[\xi_k(s)\one_{\mathcal G_{xy}}\bigr]\le C\Bigl(\eps^3+\E\bigl[I_xI_y\,\xi_{k+1}(s+4^n)\bigr]\Bigr).
\]
We insert this into \eqref{eq:paircount} and note that $16^{-n}\sum_{x,y}I_xI_y=\bar I^2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:cycles}]
Suppose that there is no such $\zeta$. Then there is a sequence of parameters $(i,a,b,b',\eps,t)$ that satisfy the hypotheses and
\[
 \Cyc_n(b)>\zeta\,\Cyc_m(b')+\eps^3\qquad\text{with }\zeta\to1 .
\]
Let $H=\Cyc_m(b')$. We write $o(H)$ for a quantity whose quotient by $H$ tends to $0$ along the sequence. By monotonicity $\Cyc_n(b)\le\Cyc_m(b)\le H$. Therefore $H>0$ and
\[
 \eps^3=o(H),\qquad H-\Cyc_n(b)=o(H),\qquad\Cyc_m(s)-\Cyc_n(s)=o(H)\quad(b\le s\le b').
\]
We show that $\Cyc_n(b)=o(H)$, which is a contradiction.

\step{1}{There are no $k_0$ large cycles}
Apply Lemma~\ref{lem:shares} to the interval $[a,b']$. The largest share $\xi_1$ in this interval satisfies $\E\xi_1^3\le\Cyc_n(b')\le H$. So $\E\bar I^3\le C(H+\eps^3)\le CH$. For fixed $h$ we have $\E\xi_{k_0}^3\le h^{-3}H+C_h\eps^3$; dividing by $H$ and letting first $\eps^3/H\to0$ and then $h\to\infty$ we see that $\E\xi_{k_0}^3=o(H)$. Here only cycles with a period in $[a,b']$ are considered. Cycles with a period smaller than $a$ have shares of at most $a4^{-n}\le\eps^3$, and so $\E\xi_{k_0}(b')^3\le\E\xi_{k_0}^3+\eps^9=o(H)$ as well.

\step{2}{From $k_0$ down to $1$}
By H\"older's inequality and Step~1, $\E[\bar I^2Z]\le(\E\bar I^3)^{2/3}(\E Z^3)^{1/3}=o(H)$ for every $Z\ge0$ with $\E Z^3=o(H)$. We use \eqref{eq:split} for $k=k_0-1,k_0-2,\dots,1$ with $s=b+(k-1)4^n$. In each step the right side is $o(H)$, so that $\E\xi_k(b+(k-1)4^n)^3=o(H)$. For $k=1$ we get $\E\xi_1(b)^3=o(H)$.

\step{3}{Conclusion}
Apply the first inequality of Lemma~\ref{lem:shares} to the interval $[a,b]$. The total share $\bar I'$ of the cycles with a period in $[a,b]$ satisfies $\E\bar I'^3\le C(\E\xi_1(b)^3+\eps^3)=o(H)$. These cycles contribute at most $\E\bar I'^3$ to $\Cyc_n(b)$. The cycles with a period smaller than $a$ contribute at most $(a4^{-n})^2\le\eps^6=o(H)$, because their shares are at most $a4^{-n}$ and add up to at most $1$. So $\Cyc_n(b)=o(H)$.
\end{proof}

\subsection{Splitting open arcs}

\begin{proof}[Proof of Theorem~\ref{thm:occ}]
Let $H=\Cyc_m(b')$ and let $I_x$ and $\bar I$ be as above. The largest share of a cycle with period in $[a,b']$ has third moment at most $\Cyc_n(b')\le H$. So Lemma~\ref{lem:shares} gives
\begin{equation}\label{eq:Ibar}
 (\E\bar I^2)^{1/2}\le(\E\bar I^3)^{1/3}\le C(\eps+H^{1/3}).
\end{equation}
For $x\in W_n$ let $\sigma_x$ be the share of the open arc that contains $x$, and $\sigma_x=0$ if $x$ does not lie on an open arc or is marked. Then
\begin{equation}\label{eq:A2}
 S:=\frac1{4^n}\sum_{x\in W_n}\sigma_x=\sum_\gamma\sigma_n(\gamma)^2,\qquad\E_tS^2\le\Arc_n ,
\end{equation}
where $\gamma$ runs through the open arcs; the inequality follows from the Cauchy--Schwarz inequality and $\sum_\gamma\sigma_n(\gamma)\le1$.

\step{1}{Reduction to pairs}
Orient every open arc by a fixed rule and list its edges in $W_n$ in this order. Let $\mathcal G_{xy}$ now be the event that $x$ and $y$ lie on a balanced open arc and that $(x,y)$ is one of the pairs of Lemma~\ref{lem:pairs} for this arc. As in the proof of Lemma~\ref{lem:split} we get from Lemmas~\ref{lem:defect} and~\ref{lem:pairs}
\begin{equation}\label{eq:arcpairs}
 \Arc_n\le C\Bigl(\Arc_m-\Arc_n+\frac1{16^n}\sum_{x,y\in W_n}\E_t\bigl[\sigma_x\one_{\mathcal G_{xy}}\bigr]\Bigr).
\end{equation}

\step{2}{Exceptional cases}
Fix $x$ and $y$. In each of the following three cases the contribution to $\E_t[\sigma_x\one_{\mathcal G_{xy}}]$ is at most $C\eps^3$.
\begin{itemize}
\item There is a mark in $\cUU(x,y)$. This has probability at most $4^n/t\le\eps^3$.
\item The open arc that contains $x$ has more than $b$ edges. Then in at least one of the two directions from $x$ there are at least $b/2$ successive unmarked edges, counting $x$. Given the trajectories, this has probability at most $2(1-\frac1t)^{b/2}\le2e^{-b/(2t)}\le2\eps^3$.
\item We have $\sigma_x\le32\kappa a4^{-n}\le32\kappa\eps^3$.
\end{itemize}

\step{3}{The exchange}
In the remaining cases let $\gamma$ be the open arc that contains $x$ and $y$, with end marks $q_1$ and $q_2$, and suppose that it is traversed in the order $q_1,x,y,q_2$. We cut $x$ and $y$. The part between $x$ and $y$ contains edges outside $\cUU(x,y)$. The parts between $q_1$ and $x$ and between $y$ and $q_2$ lead to the marked edges $q_1$ and $q_2$, which do not belong to $\cUU(x,y)$. So all four tips are connected with ports on the boundary curve of $\QQ(x,y)$. We apply Proposition~\ref{prop:local} with the tips through which $\gamma$ leaves $x$ and $y$; the marks are not changed. If the modification is successful, Lemma~\ref{lem:exterior}(b), applied to the piece of the trajectory between the cuts at $q_1$ and $q_2$, describes the result:
\begin{itemize}
\item The exterior edges of $\gamma$ before $x$ and after $y$ lie on an open arc that contains $x$. By Lemma~\ref{lem:pairs} its share is at least $\sigma_x/(32\kappa)$.
\item The exterior edges of $\gamma$ between $x$ and $y$ lie on a cycle that contains $y$ and carries no mark. It has at least $4^n\sigma_x/(32\kappa)>a$ and at most $b+4^n\le b'$ edges. So $I_y=1$.
\end{itemize}
This is also true if $q_1=q_2$, since the two ends of the cut at this mark are treated separately. The failure probability is at most $C\eps^3$, and so
\[
 \E_t\bigl[\sigma_x\one_{\mathcal G_{xy}}\bigr]\le C\bigl(\eps^3+\E_t[\sigma_xI_y]\bigr).
\]

\step{4}{Conclusion}
We insert this into \eqref{eq:arcpairs}. Since $16^{-n}\sum_{x,y}\sigma_xI_y=S\bar I$, we get from \eqref{eq:A2} and \eqref{eq:Ibar}
\[
 \Arc_n\le C'\Bigl(\Arc_m-\Arc_n+\eps^3+\sqrt{\Arc_n}\,(\eps+H^{1/3})\Bigr).
\]
The last product, including the factor $C'$, is at most $\frac12\Arc_n+C(\eps+H^{1/3})^2$. We solve for $\Arc_n$ and obtain, with $\zeta_1=C'/(C'+\frac12)<1$,
\begin{equation}\label{eq:arcs}
 \Arc_n\le\zeta_1\Arc_m+C(\eps+H^{1/3})^2,\qquad\text{hence}\qquad\sqrt{\Arc_n}\le\sqrt{\zeta_1}\sqrt{\Arc_m}+C''(\eps+H^{1/3}).
\end{equation}
By Proposition~\ref{prop:cycles} also $\Cyc_n(b)^{1/3}\le\zeta^{1/3}H^{1/3}+\eps$. Choose $\rho_0<1$ larger than $\sqrt{\zeta_1}$ and $\zeta^{1/3}$, and then $A_0$ so large that $C''+A_0\zeta^{1/3}\le A_0\rho_0$. We add $A_0$ times the second estimate to the first one:
\[
 \Phi_n(b)\le\sqrt{\zeta_1}\sqrt{\Arc_m}+(C''+A_0\zeta^{1/3})H^{1/3}+(C''+A_0)\eps\le\rho_0\,\Phi_m(b')+C\eps .\qedhere
\]
\end{proof}
\section{The derivative of the stopped second moment}\label{sec:derivative}

We keep the marks of density $1/t$, $t\ge2$, and the identification of $x\in W_n$ with a horizontal edge. In this section edges are represented by their midpoints in $\R^2$, distances between edges are measured in the Euclidean norm, and
\begin{equation}\label{eq:qH}
 q=1-\frac1t,\qquad H_t=t\,\beta(t)=t+M_4(t)^{1/4}.
\end{equation}
So $H_t$ has the dimension of a squared distance. We call an unmarked edge \emph{active} if it lies on an open arc. For an active edge $x$ let $a_x$ and $b_x$ be the two end marks of its open arc, in any order. If $x$ is not active we put $a_x=b_x=x$. Let $z_x$ be the indicator of the event that $x$ is active, and $\rho=\E_tz_x$. An unmarked edge on an infinite trajectory is almost surely active, hence
\begin{equation}\label{eq:rho}
 \rho\ge q\,\theta\ge\theta/2 .
\end{equation}

\begin{proposition}\label{prop:derivative}
The function $D$ is differentiable on $(1,\infty)$, and for $t\ge2$
\begin{equation}\label{eq:trivialD}
 \abs{t\,D'(t)}\le C\beta(t).
\end{equation}
Moreover, if $i$ is a good index such that $i$ and $K_i$ are sufficiently large and $2^i\le\sqrt t$, and if $0\le n\le i$, then
\begin{equation}\label{eq:derivative}
 \abs{t\,D'(t)}\le C\beta(t)\Bigl(\sqrt{\Arc_n(t)}+\frac{2^i}{\sqrt t}+e^{-cK_i}\Bigr),
\end{equation}
where $\Arc_n(t)$ is the moment defined in \eqref{eq:CA}.
\end{proposition}

\para{Plan of the proof} In Section~\ref{sec:identity} we show that $D'(t)$ is a multiple of
\begin{equation}\label{eq:defsigma}
 \sigma=\E_t\bigl[(a_x-x)\cdot(b_x-x)\bigr].
\end{equation}
This gives \eqref{eq:trivialD}. In order to show that $\sigma$ is small, we consider the energy
\[
 \tfrac12\sum_{\text{marks}}\bigl(\text{squared distances to the two neighbouring marks}\bigr).
\]
We cut two edges $x,y\in W_n$ and reconnect them in one of the two other ways, chosen at random. The mean change of the energy is an explicit quantity $2\Delta_{xy}$ (Section~\ref{sec:energy}). Since the reconnection can be realized by a local change with a bounded density, its expectation is small compared with $H_t$ (Section~\ref{sec:smallchange}). Finally we average over $x,y\in W_n$ and find that $\Delta_{xy}$ is $\rho\sigma$ on average, up to errors that are controlled by $\Arc_n$ (Section~\ref{sec:average}).

\subsection{An identity for the derivative}\label{sec:identity}

\begin{lemma}\label{lem:identity}
For $k\in\{1,2,4\}$
\begin{equation}\label{eq:momentsab}
 \tfrac12\,\E_t\bigl[\abs{a_x-x}^{2k}+\abs{b_x-x}^{2k}\bigr]=q\,M_k(t),
\end{equation}
and
\begin{equation}\label{eq:sigmaD}
 \sigma=-\tfrac12\,q\,t^2D'(t).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Proof of \eqref{eq:momentsab}.} Follow the trajectory from $x$ in a fixed direction. The first mark is met after exactly $l$ steps, before a return to $x$, if $\ell(x)>l$, if $x$ and the next $l-1$ edges are unmarked and if the $l$-th edge is marked. Given the field, this has probability $q^l/t$. So
\[
 \E_t\abs{a-x}^{2k}=\sum_{l\ge1}\frac{q^l}t\,m_k(l)=q\,M_k(t),
\]
where $a$ is the mark found in this direction, and $a=x$ if there is none. The two directions give the two end marks.

\emph{Proof of \eqref{eq:sigmaD}.} Let $G(q)=\sum_{l\ge1}q^{l-1}m_1(l)$. By \eqref{eq:moments} and \eqref{eq:Dbeta}, $M_1(t)=G(q)/t$ and $D(t)=G(q)/t^2$ with $q=1-1/t$. Since $m_1(l)\le l^2$, the series can be differentiated term by term, and
\begin{equation}\label{eq:Dprime}
 D'(t)=-\frac{2G(q)}{t^3}+\frac{G'(q)}{t^4}=-\frac{2M_1(t)}{t^2}+\frac{G'(q)}{t^4}.
\end{equation}
Now we compute $\E_t\abs{a_x-b_x}^2$. Only the case of two different end marks contributes. Fix a direction, and suppose that the distance along the trajectory from the last mark before $x$ to the next mark after $x$ is $l$, and that the first of these marks is $j$ steps before $x$, where $1\le j\le l-1$. We shift the initial edge back by $j$ steps, to the first mark. By Lemma~\ref{lem:stationary}(b), the resulting probability is that of the following event for a ray with uniform initial direction: $e_0$ and $e_l$ are marked, $e_1,\dots,e_{l-1}$ are unmarked, and $\ell(e_0)>l$. Hence
\[
 \E_t\abs{a_x-b_x}^2=\sum_{l\ge2}(l-1)\,\frac{q^{l-1}}{t^2}\,m_1(l)=\frac q{t^2}\,G'(q).
\]
From $\abs{a_x-b_x}^2=\abs{a_x-x}^2+\abs{b_x-x}^2-2(a_x-x)\cdot(b_x-x)$ and \eqref{eq:momentsab} we get
\[
 \sigma=q\,M_1(t)-\frac q{2t^2}\,G'(q),
\]
and by \eqref{eq:Dprime} this is $-\frac12qt^2D'(t)$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:trivialD}]
By \eqref{eq:momentsab} and the Cauchy--Schwarz inequality $\abs\sigma\le qM_1(t)\le qM_4(t)^{1/4}\le qt\beta(t)$. Now use \eqref{eq:sigmaD}.
\end{proof}

\subsection{The change of the energy under a reconnection}\label{sec:energy}

For $x\in W_n$ put
\begin{equation}\label{eq:JG}
 J_x=z_x\,a_x\cdot b_x,\qquad G_x=z_x\,\frac{a_x+b_x}2 .
\end{equation}
So $G_x$ is the midpoint of the two end marks. For $x,y\in W_n$ we define
\begin{equation}\label{eq:Delta}
 \Delta_{xy}=z_yJ_x+z_xJ_y-2\,G_x\cdot G_y+\tfrac12\,\one\{x,y\text{ on the same open arc}\}\,\abs{a_x-b_x}^2 .
\end{equation}

\begin{lemma}\label{lem:energy}
Let $x\ne y$ be unmarked edges. Cut both of them and reconnect the four ends in one of the two other ways, each with probability $\frac12$ (see Figure~\ref{fig:virtual}). Then the conditional expectation of the change of
\begin{equation}\label{eq:sumarcs}
 \sum_{\gamma\text{ open arc}}\abs{\text{difference of the two end marks of }\gamma}^2
\end{equation}
is $2\Delta_{xy}$. Moreover $\Delta_{xx}=0$.
\end{lemma}

\begin{figure}[ht]
\centering\figVirtual
\caption{Two different open arcs, cut at $x$ and $y$, and the two ways to reconnect them; see Figure~\ref{fig:reconnect} for an overview.}\label{fig:virtual}
\end{figure}

\begin{proof}
At most the open arcs that contain $x$ and $y$ change.

\emph{Different open arcs.} After the reconnection the pairs of end marks are $\{a_x,a_y\},\{b_x,b_y\}$ or $\{a_x,b_y\},\{b_x,a_y\}$. So the expected change is
\begin{multline*}
 \tfrac12\bigl(\abs{a_x-a_y}^2+\abs{b_x-b_y}^2+\abs{a_x-b_y}^2+\abs{b_x-a_y}^2\bigr)-\abs{a_x-b_x}^2-\abs{a_y-b_y}^2\\
 =2a_x\cdot b_x+2a_y\cdot b_y-(a_x+b_x)\cdot(a_y+b_y)=2\bigl(J_x+J_y-2\,G_x\cdot G_y\bigr)=2\Delta_{xy}.
\end{multline*}

\emph{The same open arc.} One of the two reconnections cuts out a closed cycle without marks, the other one reverses the part between $x$ and $y$. In both cases the two end marks remain connected, and the change is $0$. On the other hand, with $a=a_x$ and $b=b_x$,
\[
 J_x+J_y-2\,G_x\cdot G_y=2a\cdot b-\tfrac12\abs{a+b}^2=-\tfrac12\abs{a-b}^2,
\]
so $\Delta_{xy}=0$ as well. This is the reason for the last term in \eqref{eq:Delta}. (The distinction between splitting a loop and rearranging it also occurs in random wire models, see Benassi and Ueltschi \cite[Section~4.2]{BenassiUeltschi}.) The same computation gives $\Delta_{xx}=0$ if $x$ is active.

\emph{An edge that is not active.} An unmarked edge that is not active lies on a cycle without marks. A reconnection with such an edge does not change the connections between marks. By definition $\Delta_{xy}=0$ in this case.
\end{proof}

\subsection{The expected change is small}\label{sec:smallchange}

\begin{lemma}\label{lem:smallchange}
Let $i$ and $n$ be as in the second part of Proposition~\ref{prop:derivative}. For all $x,y\in W_n$
\begin{equation}\label{eq:smallchange}
 \abs{\E_t\Delta_{xy}}\le C\,H_t\,\Bigl(\frac{2^i}{\sqrt t}+e^{-cK_i}\Bigr).
\end{equation}
\end{lemma}

If we only knew that the reconnection can be realized with a bounded density, we would get a bound of order $H_t$. The additional factor $2^i/\sqrt t$ comes from the following observation. The density is a local function of the field, whereas the energy is an extensive quantity with fluctuations of the order of the square root of the volume. We may therefore average the density over many translates, and only its small fluctuations are seen by the energy.

\begin{proof}
For $x=y$ there is nothing to prove. Let $x\ne y$, $w=2^i$ and $\QQ=Q_{1000}$, centred at the origin. Since $n\le i$, both edges have their endpoints in $Q_{10}$.

\step{1}{The modification}
Let $\mathcal E$ be the event that $\Good$ occurs and that no internal edge of $\QQ$ is marked. On $\mathcal E$ we apply the modification of Proposition~\ref{prop:local} with a fixed tip of $x$ and with a tip of $y$ that is chosen at random. Outside $\mathcal E$ we do nothing. The marks are never changed. Let $\omega'$ be the resulting field. We have
\begin{equation}\label{eq:Efail}
 \P_t(\mathcal E^c)\le Ce^{-cK_i}+Cw^2/t .
\end{equation}
The law of $(\omega',\text{marks})$ has a density $1+g$ with respect to the law of $(\omega,\text{marks})$, where $\abs g\le C$, $\E_tg=0$, and $g$ depends only on the pairings and marks in $\QQ$.

\step{2}{The energy in a finite window}
For a marked edge $e$ let $\mathrm{nx}_\pm(e)$ be the next marked edges on its trajectory in the two directions; if $e$ is the only mark on a finite cycle, both are equal to $e$. For a finite set $U$ of edges let
\begin{equation}\label{eq:EU}
 \En(U)=\frac12\sum_{e\in U,\ e\text{ marked}}\bigl(\abs{\mathrm{nx}_+(e)-e}^2+\abs{\mathrm{nx}_-(e)-e}^2\bigr).
\end{equation}
If $U$ contained all edges, this would be the sum \eqref{eq:sumarcs}, because every open arc is seen from both of its ends. We claim that
\begin{equation}\label{eq:VarE}
 \Var_t\En(U)\le C\,\abs U\,\frac{M_2(t)}t .
\end{equation}
Each term in \eqref{eq:EU} can be computed by an exploration: check whether $e$ is marked, and if so follow the trajectory in the given direction to the next mark. By backward tracing every pairing and every mark is inspected by at most four of these explorations. So \eqref{eq:conc2} bounds the variance by a constant times the sum of the second moments of the terms. For one term the second moment is
\[
 \frac14\sum_{l\ge1}\frac{q^{l-1}}{t^2}\,m_2(l)=\frac{M_2(t)}{4t},
\]
since $e$ and the $l$-th edge after it have to be marked and the $l-1$ edges in between unmarked. Theorem~\ref{thm:conc} is stated for finite products. We apply it to explorations that are stopped after a fixed number of steps, with output $0$ if no mark has been found, and pass to the limit in $L^2$.

\step{3}{Averaging over translates}
For $N\ge1$ let $U_N$ be the set of all edges whose left or lower endpoint is in $\Lambda_{2N}$, and let
\[
 Y_N=\frac1{\abs{\Lambda_N}}\sum_{v\in\Lambda_N}\bigl(\En'(U_N-v)-\En(U_N-v)\bigr),
\]
where $\En'$ is the energy computed in $\omega'$ and $U_N-v$ is the translated set. By the definition of $g$ and by translation invariance
\[
 \E_tY_N=\frac1{\abs{\Lambda_N}}\sum_{v\in\Lambda_N}\E_t\bigl[\En(U_N-v)\,g\bigr]=\E_t\bigl[\En(U_N)\,\bar g_N\bigr],
\]
where $\bar g_N$ is the mean of the $\abs{\Lambda_N}$ translates of $g$ by the vectors in $\Lambda_N$. Two translates of $g$ are independent unless the corresponding translates of $\QQ$ have a common edge, and each translate has at most $Cw^2$ such partners. Hence $\E_t\bar g_N^2\le Cw^2/\abs{\Lambda_N}$. Since $\E_t\bar g_N=0$, we may replace $\En(U_N)$ by its deviation from its expectation. The Cauchy--Schwarz inequality, \eqref{eq:VarE} and $M_2(t)\le M_4(t)^{1/2}\le H_t^2$ give
\begin{equation}\label{eq:EYN}
 \abs{\E_tY_N}\le\Bigl(C\abs{U_N}\frac{H_t^2}t\Bigr)^{1/2}\Bigl(\frac{Cw^2}{\abs{\Lambda_N}}\Bigr)^{1/2}\le C\,H_t\,\frac w{\sqrt t}.
\end{equation}

\step{4}{The limit $N\to\infty$}
On $\mathcal E$ all marked edges are exterior edges of $\QQ$. We cut the plane at all marked edges and apply Lemma~\ref{lem:exterior}(a). It says that in $\omega'$ the marks are connected with each other in the same way as in the virtual reconnection of $\omega$. In the virtual reconnection only the open arcs that contain $x$ or $y$ change. Almost surely all their end marks belong to $U_N-v$ for all $v\in\Lambda_N$ if $N$ is large. So $Y_N$ converges to the change of the sum \eqref{eq:sumarcs}. Since the tip of $y$ was chosen at random, both reconnections have probability $\frac12$, and by Lemma~\ref{lem:energy} the conditional expectation of the limit is $2\one_{\mathcal E}\Delta_{xy}$. Moreover $\abs{Y_N}$ is at most a constant times $\abs{a_x}^2+\abs{b_x}^2+\abs{a_y}^2+\abs{b_y}^2$ for every $N$, and this is integrable by \eqref{eq:momentsab}. By dominated convergence $\E_tY_N\to2\,\E_t[\one_{\mathcal E}\Delta_{xy}]$, and \eqref{eq:EYN} gives
\[
 \bigl|\E_t[\one_{\mathcal E}\Delta_{xy}]\bigr|\le C\,H_t\,\frac w{\sqrt t}.
\]

\step{5}{The exceptional event}
Edges in $W_n$ satisfy $\abs x^2\le2\cdot4^n\le2t$. So \eqref{eq:momentsab} and $M_2\le H_t^2$ give $\E_t(\abs{a_x}^4+\abs{b_x}^4)\le CH_t^2$ for $x\in W_n$, and hence $\E_t\Delta_{xy}^2\le CH_t^2$. By the Cauchy--Schwarz inequality and \eqref{eq:Efail}
\[
 \bigl|\E_t[\one_{\mathcal E^c}\Delta_{xy}]\bigr|\le CH_t\Bigl(e^{-cK_i}+\frac{w^2}t\Bigr)^{1/2}\le CH_t\Bigl(e^{-cK_i/2}+\frac w{\sqrt t}\Bigr).
\]
The two estimates together prove \eqref{eq:smallchange}.
\end{proof}

\subsection{Averaging over the square}\label{sec:average}

\begin{proof}[Proof of \eqref{eq:derivative}]
A bar denotes the average over $x\in W_n$, or over $(x,y)\in W_n\times W_n$. For an open arc $\gamma$ with end marks $a_\gamma$ and $b_\gamma$ let
\[
 \sigma_\gamma=\sigma_n(\gamma),\qquad J_\gamma=a_\gamma\cdot b_\gamma,\qquad G_\gamma=\tfrac12(a_\gamma+b_\gamma).
\]
Then $\bar z=\sum_\gamma\sigma_\gamma$, $\bar J=\sum_\gamma\sigma_\gamma J_\gamma$ and $\bar G=\sum_\gamma\sigma_\gamma G_\gamma$, and from \eqref{eq:Delta}
\begin{equation}\label{eq:barDelta}
 \tfrac12\bar\Delta=\bar z\,\bar J-\abs{\bar G}^2+\tfrac14\sum_\gamma\sigma_\gamma^2\,\abs{a_\gamma-b_\gamma}^2 .
\end{equation}

\step{1}{Two inequalities for sums over open arcs}
As in Step~5 of the last proof, \eqref{eq:momentsab} and $M_k\le M_4^{k/4}\le H_t^k$ give
\begin{equation}\label{eq:arcmoments}
 \E_t\sum_\gamma\sigma_\gamma\bigl(\abs{a_\gamma}^{2k}+\abs{b_\gamma}^{2k}\bigr)\le CH_t^k\qquad(k=1,2,4),
\end{equation}
because the sum is the average of $z_x(\abs{a_x}^{2k}+\abs{b_x}^{2k})$ over $x\in W_n$. If $c_\gamma$ is $1$, $J_\gamma$ or a coordinate of $G_\gamma$, then
\begin{equation}\label{eq:Varc}
 \Var_t\Bigl(\sum_\gamma\sigma_\gamma c_\gamma\Bigr)\le C\,\E_t\sum_\gamma\sigma_\gamma^2c_\gamma^2 .
\end{equation}
To see this, let each of the two end marks of $\gamma$ start an exploration that follows $\gamma$ to the other end mark and has the output $\frac12\sigma_\gamma c_\gamma$. As before, every pairing and every mark is inspected by at most four explorations, and \eqref{eq:conc2} applies. Finitely many explorations with a bounded number of steps suffice for an approximation in $L^2$, because $\sum_\gamma\sigma_\gamma\abs{c_\gamma}$ is square integrable by \eqref{eq:arcmoments} and $\sum_\gamma\sigma_\gamma\le1$.

\step{2}{Errors in terms of $\Arc_n$}
Write $\Arc_n=\Arc_n(t)$. For every $c_\gamma$ the Cauchy--Schwarz inequality gives
\begin{equation}\label{eq:CS}
 \E_t\sum_\gamma\sigma_\gamma^2c_\gamma^2=\E_t\sum_\gamma\sigma_\gamma^{3/2}\cdot\sigma_\gamma^{1/2}c_\gamma^2\le\sqrt{\Arc_n}\,\Bigl(\E_t\sum_\gamma\sigma_\gamma c_\gamma^4\Bigr)^{1/2}.
\end{equation}
With \eqref{eq:arcmoments} we obtain
\begin{equation}\label{eq:variances}
 \Var_t\bar z\le C\sqrt{\Arc_n},\qquad
 \Var_t\bar J\le CH_t^2\sqrt{\Arc_n},\qquad
 \E_t\abs{\bar G-\E_t\bar G}^2\le CH_t\sqrt{\Arc_n}.
\end{equation}
For $\bar J$ we need $\E_t\sum_\gamma\sigma_\gamma J_\gamma^4\le\E_t\sum_\gamma\sigma_\gamma(\abs{a_\gamma}^8+\abs{b_\gamma}^8)\le CH_t^4$. This is the only place where the eighth moment is needed. The first two estimates in \eqref{eq:variances} imply
\begin{equation}\label{eq:covariance}
 \abs{\Cov_t(\bar z,\bar J)}\le CH_t\sqrt{\Arc_n}.
\end{equation}
In the same way, with $c_\gamma=\abs{a_\gamma-b_\gamma}$, the expectation of the last sum in \eqref{eq:barDelta} is at most $CH_t\sqrt{\Arc_n}$.

\step{3}{The main term}
The law of field and marks is invariant under the rotation by $\pi$ about the midpoint of $x$. This rotation maps $a_x-x$ and $b_x-x$ to their negatives. Hence $\E_t[z_x(a_x+b_x-2x)]=0$, and
\[
 \E_tG_x=\rho\,x,\qquad\E_tJ_x=\sigma+\rho\abs x^2 .
\]
It follows that
\[
 \E_t\bar z\;\E_t\bar J-\abs{\E_t\bar G}^2=\rho\sigma+\rho^2\bigl(\overline{\abs x^2}-\abs{\bar x}^2\bigr),
\]
and the last term is at most $C4^n$. Together with \eqref{eq:barDelta}, \eqref{eq:variances} and \eqref{eq:covariance} we get
\begin{equation}\label{eq:mainterm}
 \bigl|\tfrac12\E_t\bar\Delta-\rho\sigma\bigr|\le C\bigl(H_t\sqrt{\Arc_n}+4^n\bigr).
\end{equation}

\step{4}{Conclusion}
Since $n\le i$, $2^i\le\sqrt t$ and $t\le H_t$, we have $4^n\le4^i\le2^i\sqrt t\le H_t2^i/\sqrt t$. We average \eqref{eq:smallchange} over $x,y\in W_n$, insert the result into \eqref{eq:mainterm} and use $\rho\ge\theta/2$:
\[
 \abs\sigma\le C\,H_t\Bigl(\sqrt{\Arc_n}+\frac{2^i}{\sqrt t}+e^{-cK_i}\Bigr).
\]
By \eqref{eq:sigmaD} $\abs{tD'(t)}=\frac2{qt}\abs\sigma\le\frac4t\abs\sigma$. Since $H_t=t\beta(t)$, this is \eqref{eq:derivative}.
\end{proof}
\section{End of the proof}\label{sec:end}

We still assume $\theta>0$. The function $\Phi_n(b)$ from \eqref{eq:Phi} decreases by a factor from one good scale to a larger one. In Section~\ref{sec:onetime} we use this at many good scales in order to show that, for $2^j\le t\le2^{j+1}$, the derivative $tD'(t)$ is at most $C\beta(t)$ times a small number $\delta_j$. The main part of $\delta_j$ is the probability that the period of a given edge lies in a certain window around $2^j$. These windows move with $j$, and a given period lies in few of them. So the sum of the $\delta_j$ is small (Section~\ref{sec:sumdelta}), and $\Ds$ grows slowly.

\subsection{One dyadic interval of times}\label{sec:onetime}

Let $j$ be a large integer, $2^j\le t\le2^{j+1}$ and $s=\floor{j/2}$, so that $2^s$ is about $\sqrt t$. Put
\begin{equation}\label{eq:rj}
 r=r_j=\Bigl\lceil A\log_2(j+2)+\tfrac1{64}\log_2\Ks_s\Bigr\rceil ,
\end{equation}
where $A$ is a large constant. Since $\Ks_s\le2^s$, we have $r\le j/50$ for large $j$. We shall use the good scales between $s-2r$ and $s-r$.

\begin{lemma}\label{lem:enoughscales}
There is a constant $c_3>0$, not depending on $A$, such that for all large $j$ there are at least $c_3r$ good indices $i\in[s-2r,s-r]$ with $K_i\ge r$, any two of which differ by more than $L$. Here $L$ is the constant from \eqref{eq:L}.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:manygood}(b) and since $K_s\ge1$ for large $j$, the number of indices in $[s-2r,s]$ that are not good is at most $(2r+s_0+\log_2\Ks_s)/512\le67r/512$; here we used $\log_2\Ks_s\le64r$ and $s_0\le r$. The number of $i\ge s-2r$ with $K_i<r$ is at most $r\sum_{i\ge s-2r}1/K_i=o(r)$ by Theorem~\ref{thm:summable}. So more than $r/2$ of the indices in $[s-2r,s-r]$ remain. From these we choose the smallest one, omit the next $L$ integers, choose the smallest one that is left, and so on.
\end{proof}

\begin{lemma}\label{lem:onetime}
If $A$ is large enough, then for all large $j$ and all $t\in[2^j,2^{j+1}]$
\begin{equation}\label{eq:onetime}
 \abs{t\,D'(t)}\le C\beta(t)\,\delta_j,\qquad
 \delta_j=\frac1{(j+2)^2}+\P\bigl(2^{j-6r_j}\le\ell(\eo)\le2^{j+r_j}\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Let $\gamma_0>0$ be a small constant, and put
\begin{equation}\label{eq:abn}
 a=2^{j-6r},\qquad b_n=2^{j+r}-2k_04^n\quad(0\le n\le s),\qquad
 \eps_j=\P\bigl(a\le\ell(\eo)\le2^{j+r}\bigr)+e^{-\gamma_0r}.
\end{equation}
For large $j$ all $b_n$ lie between $2^{j+r-1}$ and $2^{j+r}$, because $4^n\le2^j$ and $r\to\infty$. Moreover $\eps_j\to0$, because $a\to\infty$.

\step{1}{Checking the hypotheses of Theorem~\ref{thm:occ}}
Let $i_1<i_2<\dots<i_k$ be the indices from Lemma~\ref{lem:enoughscales}, so that $k\ge c_3r$. For one of them, $i=i_g$ with $g<k$, let $m=i-1$ and $n=m+L$. We use Theorem~\ref{thm:occ} with
\[
 b=b_n,\qquad b'=b_m,\qquad\eps=\eps_j .
\]
We have $b_m-b_n=2k_0(4^n-4^m)\ge k_04^n$. The interval $[a,b_m]$ is contained in $[a,2^{j+r}]$, so the first condition in \eqref{eq:occhyp} holds. From $s-2r\le i\le s-r$ we get $2^{j-4r-3}\le4^n\le2^{j-2r+2L}$. Hence
\[
 \frac a{4^n}\le2^{3-2r},\qquad\frac{4^n}t\le2^{2L-2r},\qquad e^{-c_2K_i}\le e^{-c_2r},\qquad e^{-b_n/(3t)}\le\exp\bigl(-2^{r-2}/3\bigr).
\]
All these numbers are at most $e^{-3\gamma_0r}\le\eps_j^3$ if $\gamma_0$ is small and $r$ is large. So Theorem~\ref{thm:occ} gives
\begin{equation}\label{eq:onestep}
 \Phi_n(b_n)\le\rho_0\,\Phi_m(b_m)+C\eps_j .
\end{equation}

\step{2}{Iteration}
The number $\Phi_n(b_n)$ is nonincreasing in $n$, because $\Arc_n$ and $\Cyc_n(b)$ are nonincreasing in $n$, $\Cyc_n(b)$ is nondecreasing in $b$, and $b_n$ decreases. For successive indices $i_g<i_{g+1}$ we have $i_g-1+L\le i_{g+1}-1$. So the value of $\Phi$ on the left side of \eqref{eq:onestep} for $i_g$ is an upper bound for the value on the right side for $i_{g+1}$. We start with $\Phi_m(b_m)\le1+A_0$ and apply \eqref{eq:onestep} to $i_1,\dots,i_{k-1}$. With $i_*=i_k$ this gives
\[
 \sqrt{\Arc_{i_*}(t)}\le\Phi_{i_*}(b_{i_*})\le(1+A_0)\,\rho_0^{\,k-1}+\frac{C\eps_j}{1-\rho_0}.
\]

\step{3}{The derivative}
We apply \eqref{eq:derivative} with $n=i=i_*$. Here $2^{i_*}/\sqrt t\le2^{s-r-j/2}\le2^{-r}$ and $e^{-cK_{i_*}}\le e^{-cr}$. Since $k\ge c_3r$, we obtain
\[
 \abs{tD'(t)}\le C\beta(t)\bigl(e^{-cr}+\eps_j\bigr)\le C\beta(t)\Bigl(e^{-\gamma_0r}+\P\bigl(a\le\ell(\eo)\le2^{j+r}\bigr)\Bigr)
\]
if $\gamma_0$ is small. This $\gamma_0$ does not depend on $A$. Finally we choose $A$ so large that $e^{-\gamma_0r}\le(j+2)^{-2}$, which is possible because $r\ge A\log_2(j+2)$.
\end{proof}

\subsection{Summation over the dyadic intervals}\label{sec:sumdelta}

\begin{lemma}\label{lem:sumdelta}
Let $j_0$ be such that \eqref{eq:onetime} holds for $j\ge j_0$. Then, as $I\to\infty$,
\begin{equation}\label{eq:sumdelta}
 \sum_{j_0\le j<2I}\delta_j=o\bigl(\log(I+2)+\log\Ks_I\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Let $\mathcal L_I=\log(I+2)+\log\Ks_I$. The terms $(j+2)^{-2}$ have a finite sum. For an integer $l\ge1$ let $N_I(l)$ be the number of $j\in[j_0,2I)$ with $2^{j-6r_j}\le l\le2^{j+r_j}$. Then
\begin{equation}\label{eq:NI}
 \sum_{j_0\le j<2I}\P\bigl(2^{j-6r_j}\le\ell(\eo)\le2^{j+r_j}\bigr)=\sum_{l\ge1}\P(\ell(\eo)=l)\,N_I(l).
\end{equation}
For $j<2I$ we have $\floor{j/2}\le I$ and therefore $r_j\le C\mathcal L_I$. Every $j$ counted by $N_I(l)$ differs from $\log_2l$ by at most $6r_j$, so $N_I(l)/\mathcal L_I$ is bounded uniformly in $l$ and $I$. On the other hand, for fixed $l$ only finitely many $j$ are counted at all, because $j-6r_j\ge j/2$ for large $j$. So $N_I(l)/\mathcal L_I\to0$ for every fixed $l$. The numbers $\P(\ell(\eo)=l)$, $l\in\N$, have a finite sum, and dominated convergence shows that the sum in \eqref{eq:NI} is $o(\mathcal L_I)$. Infinite periods do not contribute.
\end{proof}

\subsection{The contradiction}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Assume $\theta>0$. By Theorem~\ref{thm:disp} we have $\beta(t)\le C\Ds(t)$, and \eqref{eq:onetime} gives $\abs{D'(t)}\le C\delta_j\Ds(t)/t$ for $2^j\le t\le2^{j+1}$ and $j\ge j_0$. Since $\Ds(t)=1+\sup_{1\le u\le t}D(u)$, it follows that
\[
 \Ds(t)\le\Ds(2^j)+C\delta_j\int_{2^j}^t\Ds(u)\,\frac{\rmd u}u\qquad(2^j\le t\le2^{j+1}).
\]
By Gronwall's inequality
\[
 \log\Ds(2^{j+1})-\log\Ds(2^j)\le C\delta_j .
\]
We add these inequalities for $j_0\le j<2I$. The first inequality in \eqref{eq:disp} says $\Ks_I\le C\Ds(4^I)$. With \eqref{eq:sumdelta} we obtain
\[
 \log\Ks_I\le C+C\sum_{j_0\le j<2I}\delta_j=o\bigl(\log(I+2)+\log\Ks_I\bigr)\qquad(I\to\infty).
\]
Hence $\log\Ks_I=o(\log I)$. This is statement (II) of Section~\ref{sec:idea}. In particular $K_I\le\Ks_I\le(I+2)^{1/2}$ for all large $I$, and so
\[
 \sum_I\frac1{K_I}=\infty .
\]
This contradicts Theorem~\ref{thm:summable}. So $\theta=0$. Since there are only countably many edges, almost surely all trajectories are finite, and Theorem~\ref{thm:main} is proved.
\end{proof}


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{2pt}
\bibitem{BenassiUeltschi} C. Benassi and D. Ueltschi. Loop correlations in random wire models. \emph{Comm. Math. Phys.} 374 (2020), 525--547. \href{https://doi.org/10.1007/s00220-019-03474-9}{doi:10.1007/s00220-019-03474-9}.
\bibitem{ChiffaudelLefevere} Y. Chiffaudel and R. Lefevere. The mirrors model: macroscopic diffusion without noise or chaos. \emph{J. Phys. A} 49 (2016), 10LT02. \href{https://doi.org/10.1088/1751-8113/49/10/10LT02}{doi:10.1088/1751-8113/49/10/10LT02}.
\bibitem{DroginHernandez} R. Drogin and F. Hern\'andez. Exponential localization of spatial random permutations in one dimension. Preprint (2026), \href{https://arxiv.org/abs/2603.01242}{arXiv:2603.01242}.
\bibitem{Finner} H. Finner. A generalization of H\"older's inequality and some probability inequalities. \emph{Ann. Probab.} 20 (1992), 1893--1901. \href{https://doi.org/10.1214/aop/1176989534}{doi:10.1214/aop/1176989534}.
\bibitem{Fomin} S. Fomin. Loop-erased walks and total positivity. \emph{Trans. Amer. Math. Soc.} 353 (2001), 3563--3583. \href{https://doi.org/10.1090/S0002-9947-01-02824-0}{doi:10.1090/S0002-9947-01-02824-0}.
\bibitem{GLSS} D. Gavinsky, S. Lovett, M. Saks, and S. Srinivasan. A tail bound for read-$k$ families of functions. \emph{Random Structures Algorithms} 47 (2015), 99--108. \href{https://doi.org/10.1002/rsa.20532}{doi:10.1002/rsa.20532}.
\bibitem{Grimmett} G. Grimmett. \emph{Percolation}, second edition. Grundlehren der mathematischen Wissenschaften, vol.~321. Springer, Berlin, 1999.
\bibitem{Harris} T. E. Harris. A lower bound for the critical probability in a certain percolation process. \emph{Proc. Cambridge Philos. Soc.} 56 (1960), 13--20. \href{https://doi.org/10.1017/S0305004100034241}{doi:10.1017/S0305004100034241}.
\bibitem{JOR} R. L. Jones, I. V. Ostrovskii, and J. M. Rosenblatt. Square functions in ergodic theory. \emph{Ergodic Theory Dynam. Systems} 16 (1996), 267--305. \href{https://doi.org/10.1017/S0143385700008816}{doi:10.1017/S0143385700008816}.
\bibitem{KozmaSidoravicius} G. Kozma and V. Sidoravicius. Lower bound for the escape probability in the Lorentz mirror model on $\mathbb Z^2$. \emph{Israel J. Math.} 209 (2015), 683--685. \href{https://doi.org/10.1007/s11856-015-1233-1}{doi:10.1007/s11856-015-1233-1}.
\bibitem{KraemerSanders} A. S. Kraemer and D. P. Sanders. Zero density of open paths in the Lorentz mirror model for arbitrary mirror probability. \emph{J. Stat. Phys.} 156 (2014), 908--916. \href{https://doi.org/10.1007/s10955-014-1038-3}{doi:10.1007/s10955-014-1038-3}.
\bibitem{Li} L. Li. Polynomial bound for the localization length of Lorentz mirror model on the 1D cylinder. Preprint, \href{https://arxiv.org/abs/2010.05900v3}{arXiv:2010.05900v3} (27 July 2026).
\bibitem{Misaki} K. Misaki. Absence of infinite and macroscopic cycles in random interchange on the square lattice. Preprint, \href{https://hexagonmath.org/pdf/2612.06176v2}{Hexagon 2612.06176v2} (23 December 2026).
\bibitem{Quas} A. N. Quas. Infinite paths in a Lorentz lattice gas model. \emph{Probab. Theory Related Fields} 114 (1999), 229--244. \href{https://doi.org/10.1007/s440-1999-8037-y}{doi:10.1007/s440-1999-8037-y}.
\bibitem{RuijgrokCohen} Th. W. Ruijgrok and E. G. D. Cohen. Deterministic lattice gas models. \emph{Phys. Lett. A} 133 (1988), 415--418. \href{https://doi.org/10.1016/0375-9601(88)90927-9}{doi:10.1016/0375-9601(88)90927-9}.
\bibitem{BCL} T. van de Brug, F. Camia, and M. Lis. Spin systems from loop soups. \emph{Electron. J. Probab.} 23 (2018), no.~81, 1--17. \href{https://doi.org/10.1214/18-EJP200}{doi:10.1214/18-EJP200}.
\bibitem{Zerner} M. P. W. Zerner. Infinite light rays and infinite clusters with infinitely many pivots. Preprint (2026), \href{https://arxiv.org/abs/2610.12460}{arXiv:2610.12460}.
\bibitem{ZiffKongCohen} R. M. Ziff, X. P. Kong, and E. G. D. Cohen. Lorentz lattice-gas and kinetic-walk model. \emph{Phys. Rev. A} 44 (1991), 2410--2428. \href{https://doi.org/10.1103/PhysRevA.44.2410}{doi:10.1103/PhysRevA.44.2410}.
\end{thebibliography}
\end{document}